\documentclass[a4paper,USenglish]{lipics-v2021}
\hideLIPIcs
\usepackage{mathtools,microtype,tikz}
\usepackage{algorithm,algpseudocode,needspace,placeins}
\usetikzlibrary{arrows.meta,calc,positioning}
\theoremstyle{definition}
\newtheorem{defn}[theorem]{Definition}
\newcommand{\DACA}{\textnormal{\textsc{Directed Arc Connectivity Augmentation}}}
\newcommand{\DVCA}{\textnormal{\textsc{Directed Vertex Connectivity Augmentation}}}
\newcommand{\YES}{\textnormal{\texttt{YES}}}
\newcommand{\NO}{\textnormal{\texttt{NO}}}

\newcommand{\stephead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\defproblemx}[6]{%
  \par\medskip\noindent
  \begingroup
  \setlength{\fboxsep}{5pt}%
  \renewcommand{\arraystretch}{1.14}%
  \fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
    \begin{tabularx}{\linewidth}{@{}>{\bfseries}l@{\hspace{1.15em}}>{\raggedright\arraybackslash}X@{}}
      \multicolumn{2}{@{}l@{}}{\makebox[\linewidth][l]{\textsc{#1}\hfill#3}}\\[2pt]
      #5 & #2\\
      #6 & #4
    \end{tabularx}
  \end{minipage}}%
  \endgroup\par\medskip}

\newcommand{\defmyproblem}[4]{\defproblemx{#1}{#2}{\textbf{Parameter}~#3}{#4}{Input}{Task}}

\definecolor{navyink}{HTML}{243F55}
\definecolor{arcblue}{HTML}{175982}
\definecolor{layerfill}{HTML}{EDF4FA}
\definecolor{linkred}{HTML}{9F3527}

\newcommand{\comps}{\mathcal X}
\newcommand{\parts}{\boldsymbol{\pi}}
\newcommand{\blockset}{\mathcal B}
\newcommand{\basecost}{C_0}
\newcommand{\avail}{\mathcal L}
\newcommand{\states}{\mathcal F}
\newcommand{\labset}{\mathcal M}
\newcommand{\fail}{\bot}
\newcommand{\pairset}{\mathcal P}
\newcommand{\qset}{\mathcal Q}
\newcommand{\revc}[1]{\overleftarrow{#1}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\co}[1]{\overline{#1}}
\newcommand{\markers}{\widehat T}
\newcommand{\outports}{\Omega^+}
\newcommand{\inports}{\Omega^-}
\newcommand{\backB}{\overleftarrow{B}}
\newcommand{\marklink}{\textnormal{\textsc{Mark}}}
\newcommand{\solve}{\textnormal{\textsc{Solve}}}
\newcommand{\widthL}{b_1}
\newcommand{\widthR}{b_2}
\tikzset{
  cell/.style={rounded corners=2pt,draw=arcblue,fill=layerfill,
               minimum width=1.8cm,minimum height=0.65cm,inner sep=2.7pt,font=\small},
  tagtext/.style={font=\small,fill=white,inner sep=1.2pt},
  pointto/.style={line width=.7pt,draw=navyink,-{Stealth[length=5pt]}},
  port/.style={circle,draw=navyink,fill=white,inner sep=1.3pt,
               minimum size=18pt,font=\small},
  ordinary/.style={line width=.85pt,draw=arcblue},
  special/.style={line width=.95pt,draw=linkred,dash pattern=on 4pt off 2pt},
  direct/.style={ordinary,-{Stealth[length=5pt]}},
  linkarc/.style={special,-{Stealth[length=5pt]}},
  annot/.style={font=\small,fill=white,inner sep=1.1pt}
}

\title{Directed Connectivity Augmentation is FPT}
\titlerunning{Directed Connectivity Augmentation is FPT}
\author{Shivesh K. Roy}
  {Chennai Mathematical Institute, India \and \url{https://sites.google.com/view/shiveshroy}}
  {roykumarshivesh@gmail.com}{https://orcid.org/0000-0003-0896-3437}{}
\authorrunning{S. K. Roy}
\Copyright{Shivesh K. Roy}
\AtBeginDocument{\hypersetup{pdfauthor={Shivesh K. Roy},pdfsubject={Parameterized graph algorithms},
  pdftitle={Directed Connectivity Augmentation is FPT},
  bookmarksopen=false,bookmarksdepth=2}}

\begin{document}
\nolinenumbers
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\maketitle
\makeatletter\let\@oddfoot\@empty\makeatother

\begin{abstract}
In \textsc{Directed Edge (Vertex) Connectivity Augmentation}, we
are given a simple digraph $D$ on $n$ vertices, a set $L$ of missing
arcs of $D$ and two nonnegative integers $k$ and $\lambda$. The
task is to decide whether we can add at most $k$ arcs from $L$ to
make $D$ $\lambda$-edge-connected ($\lambda$-vertex-connected).
That is, for every ordered pair of distinct vertices $u,v$, we
require at least $\lambda$ distinct directed paths from $u$ to $v$
that are pairwise arc-disjoint (internally vertex-disjoint).

We give deterministic algorithms that run in time
$2^{O(k\log k)}n^{O(1)}$ for directed edge connectivity augmentation
and $2^{O(k\log(k+\lambda))}n^{O(1)}$ for directed vertex connectivity
augmentation. Thus, the two problems are fixed-parameter tractable
when parameterized by $k$ and $k+\lambda$, respectively. Our running
times match those obtained by Korhonen and Thorup [FOCS,~2026]
for the corresponding edge and vertex connectivity augmentation
problems on undirected graphs. 

For both problems we compute a set of arcs on which to branch.
Whenever we still need to add arcs and the remaining budget suffices,
the set contains an arc of a minimum completion. We use a minimum cut
to restrict the tails of the arcs. To test their heads, we use a
packing of spanning trees for arc connectivity and a flow in a
layered digraph for vertex connectivity. A common counting argument
using alternating paths bounds the sizes of the two sets by $O(k^8)$
and $O(k^3\lambda^2)$, respectively.
\end{abstract}

\section{Introduction}\label{sec:intro}

How many arcs do we need to add to a digraph $D$ to make it
strongly connected? Suppose $D$ has at least two strongly connected
components, of which $s$ have no incoming arc and $t$ have no
outgoing arc. We need an arc entering each of the former and an
arc leaving each of the latter. Eswaran and Tarjan~\cite{et}
showed that this lower bound of $\max\{s,t\}$ arcs is tight.

What happens if we can add arcs only from a given set $L$?
Consider the directed path $u,v,w$. Here $s=t=1$ and adding $wu$
suffices. However, if $L=\{wv,vu\}$, then we need both arcs.
We need $wv$ to leave $w$ and $vu$ to enter $u$.

With this restriction the problem becomes NP-hard. To see this,
we adapt an argument of Eswaran and Tarjan~\cite{et}. Given a
digraph $H$ on $n\geq 2$ vertices, let $D$ be the edgeless
digraph on $V(H)$ and let $L=E(H)$. Set the budget to $k=n$.
A directed Hamiltonian cycle of $H$ gives a solution.
Conversely, strong connectivity requires positive indegree
and outdegree at every vertex. With at most $n$ arcs, both
degrees must be one everywhere. Hence the chosen arcs form a
single cycle, giving a reduction from \textsc{Directed Hamiltonian
Cycle}~\cite{karp}.

In this paper, we study the parameterized complexity of two
generalizations of this problem. We want the augmented digraph to
remain strongly connected even if some of its arcs or vertices
fail. These two requirements differ already for a single failure.
Take two triangles with exactly one common vertex $w$ and replace
each edge by two oppositely directed arcs. If we delete an arc,
we can still go from its tail to its head via the third vertex
of its triangle. However, deleting $w$ separates the two triangles.
To meet the second requirement we must add at least one arc in
each direction between the two sets of vertices left after
deleting $w$.

More formally, let $D$ be a simple digraph and let $n=|V(D)|$.
We allow both $uv$ and $vu$, but we allow neither loops nor
parallel arcs. For a nonnegative integer $\lambda$, we say that
$D$ is \emph{$\lambda$-arc-connected} (equivalently,
\emph{$\lambda$-edge-connected}) if for every ordered pair
of distinct vertices $u,v$ there are at least $\lambda$ pairwise
arc-disjoint directed paths from $u$ to $v$. We say that $D$ is
\emph{$\lambda$-vertex-connected} if for each such pair there
are at least $\lambda$ distinct directed paths from $u$ to $v$
that are pairwise internally vertex-disjoint. In particular, the
path consisting of the arc $uv$, if present, can be used only once.
In both cases, paths for different ordered pairs may share arcs
and vertices. For $1\leq\lambda\leq n-1$, these two conditions
are equivalent to requiring strong connectivity after deleting
fewer than $\lambda$ arcs and fewer than $\lambda$ vertices,
respectively. We justify these equivalences in
Section~\ref{sec:split}.

We call an ordered pair $uv$ of distinct vertices with
$uv\notin E(D)$ a \emph{missing arc} of $D$. Each missing arc
in the given set $L$ is called a \emph{link}. Each link has unit
cost and can be added at most once. For $S\subseteq L$, let $D+S$
denote the digraph obtained from $D$ by adding the links in $S$.
We study the following two problems.

\defmyproblem{Directed Arc Connectivity Augmentation}
  {A simple digraph $D$, a set $L$ of missing arcs of $D$ and
   two nonnegative integers $k$ and $\lambda$.}
  {$k$}
  {Decide whether there is a set $S\subseteq L$ of size at most $k$
   such that $D+S$ is $\lambda$-arc-connected.}

\defmyproblem{Directed Vertex Connectivity Augmentation}
  {A simple digraph $D$, a set $L$ of missing arcs of $D$ and
   two nonnegative integers $k$ and $\lambda$.}
  {$k+\lambda$}
  {Decide whether there is a set $S\subseteq L$ of size at most $k$
   such that $D+S$ is $\lambda$-vertex-connected.}

\subsection{Related work and our results}

\stephead{Augmentation of digraphs.}
When arbitrary arcs, including parallel copies, can be added,
Frank~\cite{frank} gave a polynomial-time algorithm to find the
minimum number of arcs needed to make a digraph
$\lambda$-arc-connected. For vertex connectivity, consider the case
when every missing arc is available. Frank and Jord\'an~\cite{fj} used
the ellipsoid method to solve this problem in polynomial time.
For the special case of making a strongly connected
digraph $2$-vertex-connected, Frank and Jord\'an~\cite{fjtwo}
gave an algorithm. A key step in their algorithm
is to find an arc that belongs to some minimum augmentation.
Frank and V\'egh~\cite{fv} gave an algorithm for
increasing the vertex connectivity by one. V\'egh and
Bencz\'ur~\cite{vb} gave an algorithm for arbitrary
initial and target vertex connectivities.

When $L$ is part of the input, the case $\lambda=1$ of both our
problems is \textsc{Strong Connectivity Augmentation}.
Frederickson and Ja'Ja'~\cite{frederickson} gave a
$2$-approximation algorithm for finding a minimum-cost set of
links whose addition makes a digraph strongly connected.
Guo and Uhlmann~\cite{gu} asked whether \textsc{Strong Connectivity
Augmentation} is fixed-parameter tractable (FPT) parameterized
by the number $k$ of links that we can add. Klinkby, Misra and
Saurabh~\cite{kms} answered this question in the affirmative by
giving a $2^{O(k\log k)}n^{O(1)}$-time algorithm. Their algorithm
also allows weights on the links and a bound on their total
weight. Recently, Koana and Kumabe~\cite{kk} improved the running
time to $4^k n^{O(1)}$ for unit-cost links.

Why does it help to have $\lambda=1$? We may contract each
strongly connected component of $D$ to a vertex and discard all
links internal to a component. Indeed, even after adding links,
we can join two successive arcs of a walk in the contracted
digraph by a path inside the corresponding component of $D$.
Thus it suffices to solve the problem on an acyclic digraph.
This reduction already fails for $\lambda=2$. The digraph formed
by the two triangles above has a single strongly connected
component. Contracting it discards every link that we need to
make the digraph $2$-vertex-connected.

One may also start with $D+L$ and ask how many links we can
delete. Bang-Jensen et al.~\cite{bj} studied the problem of
deleting at least $r$ arcs from a digraph while preserving
a given connectivity requirement $\lambda$. For both arc and
vertex connectivity, they gave algorithms with running time
$2^{O(r\log(r+\lambda))}n^{O(1)}$. Thus, the problem is FPT
parameterized by $r+\lambda$ and, for every fixed $\lambda$,
by $r$ alone. In our setting, we must retain every arc of $D$
and delete at least $|L|-k$ links. This number can be arbitrarily
large even for a fixed $k$.

\stephead{Augmentation of undirected graphs.}
Suppose first that the input graph is connected and $\lambda=2$.
Guo and Uhlmann~\cite{gu} observed that Nagamochi's result on
\textsc{Tree Augmentation}~\cite{nag} implies that \textsc{Edge
Connectivity Augmentation} is FPT parameterized by $k$ in this case.
They also gave kernels with $O(k^2)$ vertices and links for both
edge and vertex connectivity augmentation under these assumptions.

Marx and V\'egh~\cite{mv} showed that for $\lambda=2$ the edge
connectivity problem is FPT parameterized by $k$ even when the
input graph is disconnected. For arbitrary $\lambda$, they gave
an FPT algorithm for increasing the edge connectivity from
$\lambda-1$ to $\lambda$, even when the links have costs.
Basavaraju et al.~\cite{basavaraju} improved the running time
for this last problem to $9^k n^{O(1)}$.

For vertex connectivity, Nutov~\cite{nutov} gave an FPT algorithm
for increasing the connectivity from two to three. Carmesin and
Ramanujan~\cite{cr} gave an FPT algorithm for $\lambda\leq 4$
without any assumption on the initial vertex connectivity.
Recently, Korhonen and Thorup~\cite{kt} removed the restriction
on the target connectivity. For arbitrary initial connectivity,
they obtained running times of $2^{O(k\log k)}n^{O(1)}$ for edge
connectivity and $2^{O(k\log(k+\lambda))}n^{O(1)}$ for vertex
connectivity.

\stephead{Can we apply the undirected algorithm directly?}
Consider an instance $(D,L,k,\lambda)$ of \DVCA\ with $n\geq 2$
and $1\leq\lambda\leq n-1$. Following Lando and Nutov~\cite{ln},
we construct an undirected graph $G$ consisting of two disjoint
cliques on $V(D)$ and $\{v'\mid v\in V(D)\}$, respectively, with
the following edges between them. We add $vv'$ for each
$v\in V(D)$ and $uv'$ for each arc $uv\in E(D)$. For each
$S\subseteq L$, let $S'=\{uv'\mid uv\in S\}$. In particular, we
take $L'$ to be the set of available links in $G$.

Each link $uv$ in $L$ corresponds to a distinct missing edge $uv'$
of $G$. Thus $|S'|=|S|$. By the result of Lando and Nutov~\cite{ln}
applied to $D+S$, the digraph $D+S$ is $\lambda$-vertex-connected
if and only if $G+S'$ is $(n+\lambda)$-vertex-connected.

The resulting instance $(G,L',k,n+\lambda)$ has $2n$ vertices.
The budget remains $k$, but the target increases to $n+\lambda$.
Hence the algorithm of Korhonen and Thorup~\cite{kt} gives the
bound $2^{O(k\log(k+n+\lambda))}(2n)^{O(1)}$. For instance, even
for $\lambda=2$ and $1\leq k\leq n$, we have
$\log(k+n+2)=\Theta(\log n)$, giving a bound of $n^{O(k)}$.
Since the exponent of $n$ can depend on $k$, this bound does
not establish fixed-parameter tractability for $k+\lambda$.

\Needspace{5\baselineskip}
\stephead{Our results.}
For an undirected graph, a set of vertices and its complement
define the same cut. In a digraph, adding a link from $X$ to
$V(D)\setminus X$ increases the number of arcs leaving $X$ by one
and has no effect on the number of arcs leaving $V(D)\setminus X$.
Can we match the running times of Korhonen and Thorup~\cite{kt}
when both the input graph and the links are directed? In
particular, can we solve
\DACA\ in FPT time parameterized by $k$ alone, even for arbitrary
$\lambda$? We answer both questions in the affirmative.

\begin{theorem}\label{thm:arc}
There is a deterministic algorithm for \DACA\ that
runs in time $2^{O(k\log k)}n^{O(1)}$ after reading the input.
\end{theorem}

\begin{theorem}\label{thm:vertex}
There is a deterministic algorithm for \DVCA\ that
runs in time $2^{O(k\log(k+\lambda))}n^{O(1)}$ after reading the input.
\end{theorem}

Theorems~\ref{thm:arc} and~\ref{thm:vertex} match the running times
of Korhonen and Thorup~\cite{kt} for \textsc{Edge Connectivity
Augmentation} and \textsc{Vertex Connectivity Augmentation} on
undirected graphs, respectively. Neither algorithm makes any
assumption on the initial connectivity of $D$. On a \YES-instance,
each algorithm returns a set of
at most $k$ links meeting the corresponding requirement. The
integers $k$ and $\lambda$ may be given in binary. If the input
has length $N$ bits, reading it takes an additional $O(N)$ time.
We handle the cases $k\leq 1$ separately.

\subsection{Our approach}\label{sec:approach}

Consider the arc connectivity problem. Suppose that fewer than
$\lambda$ arcs leave a nonempty proper subset $X$ of $V(D)$.
Every solution must contain a link leaving $X$. We could branch
on all such links, but even for a single set $X$ there may be
quadratically many of them.

Korhonen and Thorup~\cite{kt} repeatedly discard irrelevant links
in the undirected problems until they obtain a small set on
which to branch. To find such a set in a digraph, we examine
the two endpoints of each link separately. We use a minimum
cut to locate its tail and a flow or a packing of spanning trees
to test its head.

Suppose that we have already chosen some links and can add at
most $m$ more. A set of available links whose addition meets the
requirement is called a \emph{completion}. We have two tasks.
First, if the requirement is unmet and a completion of size at
most $m$ exists, we want to mark a link of some minimum completion.
Second, we want to bound the number of distinct marked links even
when no such completion exists. We branch once on each distinct
marked link. As each branch uses one unit of the budget, the
depth of the search tree is at most $k$.

\stephead{Which cuts do we need to consider?}
For arc connectivity, we require at least $\lambda$ arcs to leave
each nonempty proper subset of vertices. For vertex connectivity,
we split each vertex $v$ into an input $v^-$ and an output $v^+$.
Each arc or link $uv$ goes from $u^+$ to $v^-$. We add one arc
from $v^-$ to $v^+$. Thus, among a family of arc-disjoint paths,
at most one can use $v$ as an internal vertex. We also add
$\lambda+1$ parallel arcs from $v^+$ to $v^-$. Hence a set
containing $v^+$ and excluding $v^-$ already has more than
$\lambda$ outgoing arcs.

In the split digraph we require at least $\lambda$ arcs to leave
each set containing an output and excluding an input. We call
such sets \emph{admissible shores}. This definition also applies
to arc connectivity if we put $v^-=v^+=v$ for each vertex $v$.
We call the number of arcs leaving a shore its \emph{value}.
If some admissible shore has value less than $\lambda-m$, we
can immediately report failure at this node, since each link
increases its value by at most one.

By iterative compression~\cite{rsv}, we can assume that we are
given a set $R$ of at most $k+1$ links whose addition meets the
requirement. Let $T$ consist of the inputs and outputs of all
endpoints of the links in $R$. Every admissible shore of value
less than $\lambda$ has a link of $R$ leaving it. Thus, among
the $O(k)$ elements of $T$, we can find an output inside the
shore and an input outside it.

\stephead{How do we locate the tail of a link of a minimum completion?}
Fix an order on the links. Suppose that the requirement is
unmet and a completion of size at most $m$ exists. Let $S$ be
a minimum completion and let $y\in S$. Add all the links of
$S$ except $y$. By minimality, some admissible shore still has
value less than $\lambda$. Since adding $y$ suffices, every such
shore has value $\lambda-1$, contains the tail of $y$ and excludes
its head. By uncrossing, the intersection of all these shores is
again such a shore. Let $U$ denote this intersection.

We choose $S$ and $y$ so that $|U|$ is minimum over all minimum
completions and all links in them. For arc connectivity we also
minimize over the two directions obtained by keeping or reversing
all arcs and links. Among all choices attaining the minimum, we
take one for which $y$ is earliest in our order. We use $S$, $y$
and $U$ only in the proof.

How do we locate the tail of $y$ without knowing $U$? Consider
the digraph before adding any link of $S$. For arc connectivity,
minimizing over both directions allows us to rule out links of
$S$ with both endpoints in $U$. We use this fact to show that
each nonempty proper subset of $U$ has larger value than $U$.
For vertex connectivity we prove this inequality for every proper
subset of $U$ containing $T\cap U$.

For arc connectivity we try both directions and every choice
of $P=\{p\}$ with $p\in T$. For vertex connectivity we try every
subset $P$ of $T$ containing an output. In either case we try
every input $t\in T\setminus P$. Among the shores containing
$P$ and excluding $t$, we compute a shore $M$ of minimum value
that is contained in every other minimizing shore.

Consider the direction chosen in the proof. For arc connectivity
take any $p\in T\cap U$, and for vertex connectivity take
$P=T\cap U$. Since $U$ has value less than $\lambda$, we can
choose an input $t\in T\setminus U$. For these guesses, $U$
itself satisfies the prescriptions. By submodularity,
$M\cap U$ has value at most that of $U$, since $M\cup U$ has
value at least that of $M$. As $M\cap U$ contains $P$, the
strict inequality above implies that $U\subseteq M$. In
particular, $M$ contains the tail of $y$.

\stephead{How do we distinguish the heads of the links?}
For each guess we test every available link $x$.
If $M$ has value at least $\lambda$ or the tail of $x$ lies
outside $M$, we stop this call. Otherwise, let $A$ consist of
all earlier available links with tails in $M$, whether or not
they are marked. We define a function $\rho$ on sets of available
links and mark $x$ if $\rho(A\cup\{x\})>\rho(A)$. The function
stays fixed as we change $M$.

For vertex connectivity, we take $m$ copies of the reversed
split digraph, one in each of $m$ layers. For every available
link $uv$ and every $d\in\{2,\ldots,m\}$, we add a unit arc
from the copy of $v^-$ in layer $d$ to the copy of $u^+$ in
layer $d-1$. A source supplies up to $\lambda$ units of flow
at each copy of each element of $T$. Only the arcs entering
the sink depend on $A$. Each link of $A$ gives one unit arc
from the copy of its head in layer~$1$ to the sink. We let
$\rho(A)$ be the maximum flow value. The total capacity out
of the source gives $\rho(A)\leq\lambda m|T|$.

For arc connectivity, we need a bound independent of $\lambda$.
We construct $m$ undirected multigraphs, each on a copy of
$V(D)$, and pack $\lambda$ edge-disjoint spanning trees in
each of them. How can we use such a packing to test a link?
The trees together need exactly $\lambda m(n-1)$ edges. We
provide exactly as many \emph{slots}, grouped into blocks of
$\lambda$ slots, one block $(v,d)$ for each vertex $v\ne p$
and each layer $d$.

Consider a base arc $uv$ in the guessed direction with $v\ne p$.
It gives an undirected edge in each layer $d$. If selected, this
edge uses a slot of $(v,d)$. An available link $uv$ with $v\ne p$
also gives an edge for each $2\leq d\leq m$. This edge lies in
layer $d-1$ but uses a slot of $(v,d)$. Thus the slots in $(v,1)$
can be used by base arcs but not by edges representing available
links.

In each layer we also provide a free copy of each link of $R$
and $O(k^2)$ free copies of each unordered pair of distinct
vertices of $T$. These copies use no slots.
Since $m\leq k$, $|R|\leq k+1$ and $|T|=O(k)$, the total
number $\ell$ of free copies is $O(k^5)$.

A link of $A$ with head $v\ne p$ can reserve a slot of $(v,1)$.
A reserved slot cannot be used by a tree edge. We let $\rho(A)$
be the maximum number of links of $A$ for which we can reserve
one slot each and still pack all the trees. If we reserve $q$
slots, at most $\lambda m(n-1)-q$ tree edges can use slots.
Thus at least $q$ tree edges must be free, giving
$\rho(A)\leq\ell$. This is how we obtain a bound independent
of $\lambda$ even though we pack $\lambda$ trees in each layer.

\stephead{What if the test fails for $y$?}
Suppose first that the head test fails for an arbitrary link $x$.
We would like to retain only a few links of $A$ for which the
test still fails. In both problems $\rho$ is nondecreasing and
submodular, $\rho(\emptyset)=0$, and adding a link increases
the value by at most one. Starting with $I=\emptyset$, we
consider the links of $A$ in order and keep a link in $I$ if
it increases $\rho(I)$. Each increase is by one, and by
submodularity a skipped link cannot increase the value later.
Thus $|I|=\rho(I)=\rho(A)$, so the bounds on $\rho$ also
bound the size of $I$. Since the test failed, monotonicity gives
$\rho(I)\leq\rho(I\cup\{x\})\leq\rho(A\cup\{x\})=\rho(I)$.

We try the links of $I$ one at a time until some call marks $x$
or we exhaust $I$. For each link we make a separate call that
excludes its tail and retains all earlier exclusions along this
branch. If the tail belongs to $P$, this call fails. Otherwise,
we recompute $M$ and repeat the procedure for $x$. The budget
remains $m$ since we have added no link to the digraph.

Each tail that we try to exclude belongs to $M$ and hence to
every current minimizing shore. Thus each consistent exclusion
increases the minimum value by at least one. We start with a
value of at least $\lambda-m$ and stop at a value of $\lambda$
or more. Hence we make at most $m$ successive exclusions.

Why does some call mark $y$? Suppose that our guesses are
correct and all exclusions so far avoid $U$. Then $M$ still
contains $U$ and has value at most that of $U$, which is less
than $\lambda$. We show that if the test fails for $y$, some
link of $I$ has its tail in $M\setminus U$. The algorithm does
not know which link has this property. Unless an earlier call
already marks $y$, it will try this link and $U$ will still
satisfy the prescriptions.

To see why such a link exists, we start with $S\setminus\{y\}$
and study how a minimum cut in the reverse direction changes
as we add or delete links. We may even add links outside $S$.
In the proof we obtain a set $X_1$ containing the head of $y$
such that every earlier \emph{available} link with head in $X_1$
has its tail outside $U$. The algorithm never computes $X_1$.
If no link of $I$ has its head in $X_1$, we use a common counting
inequality to send one more unit of flow in the vertex case
or to reserve one more slot in the arc case on adding $y$.
Either conclusion contradicts $\rho(I\cup\{y\})=\rho(I)$.
Thus some link of $I$ has its head in $X_1$ and its tail in
$M\setminus U$. Since the number of successive exclusions is
bounded, some call must mark $y$.

\stephead{Why do we branch on only a few links?}
For vertex connectivity we try $2^{O(k)}$ guesses for $T\cap U$
at a node. If we branched separately for each guess, we could
incur a factor of $2^{O(k^2)}$ over $k$ levels. We therefore
collect all distinct marked links before branching. For vertex
connectivity we bound the length of a single list containing
all these links in order. For arc connectivity we form one
such list for each direction and each ordered pair $p,t$.

If all the calls for a list used the same shore $M$, we could
simply consider the links with tails in $M$ in order. Each
marked link would increase $\rho$ on the prefix by one. The
difficulty is that different calls can use different shores.

Fix a marked link $x$ in a list and a call that marked it.
Consider any earlier link $z$ in the same list. Either the
tail of $z$ lies outside the shore $M$ of this call, or $z$
belongs to $A$. In the latter case the head test distinguishes
$x$ from $z$, since adding $x$ to $A$ increases $\rho(A)$
whereas adding $z$ does not.

We use two bipartite graphs for the entire list, one for the
tails and one for the heads. We call the vertices on the two
sides of each graph rows and columns. The rows and some columns
are fixed. The number of additional columns needed to make the
two sides equal in size is the \emph{width} of the graph.
Each link specifies one additional column in each graph.
Distinct links have distinct columns even if they have the
same head. We give each edge of either graph a tag.

\stephead{Why do we use parity?}
Consider the graph for the heads in the arc case. In each
layer a perfect matching divides the selected edges into
$\lambda$ classes, one for each intended tree. Within each
class the matching chooses one endpoint of each edge so that
each vertex other than $p$ is chosen exactly once and $p$ is
never chosen. For a spanning tree each edge must choose its
endpoint farther from $p$. If some class contains a cycle,
we reverse the endpoint choices on the first such cycle in a
fixed order. This gives a different matching. Repeating the
operation gives back the original matching. We give both
endpoint choices the same tag. Thus, when we group perfect
matchings by the multiset of their tags, all matchings with
a cycle in some class occur in pairs within the same group.

For each marked link $x$, we fill the remaining columns in
both graphs so that in each graph some group has odd size.
Keeping these other columns fixed, replace the column of $x$
by that of an earlier link $z$. If the tail of $z$ is outside
$M$, every group in the first graph has even size. Otherwise
$z\in A$ and every group in the second graph has even size.

How does this give a bound on the length of the list? In
each graph we pair a perfect matching using the column of $x$
with one using a fixed list of dummy columns. The alternating
path starting at the column of $x$ ends at one of these dummy
columns. Thus, if the widths are $\widthL$ and $\widthR$, there
are only $\widthL\widthR$ possible pairs of end positions.
In Section~\ref{sec:count} we show that if the list were any
longer, switching such paths would contradict the odd count
above. We use the matchings only in the proof.

For vertex connectivity the widths are $\lambda|T|$ and
$\lambda m|T|$. Thus the single list has at most
$\lambda^2m|T|^2=O(k^3\lambda^2)$ links.

For arc connectivity the graph for the heads has width $\ell$.
To bound the width for the tails, we send $\max\{0,\lambda-m\}$
units of flow from $p$ to $t$. This reduces the value of every
$p,t$-cut by the same amount in the residual digraph. Thus a cut
from $p$ to $t$ of value less than $\lambda$ now has value at
most $m-1$. This allows us to use width $m$ for the tails.
We have at most $2|T|(|T|-1)$ lists, each of length at most
$m\ell$. Thus there are at most $2|T|(|T|-1)m\ell=O(k^8)$
distinct marked links for arc connectivity.

\stephead{Organization of the paper.}
Sections~\ref{sec:pre} and~\ref{sec:algorithm} describe the
compression step and the branching algorithm. We prove the
common structural properties in
Sections~\ref{sec:least}--\ref{sec:balance}. We give the flow
test in Section~\ref{sec:flow} and the packing test in
Sections~\ref{sec:pack}--\ref{sec:local}. We bound the number of
marked links in Sections~\ref{sec:count} and~\ref{sec:list} and
complete the proofs of Theorems~\ref{thm:arc} and~\ref{thm:vertex}
in Section~\ref{sec:finish}.

\section{Preliminaries and the compression step}\label{sec:pre}

We start the proofs of Theorems~\ref{thm:arc} and~\ref{thm:vertex}.
Let $(D,L,k,\lambda)$ be the given instance of either problem. For a
nonnegative integer $q$, we write $[q]=\{1,\ldots,q\}$, where
$[0]=\emptyset$.

If $n\leq 1$ or $\lambda=0$, we return the empty set. Suppose that
$n\geq 2$ and $\lambda>n-1$. No vertex can have more than $n-1$
outgoing arcs even after adding all links. Moreover, among the
internally vertex-disjoint paths from $u$ to $v$, at most one is
the arc $uv$ and each of the others uses a different vertex of
$V(D)\setminus\{u,v\}$. Hence we return \NO\ for either problem.
We replace $k$ by $\min\{k,|L|\}$. These comparisons can be made
while reading the input. Thus we may assume $1\leq\lambda\leq n-1$
and $k\leq n(n-1)$.

\subsection{Directed cuts and flows}\label{sec:cuts}

Let $H$ be a digraph. We allow parallel arcs in all auxiliary
digraphs and distinguish their copies. An arc $uv$ \emph{leaves}
$A\subseteq V(H)$ if $u\in A$ and $v\notin A$. It is \emph{internal}
to $A$ if both endpoints belong to $A$. We write $\delta_H^+(A)$
for the set of arcs leaving $A$ and $d_H(A)$ for their number.
When the arcs have capacities, $d_H(A)$ denotes the sum of their
capacities. For disjoint sets $A,C\subseteq V(H)$, denote by
$e_H(A,C)$ the total capacity of arcs from $A$ to $C$. Unless
stated otherwise each arc has capacity one.

Counting the arcs between the four sets in the partition given
by $A,C\subseteq V(H)$, we obtain
\begin{equation}\label{eq:cutid}
\begin{aligned}
d_H(A)+d_H(C)
  ={}&d_H(A\cap C)+d_H(A\cup C)\\
     &+e_H(A\setminus C,C\setminus A)
       +e_H(C\setminus A,A\setminus C).
\end{aligned}
\end{equation}
In particular, $d_H$ is submodular, that is,
$d_H(A)+d_H(C)\geq d_H(A\cap C)+d_H(A\cup C)$.
In Section~\ref{sec:blocked} we will also use the arcs counted by
the last two terms of~\eqref{eq:cutid}. Let $\revc H$ denote the
digraph obtained by reversing every arc of $H$. We have
$d_{\revc H}(A)=d_H(V(H)\setminus A)$.

We use the max-flow min-cut theorem and integrality of maximum
flows~\cite{ff}. We recall the argument for the networks used
here. Starting with zero flow, as long as there is a path from
the source to the sink in the residual network, augment along
this path by the minimum residual capacity on it. All capacities
are nonnegative integers. Hence the flow stays integral and each
augmentation increases its value by at least one. When no such
path exists, let $A$ consist of the vertices reachable from the
source in the residual network. Every arc leaving $A$ is saturated
and every arc entering $A$ carries zero flow. Thus the value
of the flow is $d_H(A)$, proving optimality of both the flow and
the cut. Moreover, for any minimum cut the same two conditions
hold, since the net flow out of its source side equals the capacity
of the cut. Consequently, $A$ is contained in the source side
of every minimum cut. All networks on which we run this procedure
have polynomial total capacity. We can fix an order on all arcs
and find the paths deterministically in polynomial time.

We will use the following consequence. For disjoint sets
$P,Z\subseteq V(H)$, let $M_H(P,Z)$ be the least set, under
inclusion, among the sets minimizing $d_H(A)$ subject to
$P\subseteq A$ and $A\cap Z=\emptyset$. Add a new source with
an arc to every vertex of $P$ and a new sink with an arc from
every vertex of $Z$. Give each of these new arcs capacity one
more than the sum of the capacities of all arcs of $H$. Since
$P$ itself is a feasible choice of $A$, every minimum cut respects
the prescriptions. The vertices of $H$ reachable from the new
source in the residual network of a maximum flow form $M_H(P,Z)$.
This proves its existence and gives a polynomial-time algorithm
to find it.

\subsection{Expressing the two requirements by cuts}\label{sec:split}

We associate with every $v\in V(D)$ an \emph{input} $v^-$ and an
\emph{output} $v^+$. We refer to them as \emph{ports}. Let
$\inports$ and $\outports$ be the sets of inputs and outputs,
respectively, and put $\Omega=\inports\cup\outports$.
For a digraph $D'$ on $V(D)$ we define a digraph $B(D')$ on
$\Omega$ according to the problem under consideration.

\stephead{Arc connectivity.}
For each $v\in V(D)$, we have $v^-=v^+=v$. Thus
$\inports=\outports=\Omega=V(D)$ and $B(D')=D'$.

\stephead{Vertex connectivity.}
All $2n$ ports are distinct. We construct the split digraph
$B(D')$ as follows.
\begin{enumerate}
\item For every $v\in V(D)$, add an arc $v^-v^+$ of capacity one
and an arc $v^+v^-$ of capacity $\lambda+1$.
\item For every $uv\in E(D')$, add the arc $u^+v^-$ of capacity one.
\end{enumerate}
We view an arc of capacity $\lambda+1$ as $\lambda+1$ distinct
parallel unit arcs.

In both cases, a link $z=uv$ gives a unit arc from $a(z)=u^+$
to $b(z)=v^-$. We use the same name for this arc as for the link.
Thus $B(D+S)=B(D)+S$ for every $S\subseteq L$.

\begin{defn}\label{def:shore}
A set $A\subseteq\Omega$ is an \emph{admissible shore} if
$A\cap\outports\ne\emptyset$ and $\inports\setminus A\ne\emptyset$.
For a digraph $H$ on the ports, an admissible shore $A$ with
$d_H(A)=q$ is called a \emph{$q$-shore} of $H$. We say that
$H$ is \emph{$q$-feasible} if $d_H(A)\geq q$ for every admissible
shore $A$.
\end{defn}

For arc connectivity the admissible shores are exactly the
nonempty proper subsets of $V(D)$. For vertex connectivity,
the condition on the ports is important. For example, the set
$\{v^-\}$ has just one outgoing arc in the split digraph for
every $D'$, and imposes no restriction on $\lambda$.
Figure~\ref{fig:split} illustrates the construction.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[port] (v) at (0,0) {$v$};
 \node[port] (w) at (1.55,1.3) {$w$};
 \node[port] (u) at (3.1,0) {$u$};
 \draw[direct] (v)--(w);
 \draw[direct] (w)--(u);
 \draw[direct] (u) to[bend left=23] (v);
 \draw[linkarc] (v)--node[midway,above,annot] {$z$} (u);
 \node[port] (vp) at (5.05,0) {$v^+$};
 \node[port] (wm) at (6.5,1.3) {$w^-$};
 \node[port] (wp) at (8.8,1.3) {$w^+$};
 \node[port] (um) at (10.25,0) {$u^-$};
 \draw[direct] (vp)--(wm);
 \draw[direct] (wm) to[bend left=18] node[midway,above,annot] {$1$} (wp);
 \draw[direct] (wp) to[bend left=18] node[midway,below,annot] {$\lambda+1$} (wm);
 \draw[direct] (wp)--(um);
 \draw[linkarc] (vp)--node[midway,above,annot] {$z$} (um);
 \node[font=\small] at (1.55,-1.03) {The cycle and a link};
 \node[font=\small] at (7.65,-1.03) {The two paths from $v^+$ to $u^-$};
\end{tikzpicture}
\caption{On the left the dashed arc is the link $z=vu$. On the right
we show the two paths obtained after adding $z$ and the reverse arc
at $w$. Both paths have unit capacity. The remaining ports and arcs
are omitted.}
\label{fig:split}
\end{figure}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:split}
For either problem and every $S\subseteq L$, the digraph $D+S$
meets the required connectivity if and only if $B(D)+S$ is
$\lambda$-feasible.
\end{lemma}
\begin{proof}
\stephead{Arc connectivity.}
Every nonempty proper subset contains some vertex $u$ and excludes
some vertex $v$. Any family of $\lambda$ arc-disjoint paths from
$u$ to $v$ uses at least $\lambda$ distinct arcs leaving this
subset. Conversely, if every such subset has at least $\lambda$
outgoing arcs, the max-flow min-cut theorem and integrality give
$\lambda$ arc-disjoint paths for each ordered pair. This also
proves the arc deletion formulation. A shore of smaller value
can be separated from its complement by deleting all its outgoing
arcs, whereas fewer than $\lambda$ deletions leave at least one
of the paths for each pair.

\stephead{Vertex connectivity.}
Let $H=B(D)+S$. Fix distinct $u,v\in V(D)$. We first show that
the maximum number of internally vertex-disjoint paths from $u$
to $v$ in $D+S$ is the maximum flow value from $u^+$ to $v^-$ in $H$.

Given such paths in $D+S$, replace each arc $xy$ on a path by
$x^+y^-$ and use the arc $x^-x^+$ at each internal vertex $x$.
Two of the resulting paths cannot share a unit arc corresponding
to an internal vertex. They cannot share an arc corresponding to
an original arc either, since any shared arc other than $uv$ would
give a common internal vertex. The direct path $uv$ occurs at most
once. Thus sending one unit along each path gives a feasible flow.

Conversely, take an integral maximum flow and decompose it into
unit paths and cycles. We can do this by following arcs with
positive flow and subtracting one unit from each path or cycle
obtained. Discard the cycles and take the paths to be simple.
No such path can use an arc $x^+x^-$. Indeed, if $x^-$ is not
the sink, the next arc must return to $x^+$. If $x^-=v^-$, the
path must have reached $v^+$ from $v^-$, since $v^+$ is not the
source. Both cases contradict simplicity. Similarly, a path
cannot visit $u^-$ or $v^+$ internally. Therefore, suppressing
the arcs $x^-x^+$ gives directed paths from $u$ to $v$ in $D+S$.
Since the arc $x^-x^+$ has capacity one, no two such paths have
an internal vertex in common. The unit capacity of $u^+v^-$,
when present, also ensures that the direct path occurs at most
once. This proves the equality.

Now suppose that $H$ is $\lambda$-feasible. Every source side
of a cut from $u^+$ to $v^-$ is admissible. The equality just
proved and the max-flow min-cut theorem give the required paths
for each ordered pair. For the reverse direction, assume that
$D+S$ is $\lambda$-vertex-connected. Let $A$ be an admissible
shore. Choose $u^+\in A$ and $v^-\notin A$. If $u\ne v$, the
flow from $u^+$ to $v^-$ has value at least $\lambda$. If $u=v$,
the arcs from $u^+$ to $u^-$ alone have total capacity $\lambda+1$.
In either case $d_H(A)\geq\lambda$, as required.
\end{proof}

It follows that for either problem we can check $q$-feasibility,
for $0\leq q\leq\lambda$, by computing minimum cuts from $u^+$ to
$v^-$ for all distinct $u,v\in V(D)$. In the split digraph a shore
separating $u^+$ from $u^-$ already has value at least $\lambda+1$.

\stephead{The vertex deletion formulation.}
If there are $\lambda$ internally vertex-disjoint paths for every
ordered pair, fewer than $\lambda$ deletions leave a path between
every two surviving vertices in each direction. Conversely, suppose
that $H=B(D)+S$ has an admissible shore $A$ with $d_H(A)<\lambda$.
For every $v$ with $v^+\in A$ we have $v^-\in A$, by the capacity
of $v^+v^-$. Partition $V(D)$ into $C,R,Z$ according as both ports,
neither port, or only the input belongs to $A$. Both $C$ and $R$
are nonempty, and $d_H(A)=|Z|+e_{D+S}(C,R)$. If every arc from $C$
to $R$ were present, then
\[
 d_H(A)=|Z|+|C||R|\ \geq\ |Z|+|C|+|R|-1=n-1\geq\lambda .
\]
Hence there are $u\in C$ and $v\in R$ with $uv\notin E(D+S)$.
Delete $Z$ and one endpoint of each arc from $C$ to $R$, avoiding
$u$ and $v$. This is possible since $uv$ is absent. We have
deleted fewer than $\lambda$ vertices and there is now no path
from $u$ to $v$. Together with Lemma~\ref{lem:split}, this proves
the equivalence.

For completeness, suppose that we use the deletion formulation
also for $\lambda\geq n$ and only require reachability between
distinct surviving vertices. In this convention we may leave
just $u$ and $v$ by deleting the other $n-2$ vertices, for any
distinct $u,v$. Hence both $uv$ and $vu$ must be present. The
digraph with every possible arc clearly suffices. We can decide
this case by checking whether all missing arcs belong to $L$
and there are at most $k$ of them.

\stephead{Reversal and uncrossing.}
Whenever we reverse a digraph on the ports, the old inputs become outputs
and the old outputs become inputs. We keep the names of the ports,
so that the reversal of a link $z$ goes from $b(z)$ to $a(z)$.
For $A\subseteq\Omega$ write $\co A=\Omega\setminus A$. The set
$A$ is admissible in one direction if and only if $\co A$ is
admissible in the other, and $d_{\revc H}(\co A)=d_H(A)$. All
references to inputs and outputs below are with respect to the
direction currently under consideration.

Suppose $H$ is $q$-feasible and $A,C$ are $q$-shores. If they
contain a common output and omit a common input, then $A\cap C$
and $A\cup C$ are admissible. By~\eqref{eq:cutid}, both of them
are $q$-shores. In particular, any nonempty family of $q$-shores
with a common output and a common omitted input has intersection
and union of value $q$. We use this observation repeatedly.

\subsection{Iterative compression}\label{sec:compress}

We next show how to obtain a small set of ports meeting both
sides of every admissible shore of value less than $\lambda$.
If $B(D)$ is already $\lambda$-feasible, we return the empty set.
For $k\leq 1$, we can check the empty set and, when $k=1$,
each singleton from $L$ using Lemma~\ref{lem:split}. If $B(D)+L$
is not $\lambda$-feasible, we return \NO, since adding a link can
only increase cut values. If $k=|L|$ and $B(D)+L$ is
$\lambda$-feasible, we return $L$. Thus we may assume that
$2\leq k<|L|$ and $B(D)+L$ is $\lambda$-feasible.

Order $L$ as $z_1,\ldots,z_r$ and let $L_j=\{z_1,\ldots,z_j\}$
and $B_j=B(D)+(L\setminus L_j)$ for $0\leq j\leq r$. At step
$j$ we seek a set $S_j\subseteq L_j$ of size at most $k$ such
that $B_j+S_j$ is $\lambda$-feasible. Initially $S_0=\emptyset$
suffices. Suppose that we have found $S_{j-1}$. Put
$R=S_{j-1}\cup\{z_j\}$. Then $|R|\leq k+1$ and
$B_j+R=B_{j-1}+S_{j-1}$ is $\lambda$-feasible. We call $R$ a
\emph{reference solution}. We have to find $S_j$ of size at
most $k$, allowing an arbitrary intersection with $R$.

Suppose the original instance has a solution $S$. Then
$S\cap L_j$ is a solution at step $j$, since every link of
$S\setminus L_j$ belongs to $B_j$. Consequently, if any step
fails, we can return \NO. Conversely, $B_r=B(D)$ and
$L_r=L$. Hence a solution returned at the last step is a
solution to the original instance. It remains to give an
algorithm for one such compression step.

\subsection{The instance at a node of the search tree}\label{sec:node}

Fix a step $j$ and its reference solution $R$. Let $T$ consist
of the inputs and outputs of all endpoints of links in $R$.
Thus $|T|\leq 2(k+1)$ for arc connectivity and $|T|\leq 4(k+1)$
for vertex connectivity. We call the elements of $T$ \emph{terminal
ports}. We use $T$ to locate cuts. The path requirement still
applies to every ordered pair of distinct vertices of $D$.

Suppose we have already chosen a set $F^*\subseteq L_j$ of
links. At the corresponding node we have the base digraph
$B=B_j+F^*$, the set $\avail=L_j\setminus F^*$ of available
links and the remaining budget $m=k-|F^*|$. A \emph{completion}
at this node is a set $S\subseteq\avail$ for which $B+S$ is
$\lambda$-feasible. We seek a completion of size at most $m$.
We keep $T$ fixed throughout the compression step and use the
order on $\avail$ induced by the order on $L$.

In the auxiliary digraph $B+R$ we use a separate copy of each
link of $R$, even when that link already belongs to $F^*$.
This digraph contains $B_j+R$ and is therefore $\lambda$-feasible.
These extra copies will be useful for a packing argument. Only
links of $\avail$ may be chosen in a completion.

Let $A$ be an admissible shore with $d_B(A)<\lambda$. Since
$B_j+R$ is $\lambda$-feasible, at least one link of $R\setminus F^*$
leaves $A$. Its tail is a terminal output in $A$ and its head is
a terminal input outside $A$. Thus, in the original direction,
\begin{equation}\label{eq:terminal}
 d_B(A)<\lambda\quad\Longrightarrow\quad
 A\cap T\cap\outports\ne\emptyset
 \quad\text{and}\quad (T\cap\inports)\setminus A\ne\emptyset .
\end{equation}
By taking complements, the same assertion holds in the reverse
direction with the roles of inputs and outputs interchanged.
It continues to hold after adding any number of available links.

If $B$ is $\lambda$-feasible, we return the empty completion.
Otherwise, if $m=0$, we report failure. For $m\geq 1$ put
$h=\lambda-1$ and $\beta=\max\{0,\lambda-m\}$. We also report
failure if $B$ is not $\beta$-feasible. Indeed, $m$ links can
increase the value of a given cut by at most $m$. Hence, at
every node where we still have to branch, we have
\begin{equation}\label{eq:gap}
 d_B(A)\geq\beta\text{ for every admissible shore }A,
 \qquad 0\leq h-\beta\leq m-1 .
\end{equation}

\section{The algorithm for a compression step}\label{sec:algorithm}

Recall that at a node $(B,\avail,m)$ we seek a set of at most $m$
links from $\avail$ whose addition makes $B$ $\lambda$-feasible.
Assume that the stopping conditions in Section~\ref{sec:node} do
not apply. We describe a common procedure to compute the set
$\labset$ of links on which to branch. The two algorithms differ
in the prescriptions for a minimum cut and in the test used for
the heads of the links.

\subsection{Choosing the direction and the prescribed ports}\label{sec:prescriptions}

At a node we choose a direction in which to examine the tails.
We call it the \emph{first direction}. For a fixed choice, we
write $B$ for the base digraph in this direction and $\backB$
for its reversal. We orient all links accordingly and keep their
identities and their order. In particular, $a(z)$ and $b(z)$
denote the tail and the head of $z$ in the first direction. In
the reverse direction $z$ goes from $b(z)$ to $a(z)$. Whenever we
add a link in a recursive call for a completion, we use its
original direction in the input.

We prescribe a set $P\subseteq T$ to be included in the shore
and a port $t\in T\setminus P$ to be excluded from it.
We make the following choices.
\begin{enumerate}
\item For arc connectivity, try both directions as the first
direction. For each, try $P=\{p\}$ and $t$ for every ordered pair
of distinct vertices $p,t\in T$.
\item For vertex connectivity, take the original direction as
the first direction. Try every $P\subseteq T$ containing an output
and every $t\in(T\cap\inports)\setminus P$.
\end{enumerate}
In either case any shore satisfying the prescriptions is admissible.
In Section~\ref{sec:tail} we show why a single prescribed vertex
in the shore suffices in the first case.

\subsection{The test for the heads of the links}\label{sec:headtest}

For a fixed choice of the first direction, $P$ and $t$, we use
a function $\rho$ on subsets of $\avail$. Given a link $x$ and
a set $A$ of earlier links, we test whether adding $x$ to $A$
increases $\rho(A)$. The set $A$ will depend on a minimum cut.
The function itself stays fixed while we change this cut.

For vertex connectivity $\rho(A)$ is a maximum flow value in a
network with one arc into the sink for each link of $A$. We use
the same function for all choices of $P$ and $t$. For arc
connectivity $\rho(A)$ is the maximum number of links of $A$ that
can each use one unit of a quota while we pack spanning trees. It depends
on the first direction and on $p$. We give the constructions in
Sections~\ref{sec:flow} and~\ref{sec:treehead}, respectively.
We first isolate the properties needed to describe the algorithm.

In both cases $\rho$ is a nondecreasing, integer-valued submodular
function that can be evaluated in polynomial time.
We have $\rho(\emptyset)=0$ and adding one link increases the
value by at most one. Let $\widthR$ be an upper bound on
$\rho(\avail)$. We will use $\widthR=\lambda m|T|$ for vertex
connectivity and $\widthR=O(k^5)$ for arc connectivity. The
subscript refers to the second of two bipartite graphs in
Section~\ref{sec:list}.

We recall that for any submodular function $f$, sets $I\subseteq A$
and an element $x\notin A$, we have
\begin{equation}\label{eq:diminish}
 f(I\cup\{x\})-f(I)\ \geq\ f(A\cup\{x\})-f(A).
\end{equation}
Indeed, apply submodularity to $I\cup\{x\}$ and $A$. We use this
inequality to retain only a few of the earlier links when the
test fails.

\begin{lemma}\label{lem:rank}
For any $A\subseteq\avail$, we can find in polynomial time a set
$I\subseteq A$ with $|I|=\rho(I)=\rho(A)$ such that
$\rho(I\cup\{x\})=\rho(A\cup\{x\})$ for every $x\in\avail\setminus A$.
\end{lemma}
\begin{proof}
To construct $I$, start with $I=\emptyset$ and consider the
links of $A$ in order. Add a link precisely when it increases
$\rho(I)$. Each addition increases the value by one, and
$\rho(\emptyset)=0$. Hence $|I|=\rho(I)$. By~\eqref{eq:diminish},
each skipped link continues to give an increase of zero as the
set grows. Adding all skipped links one by one to the final $I$
therefore gives $\rho(I)=\rho(A)$. Now~\eqref{eq:diminish} gives
$\rho(I\cup\{x\})\geq\rho(A\cup\{x\})$, and monotonicity gives
the other inequality. This procedure uses at most $|A|+1$
evaluations of $\rho$.
\end{proof}

\subsection{Marking a link}\label{sec:mark}

Fix the first direction, $P,t$ and a link $x\in\avail$.
We seek a shore containing $P$ and excluding a set $Z$ of
ports. Initially $Z=\{t\}$. If $P\cap Z\ne\emptyset$, the
current call fails.
Otherwise, compute $M=M_B(P,Z)$ as in Section~\ref{sec:cuts}.
The requirements on $P$ and $t$ ensure that $M$ is admissible.
If $d_B(M)\geq\lambda$ or $a(x)\notin M$, this call also fails.

Suppose $d_B(M)\leq h$ and $a(x)\in M$. Let
$A(M,x)=\{z\in\avail\mid z<x\text{ and }a(z)\in M\}$. This set
includes every earlier link with its tail in $M$, irrespective of
whether it is marked. Put $A=A(M,x)$. If $\rho(A\cup\{x\})>\rho(A)$,
we mark $x$. Otherwise, compute $I$ as in Lemma~\ref{lem:rank}.
We try excluding the tail of one link of $I$ and recompute $M$.
We make a separate recursive call for each choice of this link.
Algorithm~\ref{alg:mark} returns \textbf{true} if some call marks
$x$. Throughout this procedure $B,\avail,m,T$ and $\rho$ remain fixed.

\begin{algorithm}[!htbp]
\small
\caption{Testing a link $x$ for a prescribed set $P$ and exclusions $Z$}
\label{alg:mark}
\begin{algorithmic}[1]
\Function{Mark}{$x,P,Z$}
 \If{$P\cap Z\ne\emptyset$}
   \State \Return \textbf{false}
 \EndIf
 \State $M\gets M_B(P,Z)$
 \If{$d_B(M)\geq\lambda$ or $a(x)\notin M$}
   \State \Return \textbf{false}
 \EndIf
 \State $A\gets\{z\in\avail\mid z<x\text{ and }a(z)\in M\}$
 \If{$\rho(A\cup\{x\})>\rho(A)$}
   \State \Return \textbf{true}
 \EndIf
 \State Find $I\subseteq A$ with $|I|=\rho(I)=\rho(A)$ using Lemma~\ref{lem:rank}
 \For{each $z\in I$}
    \If{\Call{Mark}{$x,P,Z\cup\{a(z)\}$}}
        \State \Return \textbf{true}
    \EndIf
 \EndFor
 \State \Return \textbf{false}
\EndFunction
\end{algorithmic}
\end{algorithm}

\begin{lemma}\label{lem:local}
For a fixed triple $x,P,t$, the call $\marklink(x,P,\{t\})$
and all its recursive calls take $(1+\widthR)^m n^{O(1)}$ time.
\end{lemma}
\begin{proof}
Consider a recursive call in which we add $a(z)$ to $Z$. By our
choice of $z$, we have $a(z)\in M$. Every minimizing shore for
the previous call contains $M$ and hence contains $a(z)$. If the
new prescriptions are consistent, none of these minimizing shores
is feasible for the new call. Thus the minimum cut value increases
by at least one. If the prescriptions are inconsistent, the new
call stops immediately.

By~\eqref{eq:gap}, the initial minimum is at least $\beta$.
A call makes recursive calls only if its minimum is at most $h$.
Therefore the number of recursive steps along a path is at most
$h-\beta+1=\lambda-\beta\leq m$, including a possible last
unsuccessful step. Each call makes at most $|I|\leq\widthR$
recursive calls. The total number of calls is at most
$\sum_{i=0}^{m}\widthR^i\leq (1+\widthR)^m$. The work at each call,
excluding its recursive calls, is polynomial by Section~\ref{sec:cuts}
and Lemma~\ref{lem:rank}.
\end{proof}

\subsection{Branching on the distinct marked links}\label{sec:branch}

Let $\labset$ consist of all link identities $x$ for which
$\marklink(x,P,\{t\})$ returns \textbf{true} for some choice
in Section~\ref{sec:prescriptions}. We make at most one branching
call for each $x\in\labset$, irrespective of the number of choices
and exclusions for which it was marked.

Algorithm~\ref{alg:solve} gives the complete procedure for a
compression step. The initial call is $\solve(B_j,L_j,k)$.
The symbol $\fail$ denotes failure. This distinguishes failure
from a successful call returning the empty set.

\begin{algorithm}[!htbp]
\small
\caption{Finding a completion of size at most $m$}
\label{alg:solve}
\begin{algorithmic}[1]
\Function{Solve}{$B,\avail,m$}
 \If{$B$ is $\lambda$-feasible}
   \State \Return $\emptyset$
 \EndIf
 \If{$m=0$ or $B$ is not $\max\{0,\lambda-m\}$-feasible}
   \State \Return $\fail$
 \EndIf
 \State $\labset\gets\emptyset$
 \For{each choice of first direction, $P,t$ in Section~\ref{sec:prescriptions}}
   \State Set up $\rho$ for this choice as in Section~\ref{sec:flow} or~\ref{sec:treehead}
   \For{each $x\in\avail$}
     \If{\Call{Mark}{$x,P,\{t\}$} in the chosen first direction}
       \State $\labset\gets\labset\cup\{x\}$
     \EndIf
   \EndFor
 \EndFor
 \For{each $x\in\labset$ in the original direction}
     \State $S'\gets\Call{Solve}{B+\{x\},\avail\setminus\{x\},m-1}$
     \If{$S'\ne\fail$}
       \State \Return $S'\cup\{x\}$
     \EndIf
 \EndFor
 \State \Return $\fail$
\EndFunction
\end{algorithmic}
\end{algorithm}

\FloatBarrier
We are left with two tasks. First, whenever the remaining budget
suffices, we have to show that $\labset$ contains a link of a
minimum completion. We prove this in Lemma~\ref{lem:found}.
Second, we have to bound $|\labset|$ even when no completion of
size at most $m$ exists. We prove this in Lemma~\ref{lem:list}.

\section{Choosing a link of a minimum completion}\label{sec:least}

In this section we start the proof of Lemma~\ref{lem:found}.
Fix a node $(B,\avail,m)$ at which Algorithm~\ref{alg:solve}
constructs $\labset$. Suppose that a completion of size at most
$m$ exists. Let $s$ be the minimum size of a completion. Thus
$1\leq s\leq m$. We first identify a link $y$ of some minimum
completion and a shore $U$ containing its tail. Our goal is to
prove that for a suitable choice of $P$ and $t$, the set $M$
in Algorithm~\ref{alg:mark} contains $U$ as long as the exclusions
avoid $U$. The choices of the minimum completion and the link $y$
are made only for the analysis.

\subsection{A least witness}\label{sec:witness}

Fix an allowed first direction. Let $S$ be any minimum completion
and $x\in S$. Recall that
$h=\lambda-1$. The digraph $B+(S\setminus\{x\})$ is $h$-feasible
since removing $x$ decreases the value of a cut by at most one.
As $S$ is minimum, this digraph has at least one $h$-shore. Every
such shore contains $a(x)$ and excludes $b(x)$, since adding the
link $x$ must increase its value. Equivalently, these shores
are precisely the $\lambda$-shores of $B+S$ that $x$ leaves.

We call each of these shores a \emph{witness} for $x$ in $S$.
All witnesses contain the output $a(x)$ and omit the input $b(x)$.
By the uncrossing observation in Section~\ref{sec:split}, their
intersection and their union are witnesses. We denote the least
witness by $U(S,x)$.

Choose a first direction, a minimum completion $S$ and a link
$y\in S$ minimizing the cardinality of $U(S,y)$ over all these
choices. Among the choices attaining the minimum, take one whose
link is earliest in our order. Break the remaining ties arbitrarily.
Put $U=U(S,y)$ and fix this first direction for the analysis.
We emphasize that we minimize over \emph{all} minimum completions.
In Section~\ref{sec:order} we will use the tie-breaking rule for
a different minimum completion.

We would like to show that a proper subset of $U$ containing
the prescribed ports has strictly larger outgoing cut value in
$B$ than $U$. A link of $S$ internal to $U$ can leave such a
subset. This link contributes to the value of the subset in
$B+S$ and contributes nothing to the value of $U$. We first
show how to account for a set of internal links simultaneously.
We will use the same argument later for cuts in the reverse
direction.

\subsection{Removing a set of internal links}\label{sec:blocked}

Let $K$ be either $B$ or $\backB$, and orient every link
of $\avail$ accordingly. Let $F\subseteq\avail$ and $H=K+F$.
Assume that $H$ is $h$-feasible and that its $h$-shores have a
least member $W$ under inclusion. We call these $h$-shores
\emph{tight}. Since $d_K(W)\leq h$, the set $W$ contains a
terminal output and excludes a terminal input by~\eqref{eq:terminal}.

\Needspace{5\baselineskip}
\begin{defn}\label{def:blocked}
Let $e\in F$ be internal to $W$. We say that $e$ is \emph{blocked}
if there is a $\lambda$-shore $C$ of $H$ such that $e$ leaves $C$
and $W\cup C$ contains every input. Otherwise, we say that $e$ is
\emph{unblocked}.
\end{defn}

The tail of $e$ is an output of both $W$ and $C$. Thus $W\cap C$
is admissible. The obstruction to applying the lower bound on cut
values to both $W\cap C$ and $W\cup C$ is that the latter may
contain all inputs. This is precisely the condition in
Definition~\ref{def:blocked}.

\begin{lemma}\label{lem:blocked}
Let $J$ be the set of blocked links of $F$ internal to $W$.
For every $Y$ with $T\cap W\subseteq Y\subsetneq W$, we have
$d_{H-J}(Y)\geq\lambda$.
\end{lemma}
\begin{proof}
Let $Y$ satisfy the assumptions of the lemma. In particular,
$Y$ contains a terminal output. Reverse all arcs of $H$ and $K$,
and write $H'=\revc H$ and $K'=\revc K$. Throughout this proof,
until we reverse back, inputs and outputs are those of $H'$.
Put $P_0=\co W$, $S'=W\setminus Y$ and $Z=P_0\cup S'=\co Y$.
Since $W$ is the least tight shore of $H$, the set $P_0$ is the
largest tight shore of $H'$. We have $S'\ne\emptyset$ and
$S'\cap T=\emptyset$. The set $Z$ contains the outputs of $P_0$
and omits at least one terminal input, since $Y$ contained a
terminal output before reversal. Thus $Z$ is admissible.

Let $J'$ consist of the links of $J$ whose reversals leave $Z$.
For $e\in J'$ let $u_e$ and $v_e$ be its tail and head in $H'$.
Since $e$ is internal to $W$, we have $u_e\in S'$ and $v_e\in Y$.
We will prove that
\begin{equation}\label{eq:remove}
                  d_{H'}(Z)\geq\lambda+|J'|.
\end{equation}
If $J'=\emptyset$, this follows because $Z$ properly contains
the largest tight shore $P_0$ and $H'$ is $h$-feasible. Suppose
henceforth that $J'\ne\emptyset$.

\stephead{Choosing a common input to exclude.}
For $e\in J'$, take the complement of a shore certifying that
$e$ is blocked in $H$. We obtain a $\lambda$-shore $C_e$ of
$H'$ with $u_e\in C_e$ and $v_e\notin C_e$. Since the original
certifying shore together with $W$ contains all the original
inputs, the sets $C_e$ and $P_0$ have no common output in $H'$.
They can, however, have common inputs.

Among the inputs in $Y$ choose one, say $z$, belonging to the
fewest sets $C_e$, counting one set for each $e\in J'$. Retain
only the sets that exclude $z$. We claim that at least one
endpoint of every $e\in J'$ belongs to a retained set. If
$z\notin C_e$, then $u_e\in C_e$ proves the claim. Otherwise
$C_e$ contains $z$ and omits the input $v_e\in Y$. By our choice
of $z$, at least as many sets contain $v_e$ as contain $z$.
As $C_e$ is counted for $z$ but not for $v_e$, some set containing $v_e$
must exclude $z$. This proves the claim.

\stephead{Merging sets with a common output.}
Whenever two retained sets share an output, replace them by
their union. To see that the union still has value $\lambda$,
let the two sets be $C$ and $C'$. Their intersection contains
a common output, and their union omits $z$. Thus both sets
$C\cap C'$ and $C\cup C'$ are admissible. Neither shares an
output with $P_0$. Since every tight shore is contained in $P_0$,
both have value at least $\lambda$ in $H'$. By~\eqref{eq:cutid}
both have value exactly $\lambda$. This justifies each replacement.

Let $D_1,\ldots,D_g$ be the final sets. They are pairwise disjoint
on outputs, though they may overlap on inputs. Each $D_i$ contains
an output in $S'$, namely the tail of a link whose retained set
was used to form $D_i$. Each $D_i$ omits $z$ and has no output in
common with $P_0$. Their union contains at least one endpoint of
each link of $J'$.

\stephead{Accounting for every link of $J'$.}
Put $Z_0=Z$ and, for $i\in[g]$, put
$Z_i=Z_{i-1}\cup D_i$ and $I_i=Z_{i-1}\cap D_i$.
The intersection $I_i$ contains an output of $S'$ and omits $z$.
Every output of $I_i$ belongs to $S'$, since $D_i$ shares
no output with $P_0$ or with any earlier $D_j$. As $S'$ avoids
$T$, the admissible shore $I_i$ has no terminal output.
By~\eqref{eq:terminal} applied to $K'$, we obtain
$d_{K'}(I_i)\geq\lambda$.

For a port $p$, let $f(p)$ be the first index $i$ such that
$p\in D_i$, and put $f(p)=\infty$ if no such index exists.
For each $e\in J'$ at least one of $f(u_e)$ and $f(v_e)$ is
finite. Assign $e$ to the smaller of these two indices. We
distinguish two cases, illustrated in Figure~\ref{fig:charges}.
\begin{enumerate}
\item Suppose that $i=f(u_e)\leq f(v_e)$. Then
$u_e\in S'\cap D_i\subseteq I_i$. The head $v_e$ is outside
$Z_0$ and belongs to no $D_j$ for $j<i$. Hence
$v_e\notin Z_{i-1}$ and $v_e\notin I_i$. This holds also when
$f(u_e)=f(v_e)$. Thus $e$ leaves $I_i$. As $e$ belongs to $F$,
it contributes one in addition to the arcs of $K'$ leaving $I_i$.
\item Suppose that $i=f(v_e)<f(u_e)$. Then
$u_e\in Z_{i-1}\setminus D_i$ and
$v_e\in D_i\setminus Z_{i-1}$. Thus $e$ contributes one to the
term $e_{H'}(Z_{i-1}\setminus D_i,D_i\setminus Z_{i-1})$
in~\eqref{eq:cutid}.
\end{enumerate}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \shift/\case in {0/1,6.2/2}{
 \begin{scope}[shift={(\shift,0)}]
  \fill[layerfill] (1.65,0) rectangle (3.25,1.75);
  \draw[ordinary,rounded corners=3pt] (0,0) rectangle (3.25,1.75);
  \draw[navyink,densely dashed,rounded corners=3pt] (1.65,-.14) rectangle (4.9,1.89);
  \node[font=\small] at (.81,1.35) {$Z_{i-1}$};
  \node[font=\small] at (2.45,1.35) {$I_i$};
  \node[font=\small] at (4.1,1.35) {$D_i$};
  \ifnum\case=1
    \node[port] (p) at (2.45,.57) {$u_e$};
    \node[port] (q) at (4.10,.57) {$v_e$};
    \node[font=\small] at (2.45,-.58) {$f(u_e)=f(v_e)=i$};
  \else
    \node[port] (p) at (.81,.57) {$u_e$};
    \node[port] (q) at (4.10,.57) {$v_e$};
    \node[font=\small] at (2.45,-.58) {$f(v_e)=i<f(u_e)$};
  \fi
  \draw[linkarc] (p)--(q);
 \end{scope}}
\end{tikzpicture}
\caption{The solid and dashed rectangles represent $Z_{i-1}$ and
$D_i$, respectively. The shaded region is $I_i$. On the left the
link leaves $I_i$ even though both endpoints first occur in $D_i$.
On the right the link goes between the two differences.}
\label{fig:charges}
\end{figure}

Let $\alpha_i$ and $\gamma_i$ be the numbers of links assigned
to $i$ in the first and the second case, respectively. Since
$d_{H'}(D_i)=\lambda$, Equation~\eqref{eq:cutid} gives
\[
\begin{aligned}
 d_{H'}(Z_{i-1})+\lambda
   &\geq d_{H'}(Z_i)+d_{H'}(I_i)+\gamma_i\\
   &\geq d_{H'}(Z_i)+\lambda+\alpha_i+\gamma_i .
\end{aligned}
\]
Every link of $J'$ has been assigned exactly once. Further,
$Z_g$ omits $z$ and properly contains $P_0$. Hence $Z_g$ is
admissible and $d_{H'}(Z_g)\geq\lambda$. Summing the above
inequalities over $i\in[g]$ yields
\[
 d_{H'}(Z)\ \geq\ d_{H'}(Z_g)+
             \sum_{i=1}^g(\alpha_i+\gamma_i)
          \ \geq\ \lambda+|J'| .
\]
This proves~\eqref{eq:remove}. Reversing back and deleting $J$,
we get $d_{H-J}(Y)=d_{H'}(Z)-|J'|\geq\lambda$.
\end{proof}

\subsection{Locating the tail of the chosen link}\label{sec:tail}

We return to the first direction. Recall the choice of $(S,y)$
and $U=U(S,y)$ in Section~\ref{sec:witness}. Let
$F_0=S\setminus\{y\}$ and $H=B+F_0$. Then $U$ is the least
$h$-shore of $H$. In particular, $d_B(U)\leq h$.

\begin{lemma}\label{lem:strict}
No link of $S$ leaving $U$ precedes $y$. Let $Y\subsetneq U$.
For arc connectivity assume that $Y\ne\emptyset$, and for vertex
connectivity assume that $T\cap U\subseteq Y$. Then
$d_B(Y)>d_B(U)$.
\end{lemma}
\begin{proof}
Let $x\in S$ leave $U$. Since $d_{B+S}(U)=\lambda$, the set
$U$ is a witness for $x$ in $S$. Thus $U(S,x)\subseteq U$.
By the choice of $U$, we have $|U(S,x)|\geq |U|$, and hence
$U(S,x)=U$. Our tie-breaking rule implies that $x$ cannot
precede $y$.

We next show that every link $e\in F_0$ internal to $U$ is
blocked in $H$. Let $C$ be a witness for $e$ in $S$. The sets
$U$ and $C$ have the common output $a(e)$, and
$b(e)\in U\setminus C$. Suppose that $U\cup C$ omits an input.
Since $U$ and $C$ are $\lambda$-shores of the $\lambda$-feasible
digraph $B+S$, uncrossing shows that $U\cap C$ is also a
$\lambda$-shore of $B+S$. The link $e$ leaves $U\cap C$. This
gives $U(S,e)\subseteq U\cap C\subsetneq U$, contradicting the
minimality of $|U|$.

Hence $U\cup C$ contains every input. In particular, $b(y)\in C$
since $b(y)$ is an input outside $U$. The link $y$ does not leave
$C$, and consequently $d_H(C)=d_{B+S}(C)=\lambda$. Thus $C$
certifies that $e$ is blocked in $H$.

\stephead{Arc connectivity.}
In this case every port is an input. If $e$ as above existed,
we would have $U\cup C=\Omega$. On reversing all arcs and links,
$\co C$ is a witness for $e$ in $S$. It is a subset of $U$ and
omits $a(e)\in U$. This contradicts the choice of $U$ over both
directions. Hence $F_0$ has no link internal to $U$. Put
$J=\emptyset$. As $Y$ is a nonempty proper subset of the least
$h$-shore of $H$, we have $d_{H-J}(Y)=d_H(Y)\geq\lambda$.

\stephead{Vertex connectivity.}
Let $J$ consist of the blocked links of $F_0$ internal to $U$.
We showed above that these are all the links of $F_0$ internal
to $U$. Since $T\cap U\subseteq Y\subsetneq U$,
Lemma~\ref{lem:blocked} gives $d_{H-J}(Y)\geq\lambda$.

In both cases every link of $F_0\setminus J$ leaving $Y$
also leaves $U$, since none is internal to $U$. As
no link of $J$ leaves $U$, we obtain
\[
\begin{aligned}
 d_B(Y)
  &=d_{H-J}(Y)-|\{e\in F_0\setminus J\mid e\text{ leaves }Y\}|\\
  &\geq\lambda-|\{e\in F_0\mid e\text{ leaves }U\}|\\
  &=\lambda-\bigl(d_H(U)-d_B(U)\bigr)
   =d_B(U)+1 .
\end{aligned}
\]
The last equality follows from $d_H(U)=h=\lambda-1$.
\end{proof}

For arc connectivity, choose $p\in T\cap U$ and put $P=\{p\}$.
For vertex connectivity, put $P=T\cap U$. In either case choose
any $t\in(T\cap\inports)\setminus U$. Since $d_B(U)\leq h$,
Equation~\eqref{eq:terminal} guarantees that $P$ contains an
output and such a $t$ exists. Algorithm~\ref{alg:solve} considers
these choices in the selected first direction.

\begin{lemma}\label{lem:contain}
If $t\in Z\subseteq\Omega\setminus U$, then $M=M_B(P,Z)$
satisfies $U\subseteq M$ and $d_B(M)\leq h$.
\end{lemma}
\begin{proof}
The set $U$ satisfies both prescriptions. Thus
$d_B(M)\leq d_B(U)\leq h$. The set $M\cup U$ also satisfies
the prescriptions, so $d_B(M\cup U)\geq d_B(M)$. By
submodularity, $d_B(M\cap U)\leq d_B(U)$. The set $M\cap U$
contains $P$. Thus it is nonempty for arc connectivity and
contains $T\cap U$ for vertex connectivity. By Lemma~\ref{lem:strict},
it cannot be a proper subset of $U$. This proves $U\subseteq M$.
\end{proof}

It follows that the call for $y$ reaches the test for its head
whenever the exclusions avoid $U$. If the test fails, we have to
show that at least one link of the set $I$ computed by the
algorithm has its tail outside $U$.

\section{Changing the links of a completion}\label{sec:states}

We continue the proof of Lemma~\ref{lem:found} at the fixed node
$(B,\avail,m)$. We will construct a set $X_1$ of ports containing
$b(y)$ such that no earlier available link with its tail in $U$
has its head in $X_1$.
We also construct sets $X_2,\ldots,X_m$. These sets will tell us
which copies of a port to consider in the flow and the packing.
The algorithm constructs none of these sets.

\subsection{Additions and deletions in the reverse direction}

We now work in the reverse direction. We keep the
names $a(z)$ and $b(z)$ of the two ports of a link $z$. Thus
the tail in this direction is $b(z)$, an output, and the head is
$a(z)$, an input. For $F\subseteq\avail$, let $H_F$ be the digraph
obtained from $\backB$ by adding the reversals of the links of
$F$. We call an $h$-shore of $H_F$ tight. Put $O=\co U$.
Recall that $F_0=S\setminus\{y\}$. By taking complements of the
witnesses for $y$ in $S$, we see that the tight shores of
$H_{F_0}$ have a least member and a largest member, and the
largest member is $O$.

We form a family $\states$ of subsets of $\avail$. We call each
$F\in\states$ a \emph{state}. For every state $F$, we will show
that $H_F$ is $h$-feasible, that $O$ is its largest tight shore
and that its tight shores have a least member, which we denote by
$W_F$. We start with $F_0$ and apply the following two rules in
all possible ways. The family $\states$ consists of the sets
obtainable by finite sequences of these rules, including the
empty sequence.
\begin{enumerate}
\item If $e\in\avail\setminus F$ has its tail in $W_F$ and its
head in $O$, and $|F|+1<s$, add $e$ to $F$.
\item If $e\in F$ is internal to $W_F$ and is unblocked in $H_F$
with respect to $W_F$, delete $e$ from $F$.
\end{enumerate}
The reason for allowing a deletion is that it gives us room to
add a different link. The next lemma shows that after a deletion
we still know a port in the new least tight shore.

\begin{lemma}\label{lem:states}
For every $F\in\states$, we have $|F|<s$ and $H_F$ is $h$-feasible.
The tight shores of $H_F$ have a least member $W_F$ and largest
member $O$. The sets $F$ and $F_0$ agree on every link that is
not internal to $O$. After an addition, the new least tight shore
contains $W_F$ and the head of the added link. After a deletion,
the new least tight shore contains the tail of the deleted link.
\end{lemma}
\begin{proof}
We use induction on the length of a sequence of rules. For
$F_0$ the assertions follow from $|S|=s$ and the observations
above. Suppose that the assertions hold for $F$. Both rules
preserve the size bound. Since $W_F\subseteq O$, they change
only links internal to $O$. It remains to verify the assertions
on cut values and tight shores.

\stephead{Adding a link.}
Let $e=uv$ be the link added, in the reverse direction. Adding
$e$ cannot decrease any cut value. Each tight shore of $H_F$
contains $W_F$ and hence contains $u$. Thus exactly those tight
shores containing $v$ remain tight. No other shore becomes tight.
In particular, $O$ remains the largest tight shore. All the
remaining tight shores contain the outputs of $W_F$ and omit the
inputs outside $O$. By uncrossing, their intersection is tight.
This is the new least tight shore, and it contains $W_F\cup\{v\}$.

\stephead{Deleting a link.}
Let $e=uv$ be the deleted link. Both its endpoints lie in $W_F$,
so every tight shore of $H_F$ remains tight. Any other admissible
shore had value at least $\lambda$ and loses at most one. Hence
$H_{F\setminus\{e\}}$ is $h$-feasible.

Consider a new tight shore $C$. We have $d_{H_F}(C)=\lambda$,
$u\in C$ and $v\notin C$. Since $e$ is unblocked, $C\cup W_F$
omits some input. The intersection $C\cap W_F$ contains the output
$u$ and is a proper subset of $W_F$, as $v\in W_F\setminus C$.
Thus both the intersection and union are admissible. The
intersection cannot have been tight in $H_F$, by the leastness of
$W_F$. It follows that
\[
 \lambda+h=d_{H_F}(C)+d_{H_F}(W_F)
 \ \geq\ d_{H_F}(C\cap W_F)+d_{H_F}(C\cup W_F)
 \ \geq\ \lambda+h .
\]
Consequently $C\cup W_F$ was tight in $H_F$ and $C\subseteq O$.
Every tight shore after the deletion, old or new, contains $u$
and is contained in $O$. Since $O$ itself remains tight, it
is still the largest tight shore. Uncrossing shows that the
intersection of all the tight shores is tight and contains $u$.
This completes the induction.
\end{proof}

\begin{observation}\label{obs:outside}
Let $F\in\states$ and $e\in\avail\setminus F$. If $e$ goes from
$W_F$ to $\Omega\setminus O$ in the reverse direction, then
$|F|=s-1$ and $F\cup\{e\}$ is a minimum completion.
\end{observation}
\begin{proof}
The link $e$ leaves every tight shore of $H_F$, so its addition
makes $H_F$ $\lambda$-feasible. Reversing back shows that
$F\cup\{e\}$ is a completion. By minimality of $s$ and
Lemma~\ref{lem:states}, $s\leq |F|+1\leq s$.
\end{proof}

\subsection{The sets associated with the layers}\label{sec:order}

We call $s-|F|$ the \emph{slack} of a state $F$. It is the number
of links we can still add before reaching the size of a minimum
completion.
For each port $v\in\Omega$ define
\[
 r_v=\max\bigl(\{0\}\cup
        \{s-|F|\mid F\in\states,\ v\in W_F\}\bigr).
\]
Thus $0\leq r_v\leq s\leq m$. For $d\in[m]$, let
$X_d=\{v\in\Omega\mid r_v\geq d\}$ and put
$X=\{(v,d)\in\Omega\times[m]\mid v\in X_d\}$. In particular,
$X_m\subseteq\cdots\subseteq X_1\subseteq O$. A port $v$ has
exactly $r_v$ copies in $X$, one in each of the first $r_v$
layers. If $m>s$, then the last $m-s$ layers of $X$ are empty.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:order}
We have $b(y)\in X_1$. For every link $z\in\avail$ preceding
$y$, if $b(z)\in X_1$, then $a(z)\notin U$.
\end{lemma}
\begin{proof}
Every tight shore of $H_{F_0}$ contains $b(y)$, since adding the
reversal of $y$ makes $H_{F_0}$ $\lambda$-feasible. Thus
$b(y)\in W_{F_0}\subseteq X_1$.

Suppose that $z<y$, $b(z)\in X_1$ and $a(z)\in U$. Choose a
state $F$ with $b(z)\in W_F$. In the reverse direction, $z$
goes from $W_F$ to a port outside $O$. If $z\in F$, then
$z\in F_0$ by Lemma~\ref{lem:states}, as $z$ is not internal to
$O$. Hence $z\in S$ and $z$ leaves $U$ in the first direction,
contradicting Lemma~\ref{lem:strict}.

Suppose that $z\notin F$. By Observation~\ref{obs:outside},
$S'=F\cup\{z\}$ is a minimum completion. On removing $z$, the
largest tight shore in the reverse direction is $O$. Hence the
least witness for $z$ in $S'$ in the first direction is
$\co O=U$. The pair $(S',z)$ attains the same minimum cardinality
as $(S,y)$ and $z$ precedes $y$. This contradicts the way we
broke ties over all minimum completions.
\end{proof}

\subsection{An example}\label{sec:example}

Consider again the directed path $u,v,w$ from the introduction.
Let $\lambda=1$, $m=2$ and let the available links, in order,
be $y=wv$ and $z=vu$. Both links are necessary and together
they suffice. We take $R=S=\{y,z\}$. For each vertex $x$ let $P_x=\{x^-,x^+\}$. For
arc connectivity $P_x=\{x\}$. In the split digraph a shore of
value zero cannot separate the two ports of a vertex.

In the original direction the least witness for $y$ is $P_w$,
whereas that for $z$ is $P_v\cup P_w$. In the arc case
the opposite direction also gives a witness of size one for
$z$. Our tie-breaking rule chooses $y$ in the original direction.
Thus in both problems $U=P_w$ and $F_0=\{z\}$.
Figure~\ref{fig:example} shows the changes in the arc case.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.98cm,y=1cm,>=Stealth]
 \foreach \x/\i in {0/0,4.3/1,8.6/2}{
    \begin{scope}[shift={(\x,0)}]
     \ifnum\i=0
       \draw[rounded corners=5pt,fill=layerfill,draw=arcblue] (2.40,-.53) rectangle (3.2,.53);
     \else
       \ifnum\i=1
         \draw[rounded corners=5pt,fill=layerfill,draw=arcblue] (-.4,-.53) rectangle (1.8,.53);
       \else
         \draw[rounded corners=5pt,fill=layerfill,draw=arcblue] (-.4,-.53) rectangle (.4,.53);
       \fi
     \fi
     \node[port] (u) at (0,0) {$u$};
     \node[port] (v) at (1.4,0) {$v$};
     \node[port] (w) at (2.8,0) {$w$};
     \ifnum\i=0
       \draw[ordinary,->] (u) -- (v);
       \draw[ordinary,->] (v) -- (w);
       \draw[special,->] (v) to[bend right=35] node[above,font=\small] {$z$} (u);
       \draw[special,->] (w) to[bend right=35] node[above,font=\small] {$y$} (v);
       \node[font=\small] at (1.4,-.93) {First direction};
     \else
       \draw[ordinary,->] (w) -- (v);
       \draw[ordinary,->] (v) -- (u);
       \ifnum\i=1
          \draw[special,->] (u) to[bend left=35] node[above,font=\small] {$z$} (v);
          \node[font=\small] at (1.4,-.93) {$H_{\{z\}}$};
       \else
          \node[font=\small] at (1.4,-.93) {$H_{\emptyset}$};
       \fi
     \fi
    \end{scope}
 }
\end{tikzpicture}
\caption{Solid arcs are base arcs. Dashed arcs are links. The first
panel shows $B+S$ and the least witness $U$ for $y$. The last
two panels show the least tight shores in the reverse direction
before and after removing $z$.}
\label{fig:example}
\end{figure}

In the reverse direction $W_{F_0}=O=P_u\cup P_v$. We claim
that $z$ is unblocked. In the arc case a shore certifying that
$z$ is blocked must contain $u,w$ and exclude $v$. But both
$uv$ and $wv$ leave this shore. In the vertex case such a shore
must contain $u^-$ and the input $w^+$ and exclude $v^+$.
In addition to the reversal of $z$, either $w^+w^-$ or $w^-v^+$
leaves this shore, according as $w^-$ is outside or inside it.
In either case the value is at least two.

We can therefore delete $z$, obtaining $W_{\emptyset}=P_u$.
The only possible addition from this state gives back $F_0$.
It follows that $X_1=P_u\cup P_v$ and $X_2=P_u$. Notice that
deleting $z$ makes its reversed tail available in the second
layer, though its reversed head occurs only in the first layer.

\subsection{When does the algorithm mark the chosen link?}\label{sec:success}

We now state the property that we need from the function $\rho$.
For the chosen first direction, $P$ and $t$, we require the
following implication for every $A\subseteq\avail$.
\begin{equation}\label{eq:gain}
 b(z)\notin X_1\text{ for every }z\in A
 \quad\Longrightarrow\quad
 \rho(A\cup\{y\})=\rho(A)+1 .
\end{equation}
We prove~\eqref{eq:gain} for the flow in Lemma~\ref{lem:increase}
and for the packing in Lemma~\ref{lem:separate}. First we explain
how it suffices.

\begin{lemma}\label{lem:found}
Suppose that Algorithm~\ref{alg:solve} reaches the construction of
$\labset$ and there is a completion of size at most $m$. If
\eqref{eq:gain} holds for the choices above, then $\labset$
contains a link of a minimum completion.
\end{lemma}
\begin{proof}
We show that $\marklink(y,P,\{t\})$ succeeds for the first
direction and the prescriptions chosen in Section~\ref{sec:tail}.
Consider a call with $t\in Z\subseteq\Omega\setminus U$. By
Lemma~\ref{lem:contain}, $M=M_B(P,Z)$ contains $U$ and has
value at most $h$. In particular $a(y)\in M$. Let $A=A(M,y)$.
If $\rho(A\cup\{y\})>\rho(A)$, this call succeeds. Otherwise
the set $I\subseteq A$ computed by Lemma~\ref{lem:rank} satisfies
$\rho(I\cup\{y\})=\rho(I)$. By~\eqref{eq:gain},
some $z\in I$ has $b(z)\in X_1$. Since $z<y$, Lemma~\ref{lem:order}
gives $a(z)\notin U$. We have $a(z)\in M$ by the definition of $A$.
Thus $t\in Z\cup\{a(z)\}\subseteq\Omega\setminus U$.
Unless an earlier recursive call already succeeds, the algorithm
makes the recursive call $\marklink(y,P,Z\cup\{a(z)\})$.

Suppose that the initial call with $Z=\{t\}$ fails. Then every
recursive call it makes fails. By the argument above, each failed
call with $t\in Z\subseteq\Omega\setminus U$ makes a further
failed call satisfying the same condition. This contradicts the
finite depth of the recursion proved in Lemma~\ref{lem:local}.
Hence the initial call succeeds and $y\in S\cap\labset$.
\end{proof}

\section{A counting inequality for the two tests}\label{sec:balance}

Our goal is to prove~\eqref{eq:gain}. We continue to work in
the reverse direction and use the sets $X_1,\ldots,X_m$ obtained
from the chosen minimum completion. Both tests use $m$ layers.
In the flow test we will count the copies of each port that
are removed from a set. In the packing test we will count the
layers in which a vertex belongs to certain parts of a partition.
In both cases we need to show that a sum of contributions from
the ports and the arcs is strictly positive. In this section we
prove this inequality independently of the two constructions.

\subsection{Choosing a state for each port}\label{sec:positions}

Fix a total order $\preceq$ on $\states$ by first comparing the
sizes of the states, smaller sizes first, and then comparing their
incidence vectors lexicographically in the order of the links.
We use the same rule to compare arbitrary subsets of $\avail$.
If $F\preceq F'$ and $e\notin F\cup F'$, then
$F\cup\{e\}\preceq F'\cup\{e\}$. Indeed, both sizes increase by
one and the same zero coordinate is changed to one in both vectors.

For each $v$ with $r_v>0$, let $F_v$ be the first state in this
order such that $v\in W_{F_v}$. By the definition of the order,
$r_v=s-|F_v|$. In particular, if $v\in W_F$ for any state $F$,
then $F_v\preceq F$ and $r_v\geq s-|F|$. When $r_v=0$ we leave
$F_v$ undefined.

Let $\mathcal E$ consist of the arcs of $\backB$ and the reversed
links of $\avail$. We distinguish all copies. For $e=uv\in\mathcal E$,
let $w_e=0$ if $e$ belongs to $\backB$, and let $w_e=1$ if $e$ is a
reversed link. For $d\in[m]$ with $d>w_e$, the flow arc starting
in layer $d$ ends in layer $d-w_e$. In the packing with root $p$,
we create a paid occurrence of $\{u,v\}$ for this $d$ only if
$u\ne p$. In this case, the occurrence belongs to the graph in
layer $d-w_e$ and uses one unit of the quota of block $(u,d)$
if selected.

We define two subsets $\pairset,\qset$ of $\mathcal E$. The first
records arcs leaving the least tight shore for the state chosen at
the tail. The second records arcs internal to the least tight shore
for the state chosen at the head, after deleting its blocked links.
For a state $F$ let $J_F$ be the set of links of $F$ blocked with
respect to $W_F$ in $H_F$. For each $e=uv\in\mathcal E$ we have
\begin{align}
 e\in\pairset
 &\quad\Longleftrightarrow\quad
 r_u>0\ \text{ and }\ e\in\delta^+_{H_{F_u}}(W_{F_u}),\label{eq:P}\\
 e\in\qset
 &\quad\Longleftrightarrow\quad
 r_v>0,\quad e\in E(H_{F_v}-J_{F_v})
           \ \text{ and }\ u\in W_{F_v}.\label{eq:Q}
\end{align}
If the required state is undefined, membership in the corresponding
set is false. In~\eqref{eq:Q} the port $v$ belongs to $W_{F_v}$
by the choice of $F_v$. The states in~\eqref{eq:P} and~\eqref{eq:Q}
can differ, so an arc can belong to both sets.

\begin{lemma}\label{lem:positions}
For an arc $e=uv\in\mathcal E$, the following statements hold.
\begin{enumerate}
\item If $e\notin\pairset$, then $r_u\leq r_v+w_e$.
\item If $e\in\qset$, then $r_u\geq r_v+w_e$.
\item If $e\in\qset\setminus\pairset$, then $F_u=F_v$ for a base
arc, and $F_u=F_v\setminus\{e\}$ for a link.
\end{enumerate}
\end{lemma}
\begin{proof}
We start with the first statement. If $r_u=0$, there is nothing
to show. Suppose $r_u>0$. If $e$ belongs to $H_{F_u}$, then
$v\in W_{F_u}$, since $u\in W_{F_u}$ and $e\notin\pairset$.
Consequently $r_v\geq s-|F_u|=r_u$.

Otherwise $e$ is a link outside $F_u$ and $w_e=1$. For $r_u=1$
the desired inequality follows from $r_v\geq 0$. Suppose
$r_u\geq 2$. If $v\notin O$, Observation~\ref{obs:outside} gives
$|F_u|=s-1$, contradicting $r_u\geq 2$. Thus $v\in O$. As
$|F_u|+1<s$, the addition rule gives the state $F_u\cup\{e\}$.
By Lemma~\ref{lem:states}, its least tight shore contains $v$.
It follows that $r_v\geq s-|F_u|-1=r_u-1$, proving the first
statement.

Next, suppose $e\in\qset$. If $e$ is a base arc, then
$u\in W_{F_v}$, so $r_u\geq s-|F_v|=r_v$. If $e$ is a link, it
is an unblocked link of $F_v$ internal to $W_{F_v}$. We may
delete $e$ from $F_v$. The new least tight shore contains $u$
by Lemma~\ref{lem:states}. Thus $r_u\geq s-|F_v|+1=r_v+1$.
This proves the second statement.

Finally, let $e\in\qset\setminus\pairset$. If $e$ is a base arc,
the first two arguments give $v\in W_{F_u}$ and $u\in W_{F_v}$.
Hence $F_v\preceq F_u$ and $F_u\preceq F_v$, implying equality.
Now suppose $e$ is a link. The deletion in the second argument
gives $F_u\preceq F_v\setminus\{e\}$. In particular,
$|F_u|<|F_v|$, so $v\notin W_{F_u}$ by our choice of $F_v$.
Since $e\notin\pairset$, we must have $e\notin F_u$. Also
$r_u\geq r_v+1\geq 2$ and $v\in W_{F_v}\subseteq O$.
We may therefore add $e$ to $F_u$. The new least tight shore
contains $v$, giving $F_v\preceq F_u\cup\{e\}$. On the other
hand, adding $e$ to both sides of
$F_u\preceq F_v\setminus\{e\}$ gives $F_u\cup\{e\}\preceq F_v$.
Consequently $F_u=F_v\setminus\{e\}$.
\end{proof}

\subsection{Summing the contributions}\label{sec:threshold}

For each port $v$ let $\alpha_v,\gamma_v$ be integers satisfying
\begin{equation}\label{eq:ag}
 0\leq\alpha_v\leq\gamma_v\leq r_v,\qquad
 \alpha_v=0\text{ if }v\in T .
\end{equation}
For $z\in\mathbb Z$ put $[z]_+=\max\{0,z\}$. For each
$e=uv\in\mathcal E$ define
\begin{equation}\label{eq:changes}
 \xi_e=
 \begin{cases}
 -\gamma_u & \text{if }e\in\pairset\setminus\qset,\\
 \alpha_v-\gamma_u & \text{if }e\in\pairset\cap\qset,\\
 [\alpha_v-\gamma_u]_+ & \text{if }e\in\qset\setminus\pairset,\\
 0 & \text{if }e\notin\pairset\cup\qset .
 \end{cases}
\end{equation}
Thus an arc of $\pairset$ can cause a loss at its tail. An arc
of $\qset$ can give a gain at its head. If the arc belongs to
$\qset\setminus\pairset$, we can count only the excess of
$\alpha_v$ over $\gamma_u$. The third statement of
Lemma~\ref{lem:positions} will allow us to bound the gains that
we miss for this reason.

\begin{lemma}\label{lem:balance}
If~\eqref{eq:ag} holds and $\gamma_v>0$ for some port $v$, then
\begin{equation}\label{eq:balance}
 \lambda\sum_{v\in\Omega}(\gamma_v-\alpha_v)
       +\sum_{e\in\mathcal E}\xi_e\ \geq\ 1 .
\end{equation}
\end{lemma}
\begin{proof}
We count each term on the left one unit at a time. For $j\in[m]$
put $C_j=\{v\in\Omega\mid\gamma_v\geq j\}$ and
$A_j=\{v\in\Omega\mid\alpha_v\geq j\}$. By~\eqref{eq:ag},
$A_j\subseteq C_j\subseteq X_1$ and $A_j\cap T=\emptyset$.
The left side of~\eqref{eq:balance} is the sum over $j\in[m]$
of the following contributions.
\begin{enumerate}
\item Each port in $C_j\setminus A_j$ contributes $\lambda$.
\item Each arc $uv\in\pairset$ with $u\in C_j$ contributes
$-1$ at its tail.
\item Each arc $uv\in\qset$ with $v\in A_j$ contributes $1$
at its head if $uv\in\pairset$ or $u\notin C_j$.
\end{enumerate}
Indeed, an arc in $\qset\setminus\pairset$ contributes $1$
at its head precisely for the integers $j$ with
$\gamma_u<j\leq\alpha_v$. There are exactly
$[\alpha_v-\gamma_u]_+$ such integers. For $uv\in\pairset$
we subtract one at $\gamma_u$ thresholds and, if the arc is
also in $\qset$, add one at $\alpha_v$ thresholds. Finally,
$v$ belongs to $C_j\setminus A_j$ for exactly $\gamma_v-\alpha_v$
values of $j$. The sets $A_j,C_j$ are defined by counts and
need not describe any one layer.

\stephead{The contribution at a fixed integer $j$.}
Fix $j$ with $C_j\ne\emptyset$. Group its ports according
to the chosen state $F_v$. For each state $F$ occurring in this
grouping, let $S_F=\{v\in C_j\mid F_v=F\}$ and $W=W_F$. Then
$S_F\subseteq W$. The number of negative contributions at
ports of $S_F$ is exactly
\begin{equation}\label{eq:loss}
 e_{H_F}(S_F,\Omega\setminus W)\leq d_{H_F}(W)=h .
\end{equation}
If $S_F$ contains a port outside $A_j$, its contribution of
$\lambda$ suffices to leave a net contribution of at least
$\lambda-h=1$ for this group.

\stephead{Groups contained in $A_j$.}
Suppose $S_F\subseteq A_j$ and put $Y=W\setminus S_F$. Then
$T\cap W\subseteq Y\subsetneq W$. By Lemma~\ref{lem:blocked} applied to
$K=\backB$ and $H=H_F$, we have $d_{H_F-J_F}(Y)\geq\lambda$.
Deleting the blocked internal links $J_F$ does not affect the
arcs from $Y$ to $\Omega\setminus W$. Thus
\begin{align*}
 \lambda &\leq d_{H_F-J_F}(Y)
     = e_{H_F-J_F}(Y,S_F)+e_{H_F}(Y,\Omega\setminus W),\\
 h &= d_{H_F}(W)
     = e_{H_F}(S_F,\Omega\setminus W)+e_{H_F}(Y,\Omega\setminus W).
\end{align*}
Subtracting gives
\begin{equation}\label{eq:one-extra}
 e_{H_F-J_F}(Y,S_F)\geq e_{H_F}(S_F,\Omega\setminus W)+1.
\end{equation}
Every arc $uv$ on the left belongs to $\qset$, since $F_v=F$,
$u\in W$ and the arc is a base arc or an unblocked internal
link of $F$. Also $v\in A_j$. Hence it contributes $1$ at $v$
unless $uv\notin\pairset$ and $u\in C_j$. We call each such
uncredited arc an \emph{exception} for the group at $j$.
Arcs counted for different groups are distinct since their heads
belong to different groups. By~\eqref{eq:loss} and~\eqref{eq:one-extra}
the group
contributes at least one minus its number of exceptions.

\stephead{Bounding all exceptions at $j$.}
Consider an exception $e=uv$ for $S_F$. Since $u\in C_j$
and $u\notin S_F$, its state differs from $F_v=F$. By
the third statement of Lemma~\ref{lem:positions}, $e$ must be a link and
$F_u=F\setminus\{e\}$. Form an undirected multigraph with
one vertex per group and one edge labeled $e$ between the
groups for $F\setminus\{e\}$ and $F$ for each exception.
Each label occurs at most once, since the head of a link
belongs to exactly one group if it lies in $C_j$.

This graph is a forest. Indeed, traversing an edge changes
the membership of precisely its label in the current state.
Along a cycle each membership would have to change an even
number of times, whereas every label on the cycle would
change just once. This also rules out a cycle of two parallel
edges. If there are $g$ groups, there are at most $g-1$
exceptions. The contribution at $j$ is therefore at least
$g-(g-1)=1$.

The contribution is zero for $C_j=\emptyset$. By assumption
$C_1$ is nonempty. Summing over $j\in[m]$ proves~\eqref{eq:balance}.
\end{proof}

\section{The flow test for vertex connectivity}\label{sec:flow}

In this section we give the function $\rho$ for
Theorem~\ref{thm:vertex} and prove that it satisfies~\eqref{eq:gain}.
At the node $(B,\avail,m)$, the digraph $B$ is a split digraph.
Recall that for this problem we always take the original direction
as the first direction.

\subsection{The layered digraph}

To test the heads of the links we work in $\backB$. Construct a
digraph $G$ with $V(G)=\Omega\times[m]$. We call $\Omega\times\{d\}$
\emph{layer $d$}. Add the following arcs, each of capacity one.
\begin{enumerate}
\item For each arc $uv$ of $\backB$ and each $d\in[m]$, add an arc
from $(u,d)$ to $(v,d)$. Make one copy for each parallel arc.
\item For each $z\in\avail$ and each $d\in\{2,\ldots,m\}$, add an
arc from $(b(z),d)$ to $(a(z),d-1)$.
\end{enumerate}
Thus for each $e=uv\in\mathcal E$ we have an arc from $(u,d)$ to
$(v,d-w_e)$ for every $w_e<d\leq m$. Figure~\ref{fig:layers}
shows the construction for the path in Section~\ref{sec:example}.
In particular, the reversal of $z$ joins $(u^-,2)$ to $(v^+,1)$.
Both copies belong to $X$, even though $(v^+,2)$ does not.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \filldraw[fill=layerfill,draw=arcblue!65,rounded corners=3pt]
      (6.72,1.65) rectangle (9.08,3.01);
  \filldraw[fill=layerfill,draw=arcblue!65,rounded corners=3pt]
      (3.12,-.65) rectangle (9.08,.71);
  \foreach \d/\alt in {1/0,2/2.3}{
    \node[anchor=east,font=\small] at (-.60,\alt) {Layer $\d$};
    \foreach \v/\dx in {w/0,v/3.6,u/7.2}{
      \node[port] (\v p\d) at (\dx,\alt) {$\v^+$};
      \node[port] (\v m\d) at (\dx+1.4,\alt) {$\v^-$};
      \draw[direct] (\v p\d) to[bend left=21] (\v m\d);
      \draw[direct,thin] (\v m\d) to[bend left=21] (\v p\d);
    }
    \draw[direct] (wm\d)--(vp\d);
    \draw[direct] (vm\d)--(up\d);
  }
  \draw[linkarc] (vm2)--node[annot,midway] {$y$} (wp1);
  \draw[linkarc] (um2)--node[annot,midway] {$z$} (vp1);
  \node[font=\small,anchor=west,text=arcblue] at (9.2,2.3) {$X_2$};
  \node[font=\small,anchor=west,text=arcblue] at (9.2,0) {$X_1$};
\end{tikzpicture}
\caption{The digraph $G$ for the directed path. The port names are
those of the original orientation. Each curved arc from $x^-$ to
$x^+$ represents two parallel arcs in the reverse direction. Dashed
arcs correspond to the two available links. The shaded regions give
$X$ in the two layers. We omit the source, the sink and their arcs.}
\label{fig:layers}
\end{figure}

Let $\markers=T\times[m]$. For $A\subseteq\avail$, obtain a
network $G_A$ from $G$ by adding a source $\sigma$, a sink $\tau$
and the following arcs.
\begin{enumerate}
\item For each $(t,d)\in\markers$, add $\lambda$ unit arcs from
$\sigma$ to $(t,d)$.
\item For each $z\in A$, add a unit arc from $(b(z),1)$ to $\tau$.
Two links with the same head give two distinct arcs into $\tau$.
\end{enumerate}
Let $\rho(A)$ be the value of a maximum flow from $\sigma$ to
$\tau$ in $G_A$. Only the arcs entering $\tau$ depend on $A$.
In particular, all the links of $\avail$ are used to construct
the arcs between layers, even if they do not belong to $A$.
The number of arcs leaving $\sigma$ is $\widthR=\lambda m|T|$,
so $\rho(A)\leq\widthR$.

For $Y\subseteq V(G)$, write $c_A(Y)$ for the capacity of the
cut with source side $\{\sigma\}\cup Y$ in $G_A$. Thus
\begin{equation}\label{eq:rho}
\begin{aligned}
 c_A(Y)&=d_G(Y)+\lambda|\markers\setminus Y|
               +|\{z\in A\mid (b(z),1)\in Y\}|,\\
 \rho(A)&=\min_{Y\subseteq V(G)}c_A(Y).
\end{aligned}
\end{equation}
No admissibility condition is imposed on $Y$.

\begin{lemma}\label{lem:flowrank}
The flow value $\rho$ satisfies the properties in
Section~\ref{sec:headtest} with $\widthR=\lambda m|T|$.
\end{lemma}
\begin{proof}
The network $G_A$ has $2nm+2$ vertices and at most
$m|E(B)|+(m-1)|\avail|+\lambda m|T|+|\avail|$ unit arcs.
These bounds are polynomial in $n$. An integral maximum flow
can therefore be computed in polynomial time. Clearly,
$\rho(\emptyset)=0$. Adding one link to $A$ adds just one unit
arc into $\tau$, so the value cannot decrease and increases by
at most one by~\eqref{eq:rho}.

We next show that $\rho$ is submodular. Let $A_1,A_2\subseteq\avail$
and let $Y_1,Y_2$ attain the minima in~\eqref{eq:rho} for
$A_1,A_2$, respectively. We claim that
\[
 c_{A_1}(Y_1)+c_{A_2}(Y_2)
 \ \geq\ c_{A_1\cup A_2}(Y_1\cap Y_2)
          +c_{A_1\cap A_2}(Y_1\cup Y_2).
\]
The arcs of $G$ satisfy the inequality by~\eqref{eq:cutid}.
Each source arc contributes equally to the two sides. The same
holds for a sink arc corresponding to a link in $A_1\cap A_2$.
A link belonging only to $A_i$ contributes to the right-hand
side only when the copy of its head belongs to $Y_1\cap Y_2$.
In this case it also contributes to $c_{A_i}(Y_i)$. This proves
the claim. By minimizing on the right-hand side we obtain
$\rho(A_1)+\rho(A_2)\geq\rho(A_1\cup A_2)+\rho(A_1\cap A_2)$.
\end{proof}

\subsection{An example of an exclusion}\label{sec:exclusion}

We illustrate how an exclusion can change the answer of the flow
test. Let $C=\{u,v_1,v_2,v_3\}$. Before splitting the vertices,
the digraph at the node has vertex set $C\cup\{p,q\}$. Each $v_i$ has an arc to every other vertex of $C$.
The only arc leaving $u$ is $uv_1$. Each of $p$ and $q$ has
an arc to every other vertex of the digraph. There are no other
arcs. Let $\lambda=m=2$, and let the available links, in order,
be $z_1=v_1p$, $z_2=v_2p$, $z_3=v_3p$, $y=up$ and $x=v_2q$.

We use $R=\{y,x\}$ as the reference solution. Indeed, after
deleting at most one vertex, if $u$ and $p$ survive, every
surviving vertex of $C$ can reach $p$ via $u$. If $u$ or $p$ is
deleted, then $v_2$ and $q$ survive. Every surviving vertex of $C$
can reach $v_2$, using $v_1$ if necessary, and then reach $q$.
Each surviving vertex among $p,q$ has arcs to all other surviving
vertices. Thus the digraph remains strongly connected. Moreover,
$y$ and $x$ are both necessary, since initially $u$ has out-degree
one and $q$ has in-degree one.

Let $B$ be the split digraph before adding $R$. Consider the call
$\marklink(y,P,\{p^-\})$ with $P=\{u^-,u^+\}$. The least
minimizing shore $M$ consists of both ports of every vertex in $C$.
Indeed, these are exactly the ports reachable from $P$ in $B$,
so every shore of value zero containing $P$ contains $M$. Thus
$A(M,y)=\{z_1,z_2,z_3\}$. All three sink arcs start at $(p^-,1)$.
This port receives two units directly from $\sigma$ and can
receive one more through $(p^+,1)$, since $p^+,p^-\in T$.
These are all the arcs entering $(p^-,1)$, as every arc between
layers ends at an original output. Therefore
$\rho(A(M,y))=\rho(A(M,y)\cup\{y\})=3$. The test fails and
$I=\{z_1,z_2,z_3\}$.

Now exclude $v_1^+$. No shore of value zero containing $P$ avoids
$v_1^+$. The set $P$ itself has value one, so the new least
minimizing shore is $P$. There is no earlier link with tail in
$P$. The flow value increases from zero to one on adding the
sink arc for $y$, and this call marks $y$.

\subsection{Why the flow value increases}\label{sec:layerproof}

Return to the link $y$ and the set $X$ of Section~\ref{sec:order}.
We want to show that if all the links of $A$ have their heads
outside $X_1$, every minimum source side in $G_A$ contains
$(b(y),1)$. We first prove a statement about $G$ that does not
depend on $A$.
\begin{lemma}\label{lem:layer}
For every proper subset $Y$ of $X$, we have
\begin{equation}\label{eq:layer}
 d_G(Y)+\lambda|\markers\cap(X\setminus Y)|>d_G(X).
\end{equation}
\end{lemma}

Passing from $X$ to $Y$ in~\eqref{eq:rho} increases the
contribution of the source arcs by
$\lambda|\markers\cap(X\setminus Y)|$. If all heads are outside
$X_1$, no arc to the sink starts in $X$. The lemma says that the
increase from the source arcs more than compensates for any
decrease in the number of arcs of $G$ leaving the set.

\begin{proof}[Proof of Lemma~\ref{lem:layer}]
Fix $Y\subsetneq X$. For each port $v$ put
$p_v=|\{d\in[m]\mid (v,d)\in X\setminus Y\}|$. Thus $Y$ has
$r_v-p_v$ copies of $v$. For $e\in\mathcal E$ and $A\subseteq V(G)$,
let $c_e(A)$ denote the number of copies of $e$ leaving $A$ in
$G$. We apply Lemma~\ref{lem:balance} with
$\gamma_v=p_v$ for each $v$, $\alpha_v=p_v$ for $v\notin T$ and
$\alpha_v=0$ for $v\in T$. These integers satisfy~\eqref{eq:ag}.
Since $Y\subsetneq X$, at least one $\gamma_v$ is positive.

\stephead{The copies of a single arc.}
Fix $e=uv\in\mathcal E$. We claim that
$c_e(Y)-c_e(X)\geq\xi_e$ for the choice above.
A copy of $e$ from layer $d$ leaves $X$ exactly when
$r_v+w_e<d\leq r_u$. Therefore $c_e(X)=[r_u-w_e-r_v]_+$.
In $Y$, at most $w_e$ copies of $u$ have no outgoing copy of
$e$. Indeed, this can happen only in the first layer and only
for a link. The other copies of $u$ have arcs to distinct copies
of $v$, since the map $d\mapsto d-w_e$ is injective. At most
$r_v-p_v$ of these head copies belong to $Y$. Hence
\begin{equation}\label{eq:arcbound}
 c_e(Y)\geq [r_u-p_u-w_e-r_v+p_v]_+ .
\end{equation}
This bound holds even if the missing copies of $u$ and $v$ are
in different layers.

We distinguish the four cases of~\eqref{eq:changes}.
\begin{enumerate}
\item If $e\in\pairset\setminus\qset$, each deleted copy of $u$
can remove at most one outgoing copy of $e$, and deleting a copy
of $v$ cannot remove one. Thus the change is at least $-p_u=-\gamma_u$.
\item If $e\in\pairset\cap\qset$, then $r_u-w_e-r_v\geq 0$
by Lemma~\ref{lem:positions}. Subtracting $c_e(X)=r_u-w_e-r_v$
from~\eqref{eq:arcbound} gives a lower bound of
$p_v-p_u\geq\alpha_v-\gamma_u$.
\item If $e\in\qset\setminus\pairset$, the first two statements
of Lemma~\ref{lem:positions} give $r_u-w_e-r_v=0$.
Now~\eqref{eq:arcbound} gives a change of at least
$[p_v-p_u]_+\geq[\alpha_v-\gamma_u]_+$.
\item If $e\notin\pairset\cup\qset$, then $c_e(X)=0$ by
Lemma~\ref{lem:positions}, and the change is nonnegative.
\end{enumerate}
This proves the claim.

\stephead{Summing over the arcs.}
Since $\gamma_v-\alpha_v$ counts missing copies at terminal
ports and is zero elsewhere, Lemma~\ref{lem:balance} gives
\[
\begin{aligned}
 d_G(Y)-d_G(X)+\lambda|\markers\cap(X\setminus Y)|
   &=\sum_{e\in\mathcal E}(c_e(Y)-c_e(X))
        +\lambda\sum_{v\in T}p_v\\
   &\geq\sum_{e\in\mathcal E}\xi_e
        +\lambda\sum_{v\in\Omega}(\gamma_v-\alpha_v)\geq 1 .
\end{aligned}
\]
This proves~\eqref{eq:layer}.
\end{proof}

It remains to use Lemma~\ref{lem:layer} for a minimum cut in $G_A$.

\begin{lemma}\label{lem:increase}
Let $A\subseteq\avail$ and suppose that $b(z)\notin X_1$ for
every $z\in A$. Then $\rho(A\cup\{y\})=\rho(A)+1$.
\end{lemma}
\begin{proof}
Let $\{\sigma\}\cup Y$ be the source side of any minimum cut in
$G_A$. We first show that $X\subseteq Y$. Suppose otherwise.
Since $Y\cap X\subsetneq X$ and no arc into $\tau$ starts in
$X$, Equation~\eqref{eq:rho} gives
\[
 c_A(Y\cap X)-c_A(X)
  = d_G(Y\cap X)-d_G(X)+\lambda|\markers\cap(X\setminus Y)|>0 ,
\]
where the strict inequality follows from Lemma~\ref{lem:layer}
applied to $Y\cap X$. By submodularity of the cut function of
$G_A$, we obtain
$c_A(Y\cup X)\leq c_A(Y)+c_A(X)-c_A(Y\cap X)<c_A(Y)$.
This contradicts the minimality of $c_A(Y)$. Hence every minimum
source side contains $X$.

By Lemma~\ref{lem:order}, we have $(b(y),1)\in X$, so $y\notin A$.
Adding $y$ to $A$ adds an arc from $(b(y),1)$ to $\tau$.
It increases the value of every minimum cut by one. Each other
cut already has value at least $\rho(A)+1$ by integrality and
cannot decrease. This proves the equality.
\end{proof}

Thus~\eqref{eq:gain} holds for vertex connectivity. By
Lemma~\ref{lem:found}, the marking procedure finds a link of a
minimum completion whenever the remaining budget suffices.
The bound on the number of marked links for this problem uses
only Sections~\ref{sec:count} and~\ref{sec:list} below.

\section{Packing forests subject to quotas}\label{sec:pack}

We now turn to Theorem~\ref{thm:arc}. Our objective is to bound the
number of links retained at a branching step independently of
$\lambda$. In Section~\ref{sec:flow} the source supplies $\lambda$
units at each terminal port in each layer. Here we will instead
pack $\lambda$ spanning trees in every layer. Each edge that we
use will either consume one unit of a quota or be one of a bounded
number of free edges. We will see that this gives the required
bound on $\rho$.

We first give a polynomial-time algorithm to pack forests when
edges in different graphs may use the same quota. We need both
the algorithm and the expression for its optimum.

\subsection{The packing problem}

Let $G_1,\ldots,G_f$ be undirected multigraphs. We regard their
vertex sets as disjoint, using copies if necessary. Let
$n_i=|V(G_i)|\geq 1$. Parallel edges are distinct and we discard
loops. We refer to an edge together with the graph in which it
appears as an \emph{occurrence}. A copy of the same edge in a
different graph is a different occurrence.

There is a set $\blockset$ of \emph{blocks}. Each block $j$ has
a quota of $c_j$ units, where $c_j$ is a nonnegative integer.
Each occurrence is either \emph{paid} and assigned to a single
block, or \emph{free}. There is also a set $A$ of \emph{tokens}.
Each token is assigned to a single block. The integer $\lambda$
in the following definition is positive.

\begin{defn}[Packing]\label{def:packing}
A packing selects some occurrences and some tokens. Each selected
occurrence gets one color from $[\lambda]$. For every $i\in[f]$
and every color, the occurrences of that color in $G_i$ form a
forest. A paid occurrence or a token, when selected, uses one
unit of its block. The total use of a block is at most its quota.
A free occurrence uses no unit of these blocks. Each occurrence
and each token can be selected at most once.
\end{defn}

Our objective is to maximize the number of selected occurrences
and tokens together. Let $\Phi(A,J)$ be this maximum when the
set of free occurrences is $J$. We keep all paid occurrences
fixed. A token has no endpoints and belongs to no forest.

For each $i\in[f]$ let $\pi_i$ be a partition of $V(G_i)$.
An occurrence in $G_i$ \emph{crosses} $\parts=(\pi_1,\ldots,\pi_f)$
if its endpoints are in different parts of $\pi_i$. Let
$x_j(\parts)$ count the paid occurrences of block $j$ crossing
$\parts$, let $x_J(\parts)$ count the free occurrences of $J$
crossing $\parts$, and let $A_j$ be the tokens of $A$ assigned to $j$.

\begin{lemma}\label{lem:pack}
A maximum packing can be computed in time polynomial in the input
size and $\lambda$. Its size is
\begin{equation}\label{eq:pack}
 \Phi(A,J)=\min_{\parts}\left\{
 \lambda\sum_{i=1}^f(n_i-|\pi_i|)+x_J(\parts)
 +\sum_{j\in\blockset}\min\{c_j,x_j(\parts)+|A_j|\}
 \right\}.
\end{equation}
\end{lemma}

\begin{proof}
Fix a packing and a tuple of partitions. In one part $P$ of
$\pi_i$ the forest of any one color has at most $|P|-1$ edges
with both endpoints in $P$. Summing over the parts and colors
gives the first term in~\eqref{eq:pack}. Every selected
occurrence still to be counted crosses the partition of its
graph. The number of free ones is at most $x_J(\parts)$. For
a block $j$ the crossing paid occurrences and tokens selected
are bounded by both $c_j$ and $x_j(\parts)+|A_j|$. Thus every
tuple gives an upper bound.

\stephead{The search for a larger packing.}
For the algorithm, give every free occurrence its own private
block of quota one. We use the word \emph{item} for an occurrence
or a token. The options of an occurrence $g$ are $(g,c)$ for
$c\in[\lambda]$. A token has exactly one option, namely the token
itself. An item is unused if none of its options is selected. A
block has a spare unit if its current use is strictly less than
its quota.

Start with the empty packing. Given the current packing, form
a directed graph on the options. Its sources are all options of
unused items whose blocks have a spare unit. We use the following
rules for its sinks and arcs.
\begin{enumerate}
\item Every unselected token is a sink. An unselected option
$(g,c)$ of an occurrence in $G_i$ is a sink if the ends of $g$
are in different components of the current forest of color $c$
in $G_i$. Otherwise, there is a unique path between them in
this forest. Add an arc from $(g,c)$ to each selected option
on this path.
\item From each selected option add arcs to all other options
of its item and to all options of every unused item assigned
to the same block.
\end{enumerate}
We find a shortest directed path from any source to any sink,
allowing a path of length zero. If one exists, write it as
$y_0,z_1,y_1,\ldots,z_t,y_t$, where the $y_i$ are unselected
and the $z_i$ are selected. We delete the $z_i$ and insert the
$y_i$. The following two arguments verify this change.

\stephead{Items and quotas.}
No two $y_i$ are options of the same item. Suppose otherwise
that $y_i$ and $y_j$ are such a pair with $i<j$. If $i=0$,
then $y_j$ itself is a source. If $i>0$, then the rule that
gives the arc from $z_i$ to $y_i$ also gives the arc from
$z_i$ to $y_j$. Either case gives a shorter path. Furthermore,
if the item of $y_i$ was already in use, then $i>0$ and $z_i$
was its selected option. Thus at most one option of each item
is selected after the change. For $i\geq 1$ the block of $y_i$
is the block of $z_i$. The only additional unit is used by
$y_0$, whose block had a spare unit.

\stephead{The forests.}
To check just the forest constraints, examine the changes in
reverse order. Insert $y_t$ first. This is allowed by the sink
condition. For $i=t-1,\ldots,0$, consider the original path
in the forest that gave the arc from $y_i$ to $z_{i+1}$.
This path contains no $z_j$ with $j>i+1$, since otherwise
$y_i$ could go directly to $z_j$ and shorten the search path.
All edges of the original forest path are therefore still
present when we consider $y_i$. By induction the current color
classes are forests, so this is the unique path between the
ends of the occurrence of $y_i$ in its color. Removing $z_{i+1}$
and inserting $y_i$ preserves that forest. This verifies all the
forest constraints. The new packing has size one more than the
old one.

\stephead{A partition when the search stops.}
Suppose no sink is reachable. Call an option reachable if it is
reachable from a source. A reachable selected option must be an
edge option since all arcs into selected options come from paths
in forests. For every $i$ and $c$, let $F_{i,c}$ consist of the
reachable selected edges of color $c$ in $G_i$, including all
vertices of $G_i$. Every reachable unselected edge option
$(g,c)$ has its endpoints connected in $F_{i,c}$. Indeed, all
selected edges of the path joining them are reachable by Rule~1.

For a reachable selected option $(g,c)$ all options $(g,c')$
with $c'\ne c$ are reachable by Rule~2. Thus the ends of $g$
are connected in \emph{every} $F_{i,c'}$, also when $c'=c$.
Following a path of reachable selected edges now shows that
all the forests $F_{i,c}$ for a fixed $i$ have the same
component partition. Take this partition as $\pi_i$. The number
of reachable selections in $G_i$ is exactly
$\lambda(n_i-|\pi_i|)$.

Consider a block with a spare unit or a reachable selection.
All options of each unused item of this block are reachable.
There is no unused token in the block, since it would be a
reachable sink. Every unused edge of this block has both ends
in the same part of its partition. The same holds for every
reachable selected edge. It follows that every crossing occurrence
and every token of this block is an unreachable selection.
For any other block all its units are in use and its selections
are unreachable. Thus the capped term of each block is at most
its number of unreachable selections. The private blocks together
give precisely the term $x_J(\parts)$ in the expression.

This tuple gives an upper bound no larger than the current
packing. The packing is therefore maximum and~\eqref{eq:pack}
follows. Each search and each change takes polynomial time in
the number of options. There are at most as many successful
searches as there are items. This proves the running-time bound.
\end{proof}

In particular, if we have only paid occurrences and no tokens,
there are $\lambda$ spanning trees in every graph satisfying
the quotas, with each occurrence used at most once, if and only
if for every $\parts$,
\begin{equation}\label{eq:criterion}
 \sum_{j\in\blockset}\min\{c_j,x_j(\parts)\}
 \ \geq\ \lambda\sum_{i=1}^f(|\pi_i|-1).
\end{equation}
Indeed, by Lemma~\ref{lem:pack} this is equivalent to attaining
$\lambda\sum_i(n_i-1)$ edges. Each forest has at most $n_i-1$
edges, with equality exactly for a spanning tree. We allow a
tree on one vertex to have no edges.

\subsection{The effect of offering more items}\label{sec:returns}

We next prove two properties of~\eqref{eq:pack}. One will let us
replace a large set of tokens by a small subset. The other will
allow us to bound the number of free copies of an edge.

\begin{lemma}\label{lem:submodular}
For fixed $J$ the function $\Phi(\cdot,J)$ is nondecreasing and
submodular. For fixed $A$ the function $\Phi(A,\cdot)$ is
nondecreasing and submodular. In either case, adding one item
increases the value by at most one.
\end{lemma}

\begin{proof}
A packing remains feasible when we offer more items. Removing
one item from the instance requires deleting at most that item
from any packing. This proves the two bounds on an increase.

We first record two facts about partitions. For two partitions
$\pi,\sigma$ of the same vertex set, let $\pi\wedge\sigma$
consist of the nonempty intersections of their parts. Let
$\pi\vee\sigma$ be the partition obtained by repeatedly merging
parts that meet, starting with all parts of $\pi$ and $\sigma$.
Then
\begin{equation}\label{eq:part-ineq}
 |\pi\wedge\sigma|+|\pi\vee\sigma|\geq|\pi|+|\sigma|.
\end{equation}
Indeed, take a bipartite graph on the parts of $\pi$ and of
$\sigma$, joining parts with nonempty intersection. Its number
of edges is $|\pi\wedge\sigma|$ and its number of components is
$|\pi\vee\sigma|$. This proves~\eqref{eq:part-ineq}. Also, an
edge crosses $\pi\wedge\sigma$ if and only if it crosses at least
one of $\pi,\sigma$. An edge crossing $\pi\vee\sigma$ crosses
both. We use these operations separately in each graph.

\stephead{Varying the tokens.}
Choose minimizing tuples $\parts,\boldsymbol{\sigma}$ for
$(A,J)$ and $(A',J)$. Evaluate~\eqref{eq:pack} for $A\cup A'$
at the common refinement and for $A\cap A'$ at the common
coarsening. The sum of the first terms does not increase
by~\eqref{eq:part-ineq}. The same holds for the free crossings
by the second fact.

For one paid block, let $x,y$ be the two original counts before
applying its quota, and $u,v$ the counts for the refinement
and coarsening, respectively. The items counted in the refinement
form the union of the two original sets of items. Those counted
in the coarsening form a subset of their intersection. Hence
$u\geq\max\{x,y\}$, $v\leq\min\{x,y\}$ and $u+v\leq x+y$.
For a quota $c$ we have
\[
 \min\{c,u\}+\min\{c,v\}\leq\min\{c,x\}+\min\{c,y\}.
\]
If $\max\{x,y\}\geq c$, this follows from the bound on $v$.
Otherwise it follows from the bound on $u+v$. Summing over all
blocks and taking minima proves
$\Phi(A\cup A',J)+\Phi(A\cap A',J)\leq\Phi(A,J)+\Phi(A',J)$.

\stephead{Varying the free occurrences.}
Now choose minimizing tuples for $(A,J)$ and $(A,J')$.
Use the common \emph{coarsening} for $J\cup J'$ and the
common \emph{refinement} for $J\cap J'$. A free occurrence
in only one of the sets is counted after the change only if
it crosses the coarsening, in which case it was already counted.
For a free occurrence in both sets the sum of the counts does
not increase. The first terms satisfy~\eqref{eq:part-ineq}, and
the paid blocks satisfy the same capped inequality as above
since the tokens are fixed. Taking minima proves the second
submodularity assertion.
\end{proof}

In particular, we can apply~\eqref{eq:diminish} to each of
the two functions in Lemma~\ref{lem:submodular}.

\section{The packing test for arc connectivity}\label{sec:treehead}

We return to a node $(B,\avail,m)$ of Algorithm~\ref{alg:solve}
for arc connectivity. Recall that $T$ is the set of endpoints of
the reference solution $R$ and $|T|\leq 2(k+1)$. We now define
the function $\rho$ used for this problem.

\subsection{The graphs, quotas and tokens}

Fix a first direction and two distinct vertices $p,t\in T$.
We use $p$ as a root. We construct a packing instance using the
\emph{reverse direction} so that the block of a link in this
construction is determined by its head in the first direction.
The instance depends on $p$ and the choice of direction. It is
the same for all choices of $t$ and all cuts that we will examine
for this $p$.

There are $m$ layers. Each layer is an undirected multigraph on
a copy of $V(B)$. For $v\in V(B)\setminus\{p\}$ and $d\in[m]$
there is a block $(v,d)$ of quota $\lambda$. We refer to its
$\lambda$ units as \emph{slots}. Make the following occurrences.
\begin{enumerate}
\item For every arc $uv$ of $\revc B$ with $u\ne p$ and every
$d\in[m]$, add a paid occurrence of $\{u,v\}$ in layer $d$,
assigned to block $(u,d)$.
\item For every available link whose reverse is $uv$ with
$u\ne p$ and every $d\in\{2,\ldots,m\}$, add a paid occurrence
of $\{u,v\}$ in layer $d-1$, assigned to block $(u,d)$.
\item Put $\eta=m|R|+1$ and $K=2\eta$. In every layer add one
free occurrence for each link of $R$, ignoring its direction.
Also add $K$ free occurrences of each unordered pair of distinct
vertices of $T$.
\end{enumerate}
In particular, for an available link the block paying for an
occurrence and the layer using it have different indices.
Figure~\ref{fig:slots} illustrates this distinction. All copies
are separate, including a free reference copy of a link that
also gives a paid occurrence. We denote the set of all free
occurrences by $J_0$. Its size is
\begin{equation}\label{eq:ell}
 \ell=m\left(|R|+K\binom{|T|}{2}\right)=O(k^5).
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[font=\small] at (1.25,2.05) {Block};
 \node[font=\small] at (6.55,2.05) {Paid occurrences};
 \node[cell,minimum width=2.35cm] (slot) at (1.25,.73) {$(u,d)$};
 \node[font=\small,align=center] at (1.25,.04) {$\lambda$ slots};
 \foreach \yy/\rightname/\numberlayer in {1.43/v/d,0/w/{d-1}} {
    \draw[rounded corners=2pt,draw=navyink!65,fill=layerfill!55]
       (4.1,\yy-.46) rectangle (9.03,\yy+.46);
    \node[port] (left\rightname) at (5.28,\yy) {$u$};
    \node[port] (right\rightname) at (7.85,\yy) {$\rightname$};
    \node[anchor=west,font=\small] at (9.14,\yy) {Layer $\numberlayer$};
 }
 \draw[ordinary] (leftv) -- node[tagtext,above] {base arc} (rightv);
 \draw[special] (leftw) -- node[tagtext,above] {link} (rightw);
 \draw[pointto] (slot.east) -- (3.85,1.43) -- (leftv.west);
 \draw[pointto] (slot.east) -- (3.85,0) -- (leftw.west);
\end{tikzpicture}
\caption{Suppose $d\geq 2$ and, in the reverse direction, $uv$ is a
base arc and $uw$ is an available link. Selecting both displayed
occurrences uses two slots of $(u,d)$. The arrows indicate which
block pays for an occurrence. The edges in the layers are undirected.}
\label{fig:slots}
\end{figure}

For example, in Section~\ref{sec:example} we have $p=w$.
The reversal of $z$ goes from $u$ to $v$. Its paid occurrence
is the edge $\{u,v\}$ in layer $1$, and it uses a slot of
$(u,2)$. This is consistent with $u\in X_2$ and $v\in X_1$,
even though $v\notin X_2$.

For $A\subseteq\avail$, we offer one token for each $z\in A$
with $b(z)\ne p$ and assign it to the block $(b(z),1)$. Distinct
links give distinct tokens even if they have the same head.
If $b(z)=p$, there is no block $(p,1)$ and we offer no token
for $z$. Thus we can select $|A|$ tokens of $A$ only if
$b(z)\ne p$ for every $z\in A$.

We write $\Phi(A,J)$ for the maximum packing size with the tokens
offered by $A$ and with free occurrences $J$. Offering or
withdrawing tokens never changes the paid occurrences of the
available links. Put
\begin{equation}\label{eq:treerho}
 \basecost=\lambda(n-1)m,\qquad
 \rho(A)=\Phi(A,J_0)-\basecost .
\end{equation}
We say a packing is \emph{complete} if every color in every
layer gives a spanning tree.

\subsection{How many tokens can we select?}

The definition of $\Phi$ allows a packing to use fewer edges
in order to select more tokens. We next show that the maximum
in~\eqref{eq:treerho} can always be attained by a complete packing.

\begin{lemma}\label{lem:baseline}
Even if the only free occurrences are the reference copies, there
is a complete packing without tokens. For every $A\subseteq\avail$,
the maximum number of tokens of $A$ in a complete packing with
$J_0$ is $\rho(A)$. The function $\rho$ satisfies the properties
in Section~\ref{sec:headtest} with $\widthR=\ell$.
\end{lemma}
\begin{proof}
\stephead{Existence of the spanning trees.}
For now keep just the free reference copies and offer no tokens.
Consider any tuple of partitions. In layer $d$, let $P$ be a
part that excludes $p$. At least $\lambda$ arcs of the reverse
of $B+R$ leave $P$. Every such base arc gives a crossing
occurrence assigned to a block $(u,d)$ with $u\in P$. Every
such reference arc gives a free crossing in that layer.
Capping the base count at $\lambda$ separately at each tail
leaves a sum of at least $\lambda$ together with the free
crossings. Indeed, if any cap decreases a count then this
block alone contributes $\lambda$.

Distinct parts in layer $d$ use disjoint sets of tails. Each
reference copy is counted at most once since it has just one
tail in the reverse digraph. The blocks and copies used in
this argument are also distinct for different layers. Thus the
last two terms of~\eqref{eq:pack} together contribute at least
$\lambda\sum_{d=1}^m(|\pi_d|-1)$. We have used only the
base occurrences and the reference copies. Adding the first
term of~\eqref{eq:pack} gives $\basecost$. This is also an
upper bound on the total number of edges, so a complete packing
exists. In particular, $\Phi(\emptyset,J_0)=\basecost$.

\stephead{The properties of the function.}
We have $\rho(\emptyset)=0$. By Lemma~\ref{lem:submodular},
$\rho$ is nondecreasing and submodular, and adding a link increases
its value by at most one. Omitting tokens with $b(z)=p$ preserves
these properties, since such a link has zero increase for every
set. The packing instance has $mn$ vertices, $m(n-1)$ paid
blocks, at most $m|E(B)|+(m-1)|\avail|$ paid occurrences,
$\ell$ free occurrences and at most $|\avail|$ tokens.
Thus $\rho$ is integer-valued and can be evaluated in polynomial
time by Lemma~\ref{lem:pack}, since $\lambda\leq n-1$ and
$m\leq k\leq n(n-1)$.

\stephead{Selecting tokens.}
Apply Lemma~\ref{lem:rank} to find $I\subseteq A$ with
$|I|=\rho(I)=\rho(A)$. The upper bound on $\rho$ is not
needed to construct $I$.
A maximum packing with $I$ has $\basecost+|I|$ items. It can
contain at most $\basecost$ edges and at most $|I|$ tokens.
Hence it is complete and selects $|I|$ tokens, one for each
link of $I$. Conversely, a complete packing with $r$ tokens
of $A$ has $\basecost+r$ items, so $r\leq\rho(A)$.
Finally, there are $\basecost$ slots in the paid blocks. If a
complete packing uses $f$ free edges, its $\basecost-f$ paid
edges leave only $f$ slots for tokens.
Consequently $\rho(A)\leq |J_0|=\ell$.
\end{proof}

\section{Making room for the chosen link}\label{sec:room}

Our goal is to prove~\eqref{eq:gain} for the function
in~\eqref{eq:treerho}. Recall the link $y$ and the choice
$P=\{p\}$, $t$ and first direction from Section~\ref{sec:tail}.
Write $a=a(y)$ and $b=b(y)$. In the reverse direction $y$ goes
from $b\in X_1$ to $a\notin O$.
\begin{lemma}\label{lem:separate}
The function $\rho$ defined in~\eqref{eq:treerho} satisfies
\eqref{eq:gain}. In particular, if $A\subseteq\avail$ and
$b(z)\notin X_1$ for each $z\in A$, we can select $\rho(A)$ tokens
of $A$ together with the token of $y$ in a complete packing with $J_0$.
\end{lemma}

\subsection{The components in a layer}\label{sec:components}

Recall that for each $d\in[m]$,
$X_d$ is the union of the sets $W_F$ with $s-|F|\geq d$.
We call these the sets \emph{contributing} to layer $d$.
Put two vertices of $X_d$ in the same component if there is a
sequence of contributing sets starting with a set containing
the first vertex and ending with one containing the second,
such that consecutive sets intersect. Write $\comps_d$ for this
partition of $X_d$. We use the empty family if $X_d=\emptyset$.

Every component of $\comps_d$ lies in $O$ and hence excludes
$p$. Further, every contributing set $W_F$ meets $T$, since
$d_{\backB}(W_F)\leq h$ and~\eqref{eq:terminal} applies in the
reverse direction. In particular, each component meets $T$.
For $d\geq 2$, each component of $\comps_d$ is contained in a
component of $\comps_{d-1}$.

For the proof of Lemma~\ref{lem:separate}, take a complete packing
with $\rho(A)$ tokens of $A$. We want to free one slot at $(b,1)$.
We will replace some edges in each layer by trees on the components
of $\comps_d$. A difficulty is that a component can contain
several vertices of $T$. We first show that we can treat these
vertices as one vertex when constructing the replacement trees.

\subsection{Free copies between vertices of a component}\label{sec:copies}

Fix $A$ as in Lemma~\ref{lem:separate} and keep the offered
tokens $A^+=A\cup\{y\}$ fixed throughout this subsection.
Write $J_{\rm ref}$ for the free reference occurrences. For distinct
vertices $x,x'$ let $J_d(x,x',N)$ denote a set of $N$ new
free copies of $\{x,x'\}$ in layer $d$. All new copies are
distinct from all existing occurrences. Recall
$\eta=m|R|+1$ and $K=2\eta$.

\begin{lemma}\label{lem:single}
Suppose $F\in\states$, $s-|F|\geq d$ and $x,x'\in W_F$ are
distinct. For every positive integer $N$,
\[
 \Phi(A^+,J_{\rm ref}\cup J_d(x,x',N))-\Phi(A^+,J_{\rm ref})\leq\eta .
\]
\end{lemma}
\begin{proof}
For $j\in[d]$ consider all states $F'$ reachable from $F$
by additions alone, including $F$, for which $s-|F'|\geq j$.
Let $Z_j$ be the union of the sets $W_{F'}$ for these states.
Then $W_F\subseteq Z_j\subseteq O$ for every $j\in[d]$,
and $Z_j\subseteq Z_{j-1}$ for $2\leq j\leq d$.

\stephead{The cuts of the sets $Z_j$.}
Each addition keeps the old least shore inside the new one and
brings the head of the added link into the new least shore,
by Lemma~\ref{lem:states}. Thus all links of $F'\setminus F$
are internal to $W_{F'}$. It follows that
$d_{H_F}(W_{F'})=d_{H_{F'}}(W_{F'})=h$. All these shores
contain $W_F$ and lie inside $O$. Repeated applications
of~\eqref{eq:cutid} in $H_F$ give $d_{H_F}(Z_j)=h$.

For $2\leq j\leq d$, suppose an available link $uv$ in the
reverse direction has $u\in Z_j$ and $v\notin Z_{j-1}$.
Choose $F'$ as above with $u\in W_{F'}$. If the link is
absent from $F'$, its head must be in $O$ by
Observation~\ref{obs:outside}, since $s-|F'|\geq j\geq 2$.
We can add the link, obtaining a state of slack at least $j-1$
whose least shore contains $v$. This contradicts $v\notin Z_{j-1}$.
If the link is in $F'\setminus F$, it is internal to $W_{F'}$,
again a contradiction. Therefore it belongs to $F$ and leaves
$Z_j$.

\stephead{A tuple of partitions.}
In each layer $j\leq d$, use $Z_j$ as one part and all vertices
outside it as singleton parts. Above layer $d$ use only singleton
parts. We evaluate~\eqref{eq:pack} by grouping the paid terms
according to the layer of the \emph{block}.

For $j\leq d$ the first term for that layer is
$\lambda(|Z_j|-1)$. The blocks outside $Z_j$ contribute at most
$\lambda(n-|Z_j|-1)$ since $p\notin Z_j$ has no block. For the
blocks in $Z_j$, a base occurrence crosses precisely when the
arc leaves $Z_j$. For $j\geq 2$ a link occurrence from such a
block crosses only if its head is outside $Z_{j-1}$, since
$Z_j\subseteq Z_{j-1}$. We just proved these links belong to
$F$ and leave $Z_j$. There are no link occurrences paid by
blocks of layer~$1$. Thus at most $d_{H_F}(Z_j)=h$ paid
crossings are charged to the blocks in $Z_j$. Excluding the
tokens in these blocks, our bound at layer $j$ is
\[
 \lambda(|Z_j|-1)+\lambda(n-|Z_j|-1)+h
       =\lambda(n-1)-1 .
\]
For each layer above $d$ we pay at most $\lambda(n-1)$ using
the quotas. All tokens are offered in layer~$1$, and $Z_1$
is a subset of $X_1$. Thus at most the one token of $y$ has
to be added to our bound. There are at most $m|R|$ crossing
reference copies. No new copy crosses, since $x,x'\in Z_d$.
We have proved
\[
  \Phi(A^+,J_{\rm ref}\cup J_d(x,x',N))
       \leq \basecost-d+1+m|R|\leq\basecost+\eta .
\]
Since $\Phi(A^+,J_{\rm ref})\geq\basecost$ by Lemma~\ref{lem:baseline},
the assertion follows.
\end{proof}

\begin{lemma}\label{lem:copies}
For each $d\in[m]$ and $C\in\comps_d$ there is a tree on
$T\cap C$ such that adding any finite number of further free
copies of its edges in layer $d$, simultaneously for all these
trees, leaves $\Phi(A^+,J_0)$ unchanged.
\end{lemma}
\begin{proof}
Fix $d$ and $C$. Join two distinct vertices $x,x'\in T\cap C$
if they lie in one contributing set or if there are two intersecting
contributing sets, one containing $x$ and the other containing
$x'$. This graph is connected. Indeed, each contributing set
contains a vertex of $T$. Take a sequence of intersecting sets
joining any two vertices of $T\cap C$ and choose one such vertex
in each set. Consecutive chosen vertices are equal or adjacent,
and the two prescribed vertices are joined to the choices in
their respective sets if they differ. Take a spanning tree of
this graph, using the empty tree edge set when $|T\cap C|=1$.

We claim that, starting with $J_{\rm ref}$, the increase in the packing
value from $N$ copies of any one tree edge is at most $2\eta$,
independently of $N$. For a pair in one set this follows from
Lemma~\ref{lem:single}. Otherwise let $w$ belong to the
intersection of the two sets. If $w$ is an endpoint, the
single-set case applies. In the other case add $N$ copies of
$\{x,w\}$ and then $N$ copies of $\{w,x'\}$. By
Lemma~\ref{lem:single} the first increase is at most $\eta$.
By submodularity in the free occurrences and the same lemma,
the second increase is also at most $\eta$. For every partition
of layer $d$ separating $x$ and $x'$, at least one of the two
pairs through $w$ crosses. Hence for each tuple of partitions
the cost of $N$ direct copies is at most that of the two sets
of $N$ copies. Taking minima in~\eqref{eq:pack} proves the claim.
In particular, $w$ need not belong to $T$.

For the fixed pair, the successive increases from adding identical
copies are nonincreasing by~\eqref{eq:diminish} and symmetry of
the copies. They are integers in $\{0,1\}$. If a copy after the
first $K=2\eta$ increased the value, the total increase would
exceed $2\eta$. Thus each further increase is zero. This remains
true in the presence of all other free copies by~\eqref{eq:diminish}.
Since $J_0$ already contains $K$ copies of each pair in each layer,
we can add all the asserted copies in any order.
\end{proof}

\subsection{The trees to be constructed}\label{sec:replace}

It remains to decide which occurrences to replace and which slots
to reserve. Recall $X=\{(u,d)\in\Omega\times[m]\mid u\in X_d\}$.
Since $p\notin X_1$, each member of $X$ is a paid block. For
$e=uv\in\mathcal E$ and $d>w_e$, its occurrence assigned to
$(u,d)\in X$ is in layer $d-w_e$. We call $(u,d)$ the
\emph{upper block} of this occurrence, even when $w_e=0$.

For an occurrence with upper block $(u,d)\in X$, we say that it
is \emph{internal} if $u$ and $v$ lie in the same component of
$\comps_{d-w_e}$. It is \emph{external} otherwise. In particular,
the classification uses the layer of the edge. Let $E(u,d)$ be
the number of external occurrences assigned to $(u,d)$, counting
also those that are not selected.

\begin{lemma}\label{lem:external}
For every $(u,d)\in X$ we have $E(u,d)\leq h$.
\end{lemma}
\begin{proof}
Choose a state $F$ with $u\in W_F$ and $s-|F|\geq d$. Consider
an occurrence of $e=uv$ assigned to $(u,d)$. If $v\in W_F$, the
set $W_F$ contributes also to layer $d-w_e$, so the occurrence
is internal. If $e$ is an available link outside $F$, then
$d\geq 2$ and $s-|F|\geq 2$. By Observation~\ref{obs:outside}
we have $v\in O$, and we can add $e$ to $F$. The resulting
least shore contains both ends and contributes to layer $d-1$.
This occurrence is again internal. Thus every external occurrence
comes from a distinct arc of $H_F$ leaving $W_F$. There are at
most $h$ such arcs.
\end{proof}

At each block in $X$ reserve one slot for every external
occurrence. In addition reserve one slot at $(b,1)$ for the
token of $y$. The latter block belongs to $X$ by
Lemma~\ref{lem:order}. The remaining quota is
\begin{equation}\label{eq:quota}
 c(u,d)=\lambda-E(u,d)-\ind[(u,d)=(b,1)],
\end{equation}
where $\ind[\cdot]$ is the indicator of the stated condition.
These quotas are nonnegative by Lemma~\ref{lem:external}.

We form one graph for each $C\in\comps_d$ and $d\in[m]$.
Its vertices are the vertices of $C$, with all vertices in
$T\cap C$ identified to a single vertex. We use precisely
the internal occurrences with upper blocks in $X$ that
belong to layer $d$ and have both endpoints in $C$. We keep
the assignment of each such occurrence to its original block.
After identifying vertices, we discard loops and keep parallel
edges. In particular, the quota of a block may be used by
occurrences in different graphs.

\begin{lemma}\label{lem:rebuild}
We can pack $\lambda$ spanning trees in each of these graphs,
simultaneously, using each occurrence at most once and respecting
the quotas in~\eqref{eq:quota}.
\end{lemma}

We prove Lemma~\ref{lem:rebuild} in Section~\ref{sec:local}.
We first show how it gives the required increase in the number
of tokens.

\begin{proof}[Proof of Lemma~\ref{lem:separate} using Lemma~\ref{lem:rebuild}]
Take a complete packing with free occurrences $J_0$ and
$\rho(A)$ tokens of $A$, as guaranteed by Lemma~\ref{lem:baseline}.
No such token uses a block of $X$, since all their heads
are outside $X_1$ in the first direction. Delete every selected
internal occurrence whose upper block is in $X$. This includes
occurrences that would become loops upon identifying vertices.

Use Lemma~\ref{lem:rebuild} to add the new trees. Give the
$\lambda$ trees in each graph different colors from $[\lambda]$.
Use each occurrence with its original endpoints. For each component
$C$ in layer $d$, add a fresh copy of the tree on $T\cap C$ from
Lemma~\ref{lem:copies} in each color. Thus in each color all
vertices of $C$ are connected. Indeed, the tree on $T\cap C$
connects all vertices that were identified, and the lifted
spanning tree connects the remaining vertices to them.

Every removed edge now has its ends connected in the same layer
and color as before its deletion. Each old spanning tree therefore
becomes a connected spanning graph. Keep a spanning tree of
each of these graphs. All paid occurrences used for the new trees
came from the internal occurrences that we made available by the
deletion. Thus none of them conflicts with a retained occurrence.
The external occurrences that were retained fit in their reserved
slots, and the new paid occurrences respect~\eqref{eq:quota}.
Outside $X$ we did not increase the use of any block.

We can now select the token of $y$ at $(b,1)$, keeping all old
tokens. With the extra free copies this gives at least
$\basecost+\rho(A)+1$ items. Lemma~\ref{lem:copies} applies to
the offered set $A\cup\{y\}$, so the maximum with $J_0$ alone
is at least this large. Hence $\rho(A\cup\{y\})\geq\rho(A)+1$.
The opposite inequality follows from Lemma~\ref{lem:submodular}.
By Lemma~\ref{lem:baseline}, there is a complete packing with
$J_0$ selecting $\rho(A)+1$ tokens from $A\cup\{y\}$. At most
$\rho(A)$ of them can belong to $A$, so one is the token of $y$.
\end{proof}

\section{Packing the replacement trees}\label{sec:local}

In this section we prove Lemma~\ref{lem:rebuild} and complete
the proof that the algorithm marks a link of a minimum completion.
Recall that for each $C\in\comps_d$ we have identified $T\cap C$
to one vertex. We will verify the partition inequality
in~\eqref{eq:criterion} for the resulting graphs. To this end,
we first restrict the partitions that we have to consider. We
then apply Lemma~\ref{lem:balance} to the layers in which a
vertex belongs to particular parts of these partitions.

\subsection{What a partition has to pay for}\label{sec:pay}

Fix an arbitrary partition of each graph in
Lemma~\ref{lem:rebuild}. Lift it to a partition
$\pi_{d,C}$ of $C$ by putting back the vertices of $T\cap C$
in the part containing the identified vertex. We call this part
the \emph{reference part} of $C$. All other parts are called
\emph{ordinary parts}. Let
$N_0=\sum_{d=1}^m\sum_{C\in\comps_d}(|\pi_{d,C}|-1)$ be the
total number of ordinary parts.

For each $(u,d)\in X$ let $x(u,d)$ count its internal
occurrences crossing the partition of their own graph. A loop
created by identification has both ends in the reference part
and makes no contribution. By~\eqref{eq:criterion}, our task is
to prove
\begin{equation}\label{eq:goal}
 \sum_{(u,d)\in X}\min\{c(u,d),x(u,d)\}\geq\lambda N_0 .
\end{equation}
Recall that the quota $c(u,d)$ in~\eqref{eq:quota} already
accounts for the reserved slots. To keep track of these deductions,
put
\begin{equation}\label{eq:gross}
 g(u,d)=\min\{c(u,d),x(u,d)\}+E(u,d)+\ind[(u,d)=(b,1)] .
\end{equation}
We call the block \emph{full} if $x(u,d)\geq c(u,d)$, including
equality. Thus a full block contributes $g(u,d)=\lambda$.
For any other block we count all its internal crossings, all
its external occurrences and the extra reservation, if present.

We assign the quantity $g(u,d)$ to the part containing $u$
in layer $d$. This assignment is according to the upper block,
even if an occurrence is used in layer $d-1$.
Let $G_{\rm ref}$ be the sum assigned to reference parts and put
$E_*=\sum_{(u,d)\in X}E(u,d)$.

\begin{lemma}\label{lem:ordinary}
For each ordinary part $P$ in layer $d$,
$\sum_{u\in P}g(u,d)\geq\lambda$.
\end{lemma}
\begin{proof}
If some block of this part is full, it alone contributes $\lambda$.
Otherwise $P$ is disjoint from $T$, so at least $\lambda$ base
arcs leave $P$ in $\backB$ by~\eqref{eq:terminal}. Each such arc has
a paid occurrence in layer $d$. If its head is in the same
component as $P$, the occurrence crosses the partition of that
component. Otherwise it is external. Since the blocks are not
full, each of these distinct occurrences is counted.
\end{proof}

By~\eqref{eq:gross} and Lemma~\ref{lem:ordinary}, the left side
of~\eqref{eq:goal} is at least $\lambda N_0+G_{\rm ref}-E_*-1$.
Thus $G_{\rm ref}\geq E_*+1$ suffices.

\subsection{Choosing nested partitions}\label{sec:nested}

An occurrence of a link paid for at $(u,d)$ belongs to layer
$d-1$. To count it, we would like to know that if $u$ is in a
reference part in layer $d$, it is also in one in layer $d-1$.
Arbitrary partitions need not have this property. We show that
it suffices to consider partitions that do.

For each $d\in[m]$, combine the lifted partitions $\pi_{d,C}$
for $C\in\comps_d$, and add each vertex outside $X_d$ as a
singleton. This gives a partition $\pi_d$ of $V(B)$. We call
a tuple $\parts=(\pi_1,\ldots,\pi_m)$ \emph{admissible} if
it arises in this way. Equivalently, outside $X_d$ it has
only singletons, each part within $X_d$ belongs to a single
component of $\comps_d$, and all the vertices in $T\cap C$
belong to one part for each $C\in\comps_d$. Write
$g_{\parts}(u,d)$ and $N_0(\parts)$ for the quantities defined
above for this tuple. In particular,
\begin{equation}\label{eq:num-parts}
 N_0(\parts)=\sum_{d=1}^m
    \bigl(|\pi_d|-(n-|X_d|)-|\comps_d|\bigr).
\end{equation}
Consider the quantity
\begin{equation}\label{eq:objective}
 \Delta(\parts)=\sum_{(u,d)\in X}g_{\parts}(u,d)-\lambda N_0(\parts).
\end{equation}
As $E_*$ is independent of the partitions,~\eqref{eq:goal}
is equivalent to $\Delta(\parts)\geq E_*+1$.

\begin{lemma}\label{lem:nested}
Among the admissible tuples minimizing $\Delta$, there is one
in which $\pi_{d+1}$ refines $\pi_d$ for every $1\leq d<m$.
\end{lemma}
\begin{proof}
We first express each block contribution using partitions of the
whole vertex set. For $(u,d)\in X$ let $B_d(u,\parts)$ be
the set of base arcs of $\backB$ with tail $u$ whose ends are
separated by $\pi_d$. For $d\geq 2$ let $L_d(u,\parts)$ be
the available links with tail $u$ in the reverse direction
whose ends are separated by $\pi_{d-1}$. Put
$L_1(u,\parts)=\emptyset$ and
$D_d(u,\parts)=B_d(u,\parts)\cup L_d(u,\parts)$.

An external occurrence always has its endpoints separated in
the layer to which it belongs. Indeed, its tail is in that
layer's set $X_{d-w_e}$, and its head is outside the component
of the tail. An internal occurrence has its ends separated
exactly when it crosses the partition of that component. By
\eqref{eq:quota} and~\eqref{eq:gross} we therefore have
\begin{equation}\label{eq:block-form}
 g_{\parts}(u,d)=\min\{\lambda,\,
      |D_d(u,\parts)|+\ind[(u,d)=(b,1)]\}.
\end{equation}
We also have $r_b=1$. To see this, recall that in the reverse
direction $y$ goes from $b$ to $a\notin O$. The link $y$ is
absent from $F_0$ and hence from every state by
Lemma~\ref{lem:states}. For any $F$ with $b\in W_F$,
Observation~\ref{obs:outside} applied to $y$ gives $|F|=s-1$.
Such a state exists since $b\in W_{F_0}$.

\stephead{Two new tuples.}
Choose a tuple $\parts$ minimizing $\Delta$, and subject to
this minimizing $\sum_d|\pi_d|$. Use the partition operations
of Section~\ref{sec:returns} to form
$\parts^+$ and $\parts^-$ as follows.
\[
 \pi_d^+=
 \begin{cases}
   \pi_d\vee\pi_{d+1} & d<m,\\
   \pi_m & d=m,
 \end{cases}
 \qquad
 \pi_d^-=
 \begin{cases}
   \pi_1 & d=1,\\
   \pi_{d-1}\wedge\pi_d & d>1 .
 \end{cases}
\]
Both tuples are admissible. Indeed, every component in layer
$d+1$ is contained in a component in layer $d$. Hence the
coarsening at $d$ merges only parts of the same component
and keeps vertices outside $X_d$ as singletons. For the
refinement at $d>1$, the vertices in $T\cap C$ for
$C\in\comps_d$ already lie together in both partitions, so
they stay together. The other requirements are preserved by
refinement. By~\eqref{eq:part-ineq} applied to consecutive
partitions and~\eqref{eq:num-parts},
\begin{equation}\label{eq:moreparts}
 N_0(\parts^+)+N_0(\parts^-)\geq 2N_0(\parts).
\end{equation}

\stephead{Pairing the blocks.}
Fix $u$ with $r_u>0$. For every $1\leq d<r_u$, compare block
$(u,d)$ of $\parts^+$ and block $(u,d+1)$ of $\parts^-$ with
the two original blocks. The following relations hold.
\begin{align*}
 D_d(u,\parts^+)&\subseteq
       D_d(u,\parts)\cap D_{d+1}(u,\parts),\\
 D_{d+1}(u,\parts^-)&=
       D_d(u,\parts)\cup D_{d+1}(u,\parts).
\end{align*}
For base arcs these are the crossing properties of the coarsening
and the refinement of $\pi_d,\pi_{d+1}$. For links when $d\geq 2$,
they follow from the same properties for $\pi_{d-1},\pi_d$.
When $d=1$, the first set has no links and the links in the
second are tested against $\pi_1^-=\pi_1$, as required.

Since $r_b=1$, none of the paired blocks has the extra
reservation in~\eqref{eq:block-form}. The capped inequality
in the proof of Lemma~\ref{lem:submodular} gives
\[
 g_{\parts^+}(u,d)+g_{\parts^-}(u,d+1)
 \leq g_{\parts}(u,d)+g_{\parts}(u,d+1).
\]
The two unpaired blocks are $(u,1)$ of $\parts^-$ and
$(u,r_u)$ of $\parts^+$. The first has unchanged contribution.
The contribution of the second cannot increase, since every
partition used for its tests has only been coarsened or left
unchanged. This also covers $r_u=1$, including the reservation
at $(b,1)$.

Sum over all vertices and combine with~\eqref{eq:moreparts}.
We obtain $\Delta(\parts^+)+\Delta(\parts^-)\leq 2\Delta(\parts)$.
Both new tuples must therefore minimize $\Delta$. But
$\pi_d^+$ is a coarsening of $\pi_d$ for every $d$. By our
second minimization, no such coarsening can be strict.
Thus $\pi_d\vee\pi_{d+1}=\pi_d$ for each $d<m$, which proves
the lemma.
\end{proof}

Fix a minimizing tuple as in Lemma~\ref{lem:nested}. If
$N_0=0$,~\eqref{eq:goal} holds for this tuple and hence for
every tuple. We may therefore suppose $N_0>0$. If $u$ is in
a reference part in layer $d\geq 2$, it is in the same part
as some vertex of $T$. They remain together in layer $d-1$,
so $u$ is in a reference part there as well.

\subsection{Counting occurrences at reference parts}\label{sec:charges}

For a vertex $v$, let $\alpha_v$ be the number of layers in
which $v$ belongs to an ordinary part. Let $\gamma_v$ count
these layers and also those in which $v$ belongs to a reference
part and $(v,d)$ is full. We count only layers with $v\in X_d$.
Since every vertex in $T\cap X_d$ belongs to a reference part
in layer $d$, these integers satisfy~\eqref{eq:ag}. In particular,
$\alpha_v=0$ for $v\in T$.
For a fixed $v$, there are $\gamma_v-\alpha_v$ full blocks in
reference parts and $r_v-\gamma_v$ other blocks in reference
parts.

For every base arc or available link $e=uv$ in the reverse
direction, let $E_e$ be the number of its external occurrences
with upper blocks in $X$. Let $t_e$ count its occurrences
assigned to nonfull blocks of reference parts that are external
or are internal and cross the partition of their component.
All the sums over arcs below include the base arcs and the
available links, each taken in the reverse direction. We have
\begin{equation}\label{eq:basiccount}
  E_*=\sum_e E_e,\qquad
  G_{\rm ref}\geq \lambda\sum_v(\gamma_v-\alpha_v)+\sum_e t_e .
\end{equation}
Indeed, on the right we have ignored only a possible extra
reservation at a nonfull block of a reference part.

We use the sets $\pairset$ and $\qset$ defined in
Section~\ref{sec:positions}. Recall that $F_v$ is the first
state whose least tight shore contains $v$, whenever $r_v>0$.

\begin{lemma}\label{lem:edgecounts}
For each $e=uv\in\mathcal E$, we have $t_e-E_e\geq\xi_e$, where
$\xi_e$ is defined in~\eqref{eq:changes}.
\end{lemma}
\begin{proof}
An external occurrence is counted in $t_e$ unless its upper
block is among the $\gamma_u$ excluded blocks at $u$. There is
at most one occurrence of $e$ per upper block. This gives
$t_e\geq E_e-\gamma_u$.

If $r_u=0$ there is no occurrence with upper block in $X$.
Otherwise $F_u$ witnesses $u$ at every layer $d\leq r_u$.
The proof of Lemma~\ref{lem:external}, applied to this state at
each such layer, shows that only arcs of $H_{F_u}$ leaving
$W_{F_u}$ can have an external occurrence. Thus $E_e=0$ when
$e\notin\pairset$.

Now suppose $e\in\qset$. Both endpoints belong to $W_{F_v}$
and $r_u\geq r_v+w_e$ by Lemma~\ref{lem:positions}.
The occurrences in question have upper layers from $w_e+1$
through $r_u$. When $d-w_e\leq r_v$, the set $W_{F_v}$ contributes
to layer $d-w_e$, so the occurrence is internal. When
$d-w_e>r_v$, the head is absent from $X_{d-w_e}$, so the
occurrence is external. Consequently $E_e=r_u-w_e-r_v$.

Among the $r_u-\gamma_u$ nonfull blocks at $u$ in reference
parts, at most $w_e$ have no occurrence of $e$. An occurrence
present but uncounted by $t_e$ must be internal with both ends
in the same part at layer $d-w_e$. By Lemma~\ref{lem:nested}
and the choice of the tuple, $u$ is in a reference part in
layer $d-w_e$, including when $w_e=1$. Thus this occurrence
can be uncounted only if $v$ is in a reference part in that
layer as well. There are $r_v-\alpha_v$ such layers and the
map $d\mapsto d-w_e$ is injective. It follows that
\[
 t_e\geq r_u-\gamma_u-w_e-(r_v-\alpha_v)
       =E_e+\alpha_v-\gamma_u .
\]

For $e\in\pairset\setminus\qset$ the bound $-\gamma_u$
suffices. For $e\in\pairset\cap\qset$ we have just obtained the
bound $\alpha_v-\gamma_u$. If $e\notin\pairset$, we also know
that $E_e=0$, so $t_e-E_e\geq 0$. This gives
$[\alpha_v-\gamma_u]_+$ for $e\in\qset\setminus\pairset$ and
zero for every remaining arc. These are precisely the four bounds
in~\eqref{eq:changes}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:rebuild}]
It suffices to prove~\eqref{eq:goal} for the minimizing tuple
fixed after Lemma~\ref{lem:nested}. Recall that the case $N_0=0$
is immediate. Otherwise there is an ordinary part and hence some
$v$ with $\gamma_v\geq\alpha_v>0$. By~\eqref{eq:basiccount}
and Lemmas~\ref{lem:edgecounts} and~\ref{lem:balance}, we obtain
\[
\begin{aligned}
 G_{\rm ref}-E_*
  &\geq \lambda\sum_v(\gamma_v-\alpha_v)+\sum_e(t_e-E_e)\\
  &\geq \lambda\sum_v(\gamma_v-\alpha_v)+\sum_e\xi_e\geq 1 .
\end{aligned}
\]
Each of the $N_0$ ordinary parts contributes at least $\lambda$
by Lemma~\ref{lem:ordinary}. Hence~\eqref{eq:gross} gives
\[
 \sum_{(u,d)\in X}\min\{c(u,d),x(u,d)\}
 \ \geq\ \lambda N_0+G_{\rm ref}-E_*-1
 \ \geq\ \lambda N_0 .
\]
This proves~\eqref{eq:goal} for our minimizing tuple.
Lemma~\ref{lem:nested} and~\eqref{eq:objective} imply that it
holds for every tuple. The criterion in~\eqref{eq:criterion}
now gives the required spanning trees.
\end{proof}

This completes the proof of Lemma~\ref{lem:separate}. Thus the
packing also satisfies~\eqref{eq:gain}, and Lemma~\ref{lem:found}
applies to arc connectivity.

\section{A counting argument using perfect matchings}\label{sec:count}

The preceding sections establish that the algorithm marks a
suitable link if the budget suffices. We still need to bound
the number of distinct marked links at an arbitrary node.
Suppose that the first direction, the function $\rho$ and the
set $M$ were fixed. Consider all links with tails in $M$ in
order. Each marked link increases the value of $\rho$ on the
prefix by one. Hence at most $\widthR$ links are marked. In our
algorithm $M$ can depend on the link, the initial prescriptions
and all the subsequent exclusions.

Fix the first direction and the function $\rho$. Consider two
marked links $z<x$ and a successful test for $x$
using $M$. Either $a(z)\notin M$ or $z\in A(M,x)$. We will use
one bipartite graph to account for the first case and another
bipartite graph to account for the second case. The following
counting argument allows us to combine the bounds from these two
graphs. It is used only in the analysis. The algorithm does not
enumerate the perfect matchings.

\subsection{Matchings with prescribed columns}\label{sec:columns}

Let a bipartite graph have a fixed set of \emph{rows} on one
side. On the other side we have fixed columns and a collection
of types of additional columns. A type specifies its neighboring
rows. For every allowed assignment of a row to a column we
specify a \emph{tag} from a finite set. Several assignments may
have the same tag. A copy of a column has the same neighbors
and the same tag at each neighbor as the original column.
When we use two copies, we distinguish their positions even
if they have the same type.

Suppose the number of rows exceeds the number of fixed columns
by $b\geq 1$. We call $b$ the \emph{width}. For a list $D$ of
$b$ additional columns, let $\mathcal H(D)$ be the perfect
matchings between the rows and the fixed columns together with
the positions in $D$. For a matching $P$, let $\tau(P)$ record
the multiset of its tags. We fix an order of the tags and
write a multiset as the list of multiplicities in this order.
Addition of multisets means addition of the corresponding
multiplicities.

\begin{defn}\label{def:positive}
A list $D$ of $b$ additional columns is \emph{positive} if for
some multiset $\mu$ the number of matchings $P\in\mathcal H(D)$
with $\tau(P)=\mu$ is odd.
\end{defn}

In particular, positivity implies the existence of a perfect
matching. If different row--column assignments have different tags,
then the multiset of tags determines the matching. On the other hand,
if two additional positions are copies of one type, interchanging
their assigned rows pairs up the matchings with any given
multiset. Such a list is never positive.

\subsection{Switching an alternating path}\label{sec:switch}

We use $D+x$ to append a separate position of type $x$ to a list
$D$. Let $Q$ consist of $b$ distinct auxiliary columns
$q_1,\ldots,q_b$, called dummy columns. Write $Q-q_j$ for the
list after removing position $j$. For two lists $D,D'$ of
length $b$, let $N_\mu(D,D')$ count the ordered pairs
$(P,P')\in\mathcal H(D)\times\mathcal H(D')$ with
$\tau(P)+\tau(P')=\mu$.

\begin{lemma}\label{lem:switch}
For every list $D$ of $b-1$ columns, every additional column
$x$ and every multiset $\mu$,
\begin{equation}\label{eq:switch}
 N_\mu(D+x,Q)\ \equiv\
 \sum_{j=1}^b N_\mu(D+q_j,(Q-q_j)+x)\pmod 2 .
\end{equation}
\end{lemma}
\begin{proof}
Consider a pair of matchings counted on the left. Draw the
matchings together, identifying the rows and the fixed columns.
Keep all additional positions separate. Color the edges of the
first matching blue and those of the second matching red. If
both matchings use the same edge, keep two copies of different
colors. Each row and each fixed column has one edge of each
color. Each additional position has degree one.

Start with the position $x$ and follow the alternating path
from it. The path ends at an additional position of the second
matching, since both ends are columns and the path has even
length. Write $q_j$ for its other end. Interchange the two
colors on the path. This gives a pair of perfect matchings with
additional lists $D+q_j$ and $(Q-q_j)+x$. The total multiset
of tags is unchanged, since the same row-column assignments
occur in the pair.

We now examine \emph{all} pairs in the sum on the right.
In a pair indexed by $j$, follow the alternating path starting
at $q_j$ in the first matching. There are two possibilities,
shown in Figure~\ref{fig:switch}.
\begin{enumerate}
\item The other end is $x$. Switching the path gives a pair
on the left. This is the inverse of the operation above.
\item The other end is $q_i$ for some $i\ne j$. Switching the
path gives a pair in the summand indexed by $i$. In this pair
the path starting at $q_i$ ends at $q_j$, so switching again
gives back the original pair. The two pairs are distinct
because their indices differ. They have the same multiset
of tags.
\end{enumerate}
The first case accounts for exactly the pairs on the left.
The pairs in the second case occur in disjoint pairs for each
$\mu$. This proves~\eqref{eq:switch}.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \dx/\last/\num in {0/x/1,6.5/{q_i}/2}{
  \begin{scope}[shift={(\dx,0)}]
   \node[port,draw=arcblue] (a) at (0,.2) {$q_j$};
   \node[port] (b) at (1.17,1.13) {$r$};
   \node[port] (c) at (2.34,.2) {$f$};
   \node[port] (d) at (3.51,1.13) {$r'$};
   \node[port,draw=linkred] (e) at (4.68,.2) {$\last$};
   \draw[ordinary] (a)--(b) (c)--(d);
   \draw[special] (b)--(c) (d)--(e);
   \ifnum\num=1
     \node[font=\small] at (2.34,-.57) {Switch back to the original pair};
   \else
     \node[font=\small] at (2.34,-.57) {Pair the summands $j$ and $i$};
   \fi
  \end{scope}
 }
\end{tikzpicture}
\caption{The two possible endpoints of the path from $q_j$ on
the right side of~\eqref{eq:switch}. The top vertices are rows
and $f$ is a fixed column. Solid and dashed edges belong to the
first and second matching, respectively. The paths may have any
positive even length.}
\label{fig:switch}
\end{figure}

\subsection{Bounding the length of an ordered list}\label{sec:product}

We now use two bipartite graphs of the above form. We will
say that a column is added on a given side when we use the
column of its type in the corresponding graph. A label specifies
one column type on each side. The two graphs may have different
row sets, different fixed columns and different widths.
In the next lemma $h$ indexes the two graphs and $s$ denotes the
number of labels. These are local to the counting argument.

\begin{lemma}\label{lem:product}
Let the two sides have widths $b_1,b_2\geq 1$. On each side
$h\in\{1,2\}$ suppose there is a fixed positive list $Q_h$
of $b_h$ dummy columns. Let $x_1,\ldots,x_s$ be distinct labels
in order. Suppose that for every $i\in[s]$ we can choose a list
$D_{i,h}$ of $b_h-1$ additional columns on each side $h$ so that
\begin{enumerate}
\item $D_{i,h}+x_i$ is positive on both sides, and
\item for every $j<i$, $D_{i,h}+x_j$ is not positive on at
least one of the two sides.
\end{enumerate}
Then $s\leq b_1b_2$.
\end{lemma}
\begin{proof}
We count tuples of matchings in two ways. Distinguish the tags
of the two sides if necessary. On a fixed side use the same
tags at every list position. In particular, a copy of a label
has the same assignment tags at every position.

\stephead{An odd count.}
Choose a permutation $\sigma$ of $[s]$. For every $i\in[s]$
and $h\in\{1,2\}$ choose an ordered pair of perfect matchings
on side $h$, the first using $D_{i,h}+x_{\sigma(i)}$ and the
second using $Q_h$. A tuple consists of $\sigma$ and all these
choices. Its multiset is the sum of the multisets of the $4s$
matchings.

If $\sigma$ is not the identity, then $\sigma(i)<i$ for some
$i$. On at least one side the first matching at $i$ must then
be chosen from a list that is not positive. For every prescribed
multiset, the number of choices for this matching is even.
Holding the other matchings fixed shows that for this $\sigma$
every total multiset occurs an even number of times.

For the identity permutation, all $4s$ lists are positive.
For each list take the lexicographically least multiplicity
vector that occurs an odd number of times. Let $\mu_0$ be their
sum. For these prescribed vectors the number of tuples is a
product of odd integers and hence is odd. Any choice of vectors
for which at least one factor has an even count contributes
evenly. Finally, any other choice in which every factor has
odd count has a strictly larger sum in lexicographic order.
Indeed, at the first coordinate where any chosen vector differs
from its least odd vector, every difference is nonnegative and
at least one is positive. Thus $\mu_0$ occurs an odd number of
times, also when we count all permutations.

\stephead{Separating the dependence on $i$ and $\sigma(i)$.}
Write $Q_h=(q_{h,1},\ldots,q_{h,b_h})$. Apply
Lemma~\ref{lem:switch} at every $i$ on both sides. For a fixed
$\sigma$ and fixed choices at the other positions and sides,
the lemma preserves the parity for every specified total
multiset. Hence we can perform the replacements one after
another. In the resulting count we choose an index
$j_{i,h}\in[b_h]$ and the two lists on side $h$
at position $i$ are
\[
 D_{i,h}+q_{h,j_{i,h}}\qquad\text{and}\qquad
 (Q_h-q_{h,j_{i,h}})+x_{\sigma(i)} .
\]
The first list is independent of $\sigma(i)$. The second depends
on $i$ only through the chosen index and $\sigma(i)$. The
expanded count includes all pairs on the right of~\eqref{eq:switch},
including those in the second case of its proof.

\stephead{Pairing the tuples.}
Suppose $s>b_1b_2$. In every expanded tuple there are two
positions with the same ordered pair $(j_{i,1},j_{i,2})$.
Choose the lexicographically first pair of positions $i<i'$
with this property. Interchange $\sigma(i)$ and $\sigma(i')$.
On each of the two sides interchange the \emph{second} matchings
at these positions. Keep all first matchings and all indices
unchanged.

The second lists have the same remaining dummy positions at
$i$ and $i'$, and their label columns have just been interchanged.
Thus both new second matchings are valid. The total multiset is
unchanged. Our choice of $i,i'$ depends only on the indices,
so the next application of this operation chooses the same
positions and restores the tuple. The permutation changes, so
no tuple is paired with itself. It follows that every total
multiset has even count, contrary to the odd count for $\mu_0$.
This proves the lemma.
\end{proof}

\section{Bounding the number of marked links}\label{sec:list}

Fix a node $(B,\avail,m)$ at which Algorithm~\ref{alg:solve}
constructs $\labset$. We make no assumption about the existence
of a completion within the remaining budget. We will apply
Lemma~\ref{lem:product} to the marked links. Table~\ref{tab:widths} gives the
two widths we will obtain and specifies which marked links we
consider together. For arc connectivity, we form one list for
each choice of the first direction and the ordered pair $p,t$.
For vertex connectivity, we form a single list for the entire
node. Each list includes all exclusions and contains each of
its links only once.

\begin{table}[!htbp]
\caption{The two graphs used in Lemma~\ref{lem:product}.
The number of free occurrences $\ell$ is given by~\eqref{eq:ell}.}
\label{tab:widths}
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\hline
Connectivity & Number of lists & Width for tails $\widthL$ & Width for heads $\widthR$\\
\hline
Arc & $2|T|(|T|-1)$ & $m$ & $\ell$\\
Vertex & $1$ & $\lambda|T|$ & $\lambda m|T|$\\
\hline
\end{tabular*}
\end{table}

Fix one of these lists. In both cases we have a fixed first
direction and a single function $\rho$. Write its links as
$x_1<\cdots<x_q$. For every $i\in[q]$, choose a call of
Algorithm~\ref{alg:mark} in which the test for the head of $x_i$
itself succeeds. Such a call exists since $x_i$ is marked.
Indeed, starting from an initial call that returns \textbf{true},
we can follow the recursive calls that return \textbf{true} until
we reach the call that marks $x_i$. Let $P_i,Z_i$ be the
prescriptions at this last call, $M_i=M_B(P_i,Z_i)$ and
$A_i=A(M_i,x_i)$. We have
\begin{equation}\label{eq:success}
 a(x_i)\in M_i,\qquad d_B(M_i)\leq h,\qquad
 \rho(A_i\cup\{x_i\})=\rho(A_i)+1 .
\end{equation}
For $j<i$ either $a(x_j)\notin M_i$ or $x_j\in A_i$. We will
use the first graph of Lemma~\ref{lem:product} to handle the
former case and the second graph to handle the latter. For
both problems the first graph represents arc-disjoint paths.
For vertex connectivity we also use paths for the second graph.

\subsection{Representing arc-disjoint paths by matchings}\label{sec:encoding}

Let $H$ be a digraph with unit arcs, possibly with parallel copies.
Suppose that we are given $b\geq 1$ distinct starts, each placed
at a vertex of $H$. Several starts can be at the same vertex. We
are allowed to disable some starts. A demand specifies a vertex
of $H$. We say that we can \emph{route} a list of demands if there
are pairwise arc-disjoint directed paths, one ending at each
demand, starting at distinct enabled starts. A path of length zero
is allowed. We may have several demands at the same vertex.

Construct a bipartite graph as follows. For every arc $e$ of $H$
make a row $r_e$ and a fixed column $f_e$. Also make a row for
each of the $b$ starts. The width is therefore $b$. Besides the
fixed columns, we allow demand columns, a private column for
each start, and dummy columns. The possible assignments are the
following.
\begin{enumerate}
\item A row $r_e$ can take its own fixed column $f_e$, the fixed
column $f_{e'}$ of an arc $e'$ starting at the head of $e$, or a
demand column at the head of $e$.
\item A start row at a vertex $v$ can take the fixed column of
an arc starting at $v$ or a demand column at $v$.
\item The private column of a start can take only its own start
row. A dummy column can take any row.
\end{enumerate}
Whenever we disable a start, we include its private column. Thus
we can vary the set of enabled starts while keeping all the rows
and fixed columns unchanged.

Give a distinct tag to each pair consisting of a row and a column
type, treating each fixed column as its own type. We provide as
many distinct demand types at a vertex and as many distinct dummy
types as needed. When a demand represents a link, its type is
specific to the link, and we use that same type at every occurrence
of the link.

\begin{lemma}\label{lem:routing}
Suppose that $p$ starts are disabled and that we have a list of
$q\leq b-p$ demands of distinct types. Take the $p$ private columns
of the disabled starts, the $q$ demand columns and $b-p-q$
distinct dummy columns. This list of $b$ columns is positive if
and only if the demands can be routed from the enabled starts.
\end{lemma}
\begin{proof}
All the columns in the list have distinct types, and these types
are different from the fixed column types. Hence a multiset of
assignment tags determines a matching uniquely. It suffices to
prove that a perfect matching exists if and only if the demands
can be routed.

Suppose first that we have a routing. Match each disabled start
row to its private column. Consider a path with arcs
$e_1,\ldots,e_\ell$ in this order, where $\ell\geq 1$.
Match its start row to $f_{e_1}$, match $r_{e_j}$ to $f_{e_{j+1}}$
for every $j\in[\ell-1]$ and match $r_{e_\ell}$ to the demand
column. For a path of length zero, match the start row directly
to the demand column. The paths are arc-disjoint and use distinct
enabled starts. Therefore the assignments made so far use no
column or row twice. Match every unused arc row to its own fixed
column. The remaining $b-p-q$ start rows can be matched to
the dummy columns. This gives a perfect matching.

Conversely, let a perfect matching be given. The private columns
force all the disabled start rows to be matched to them. Begin
at a demand column and follow its matched row. If this is a start
row, stop. If it is $r_e$, record $e$ and continue from $f_e$ to
its matched row. Since $r_e$ was matched to the preceding column,
the row matched to $f_e$ is either a start row at the tail of $e$
or the row of an arc ending at that tail.

We show that this process must terminate at an enabled start.
In the forward direction each arc row has exactly one assigned
column. A cycle of assignments between arc rows and fixed columns
therefore cannot lead to a demand column. Thus the backward
traversal from a demand cannot enter such a cycle. The same
uniqueness shows that traversals from distinct demands cannot
use a common row. We obtain directed walks from distinct enabled
starts to all the demands by reading the recorded arcs in reverse
order. The walks are arc-disjoint. Removing cycles from each walk
gives the required paths.
\end{proof}

Taking all starts enabled and no demands in Lemma~\ref{lem:routing}
gives a fixed positive list of $b$ distinct dummy columns. We
will also use the fact that a list containing two copies of the
same demand type is never positive, even when the vertex of that
demand can be reached by two arc-disjoint paths.

\subsection{The graph for the tails}\label{sec:left}

We first specify a digraph $J$, a set $T_0$ of possible starting
ports and a number $c$ of starts at each of these ports. We want
one such digraph for all the links $x_1,\ldots,x_q$. We choose
it so that $P_i\subseteq T_0$ and, with $j_i=d_J(M_i)$, we have
\begin{equation}\label{eq:tailcuts}
 j_i\leq c-1,\qquad
 d_J(Y)>j_i\text{ whenever }P_i\subseteq Y\subsetneq M_i .
\end{equation}

\stephead{Vertex connectivity.}
Take $J=B$, $T_0=T$ and $c=\lambda$. The first inequality
in~\eqref{eq:tailcuts} follows from~\eqref{eq:success}. For
the second inequality, any such $Y$ also avoids $Z_i$. Since
$M_i$ is the least minimizer, we have $d_B(Y)>d_B(M_i)$.

\stephead{Arc connectivity.}
Here $P_i=\{p\}$ and $t\in Z_i$ for every $i$. We want $c$ to
be bounded in terms of $m$, even if $\lambda$ is large.
Put $T_0=\{p\}$ and $c=m$. By~\eqref{eq:gap}, every cut from
$p$ to $t$ has value at least $\beta$. Take an integral flow of
value $\beta$ from $p$ to $t$ in $B$. We can obtain it by keeping
$\beta$ unit paths of a maximum flow and using the zero flow if
$\beta=0$. Let $J$ be the residual digraph of this flow, keeping
parallel arcs distinct. For every $Y$ containing $p$ and excluding
$t$, we have
\begin{equation}\label{eq:res}
 d_J(Y)=d_B(Y)-\beta .
\end{equation}
Indeed, sending a unit on an arc leaving $Y$ decreases the
outgoing capacity by one, whereas sending a unit on an arc entering
$Y$ increases it by one. The net flow out of $Y$ is $\beta$.
By~\eqref{eq:res} and~\eqref{eq:gap}, we get
$j_i=d_B(M_i)-\beta\leq h-\beta\leq m-1$. For
$P_i\subseteq Y\subsetneq M_i$ the same subtraction applies to
$Y$ and $M_i$. Since $Y$ avoids $Z_i$, leastness of $M_i$ in
$B$ gives $d_J(Y)>j_i$. This proves~\eqref{eq:tailcuts}.

In either case, use the construction of Section~\ref{sec:encoding}
on $J$ with $c$ starts at every port in $T_0$. Its width is
$\widthL=c|T_0|$. A link $z$ specifies a demand at $a(z)$.
For position $i$ enable exactly the starts at $P_i$. For each
arc of $J$ leaving $M_i$, prescribe a demand at its head. Let
$\mathcal D_i$ be this list of $j_i$ demands. Their types are
pairwise distinct and different from every link type. In
particular, we use separate types for parallel arcs.

\begin{lemma}\label{lem:left}
From the starts at $P_i$ we can route $\mathcal D_i$ together
with a demand at $a(x_i)$. We cannot route $\mathcal D_i$ together
with a demand at any port outside $M_i$.
\end{lemma}
\begin{proof}
We first find arc-disjoint paths inside $M_i$ to the tails of all
arcs leaving $M_i$ and to $a(x_i)$. Take the subdigraph of $J$
induced by $M_i$. Add a source with $c$ unit arcs to each
port of $P_i$ and a sink with one incoming unit arc from the
tail of each arc leaving $M_i$. Add one more unit arc to the sink
from $a(x_i)$. There are $j_i+1$ arcs entering the sink.

Consider any cut in this network, and let $Y\subseteq M_i$
be the ports on its source side. If $P_i\not\subseteq Y$,
then the source arcs alone contribute at least
$c\geq j_i+1$. Suppose $P_i\subseteq Y$. The cut value
is $d_J(Y)+\ind[a(x_i)\in Y]$, where $\ind[\cdot]$ is the
indicator of the condition in brackets. Indeed, each arc of $J$
from $Y$ to a port outside $M_i$ is represented by a distinct arc
to the sink. If $Y=M_i$ the value is $j_i+1$. Otherwise
$d_J(Y)\geq j_i+1$ by~\eqref{eq:tailcuts}. Thus every cut has
value at least $j_i+1$.

We obtain an integral flow of value $j_i+1$ saturating all arcs
entering the sink. Decompose it into paths, dropping cycles, and
assign one start to each first arc out of the source that is used.
Remove the first and last arcs of the paths. For each path whose
last arc represented an arc leaving $M_i$, append the original
arc of $J$. The appended arcs are distinct and all the preceding
arcs lie inside $M_i$. The remaining path ends at $a(x_i)$.
Thus we have the desired routing.

For the second assertion, all enabled starts are in $M_i$ and
all $j_i$ demands of $\mathcal D_i$ are outside $M_i$. Routing
these demands and one more outside demand would require at least
$j_i+1$ distinct arcs leaving $M_i$. This contradicts the
definition of $j_i$.
\end{proof}

For the list $D_{i,1}$ in Lemma~\ref{lem:product}, take the
$c(|T_0|-|P_i|)$ private columns of the disabled starts and the
$j_i$ demand columns of $\mathcal D_i$. Pad with distinct dummy
columns to length $\widthL-1$. Since $|P_i|\geq 1$, we have
$c(|T_0|-|P_i|)+j_i\leq c|T_0|-c+(c-1)=\widthL-1$.
By Lemmas~\ref{lem:routing} and~\ref{lem:left}, $D_{i,1}+x_i$
is positive. For each $j<i$ with $a(x_j)\notin M_i$, the list
$D_{i,1}+x_j$ is not positive. The private columns allow us to
vary $P_i$ while keeping the first graph fixed.

\subsection{The graph for the heads in the vertex case}\label{sec:flowmatch}

For the second graph we want the following property in both
problems. Take a set $I$ of at most $\widthR$ distinct links,
use the columns corresponding to these links and pad with
distinct dummy columns to length $\widthR$. Then
\begin{equation}\label{eq:headmatch}
 \text{the resulting list is positive}\quad\Longleftrightarrow\quad
 \rho(I)=|I| .
\end{equation}

For vertex connectivity, use the construction of
Section~\ref{sec:encoding} on the layered digraph $G$ with
$\lambda$ starts at each copy in $\markers$. Its width is
$\widthR=\lambda m|T|$. Keep all starts enabled. A link $z$
specifies a demand at $(b(z),1)$.

For a set $I\subseteq\avail$, the demands corresponding to $I$
can be routed if and only if $\rho(I)=|I|$. Indeed, a routing
gives a flow in $G_I$ by using one source arc for each start used
and the specified sink arc for every demand. Conversely, an
integral flow of value $|I|$ saturates all arcs into $\tau$.
Decompose it into paths and cycles, discard the cycles and remove
the first and last arcs of each path. This gives the routing,
with distinct starts provided by the different source arcs.
The desired equivalence~\eqref{eq:headmatch} now follows from
Lemma~\ref{lem:routing}.

\subsection{The graph for the heads in the arc case}\label{sec:treematch}

We now encode the complete packings of Section~\ref{sec:treehead}.
A matching will assign a slot to each selected paid occurrence
and will also choose an endpoint for each selected edge.
The choice of tags for the endpoints is important. A matching
may choose edges containing a cycle. We will pair off such
matchings by reversing the choices on the cycle.

Recall that $\basecost=\lambda(n-1)m$ is the number of paid
slots and $\ell$ is the number of free occurrences in $J_0$.
All occurrences in this construction are the original ones
of Section~\ref{sec:treehead}. In particular we use no extra
copies from Lemma~\ref{lem:copies}.

\stephead{Rows and fixed columns.}
Make a row for each paid slot and a private row for each free
occurrence. In addition, make one row $r_g$ and one fixed
column $f_g$ for every occurrence $g$, paid or free. Finally,
for each layer $d$, color $c\in[\lambda]$ and vertex $v\ne p$,
make a fixed column $f_{d,c,v}$. There are $\basecost$ columns
of this last kind. Thus the number of rows exceeds the number
of fixed columns by $\ell$.

\stephead{Allowed assignments.}
A paid slot row can take $f_g$ if $g$ is assigned to its block.
The private row of a free occurrence $g$ can take $f_g$.
The additional row $r_g$ can take its own column $f_g$. It can
also take $f_{d,c,v}$ if $g$ lies in layer $d$, the vertex
$v\ne p$ is one of its endpoints and $c\in[\lambda]$.
Here $d$ is the layer of the edge, which for a link is one
less than the layer of the block paying for it.

Each link $z\in\avail$ specifies a type of additional column.
If $b(z)\ne p$, the neighbors of this column are the slot rows
of $(b(z),1)$. If $b(z)=p$, the column has no neighbors.
A dummy column can take any paid slot row or any private free row.
These are all the allowed assignments.

\stephead{Tags.}
Give a different tag to each allowed pair of a row and a column
type, regarding fixed columns as distinct types, with the
following exception. When $r_g$ takes a column $f_{d,c,v}$,
the tag is determined by the pair $(g,c)$ alone. In particular,
the choices of the two endpoints of $g$ in a given color,
when both are allowed, receive the same tag. Reserve these
tags for these assignments. Distinct links give distinct column
types even when they have the same head. Copies of the column
for the same link have the same tags.

\begin{lemma}\label{lem:forestmatching}
Let $I\subseteq\avail$ with $|I|\leq\ell$. The list consisting
of one column for each link of $I$ and $\ell-|I|$ distinct dummy
columns is positive if and only if a complete packing with
$J_0$ can select $|I|$ tokens of $I$, one for each link of $I$.
\end{lemma}
\begin{proof}
Suppose first that $b(z)=p$ for some $z\in I$. The column for
$z$ has no neighbor, so there is no perfect matching. Also,
$I$ offers at most $|I|-1$ tokens, so no packing can select
$|I|$ tokens of $I$. Thus the equivalence holds in this case.
Henceforth assume that $b(z)\ne p$ for every $z\in I$.

Consider a perfect matching. If $r_g$ takes $f_g$, regard $g$
as unused. Otherwise $r_g$ takes a column $f_{d,c,v}$, and
$f_g$ is taken by a row eligible to pay for $g$. We select
$g$ in color $c$ and say it chooses endpoint $v$. Every
nonroot vertex is chosen exactly once in every layer and
color. The root $p$ is never chosen. For each $z\in I$, we
select its token and assign it the slot of $(b(z),1)$ matched
to the column for $z$. These slots cannot also pay for edges,
so the quotas are respected.

\stephead{Counting matchings with a fixed multiset.}
Fix a realized multiset of tags. It determines the selected
occurrences, their colors, their payments, the unused occurrences
and all assignments to token and dummy columns. This uses the
assumption that all additional columns have distinct types.
Only the endpoint choices may still vary.

For one layer and color, consider the undirected multigraph of
the selected occurrences, including isolated vertices. In a
connected component containing $p$, the number of edges is
one fewer than the number of vertices. Indeed, each edge
chooses one endpoint and every vertex except $p$ is chosen
exactly once. This component is a tree. In every other component
the number of edges equals the number of vertices. Such a
component has exactly one cycle, since deleting the edges of
a spanning tree leaves just one edge. We count two parallel
edges as a cycle of length two.

In the tree containing $p$ the endpoint of each edge is forced
to be the one farther from $p$. To see this, a leaf other than
$p$ can be chosen only by its incident edge. Remove this leaf
and edge and repeat. In a component with a cycle the same
argument forces all choices off the cycle. Each vertex of
the remaining cycle must then be chosen by one of its two
cycle edges. There are precisely two possibilities, obtained
by going around the cycle in the two directions. For a cycle
of length two the two possibilities interchange the endpoints
chosen by the parallel occurrences.

If any such component exists, take the first cycle under a
fixed order of layers, colors and occurrence sets. Reverse all
endpoint choices on this cycle. This preserves the multiset
of tags and gives a distinct perfect matching. The same
cycle is chosen on a second application, which restores the
original matching. Hence the number with that multiset is even.
If there is no such component, all color classes in all layers
are spanning trees, and all endpoint choices are forced.
A realized multiset of this kind occurs exactly once.

\stephead{The two implications.}
If the list is positive, a multiset with odd count exists.
By the preceding argument a matching with this multiset
gives a complete packing that selects one token for each link of $I$.

Conversely, suppose there is such a packing. Assign distinct
slots within each block to its selected paid occurrences and
tokens. Use the private row of each selected free occurrence
to pay for it. For each selected $g$ match $r_g$ to the column
of the endpoint farther from $p$ in its tree, in the layer
and color of $g$. This fills each vertex column exactly once.
For each unused $g$, match $r_g$ to $f_g$. Of the
$\basecost+\ell$ paid slot and private rows, exactly
$\basecost+|I|$ have been used. Match the remaining $\ell-|I|$
rows bijectively to the dummy columns. We have obtained a
perfect matching with spanning trees in all colors and layers,
so its multiset occurs exactly once. This proves positivity.
\end{proof}

The second graph for arc connectivity has width $\widthR=\ell$.
By Lemma~\ref{lem:baseline}, a complete packing with $J_0$ can
select $|I|$ tokens of $I$ if and only if $\rho(I)=|I|$.
Thus Lemma~\ref{lem:forestmatching} gives~\eqref{eq:headmatch}
for arc connectivity as well.

\subsection{Putting the two graphs together}\label{sec:both}

\begin{lemma}\label{lem:list}
At each node where Algorithm~\ref{alg:solve} constructs $\labset$,
the number of distinct marked links is at most
$2|T|(|T|-1)m\ell=O(k^8)$ for arc connectivity and
$\lambda^2m|T|^2=O(k^3\lambda^2)$ for vertex connectivity.
\end{lemma}
\begin{proof}
Consider the list $x_1,\ldots,x_q$ fixed at the beginning of
Section~\ref{sec:list}. We show that $q\leq\widthL\widthR$.
The node passed the stopping conditions, so $m\geq 1$ and some
admissible shore has value less than $\lambda$. By~\eqref{eq:terminal}
there are at least two terminal ports. Thus both widths are
positive. For the first graph a list of $\widthL$ distinct dummy
columns is positive by Lemma~\ref{lem:routing}. For the second
graph the same assertion with $\widthR$ dummies follows by
taking $I=\emptyset$ in~\eqref{eq:headmatch}.

For each $i\in[q]$ choose $I_i\subseteq A_i$ as in
Lemma~\ref{lem:rank}. We can do this in the analysis even
though Algorithm~\ref{alg:mark} stops when the test succeeds.
By~\eqref{eq:success},
\[
 |I_i|=\rho(A_i)\leq\widthR-1,\qquad
 \rho(I_i\cup\{x_i\})=\rho(A_i\cup\{x_i\})=|I_i|+1 .
\]
Let $D_{i,2}$ consist of the columns of $I_i$ padded with distinct
dummies to length $\widthR-1$. Since $x_i\notin A_i$, the list
$D_{i,2}+x_i$ is positive by~\eqref{eq:headmatch}. By
Section~\ref{sec:left}, $D_{i,1}+x_i$ is also positive.

Let $j<i$. If $a(x_j)\notin M_i$, then $D_{i,1}+x_j$ is not
positive. Otherwise $x_j\in A_i$. If $x_j\in I_i$, the list
$D_{i,2}+x_j$ contains two copies of the same column type and
hence is not positive. If $x_j\notin I_i$, monotonicity gives
$\rho(I_i\cup\{x_j\})\leq\rho(A_i)=|I_i|$. Thus by
\eqref{eq:headmatch} the list $D_{i,2}+x_j$ is again not positive.
Lemma~\ref{lem:product} now gives $q\leq\widthL\widthR$.

For arc connectivity the widths are $m$ and $\ell$ for a fixed
first direction and ordered pair $p,t$. There are two directions
and $|T|(|T|-1)$ pairs. Hence $|\labset|\leq 2|T|(|T|-1)m\ell$.
Using $|T|\leq 2(k+1)$, $m\leq k$ and~\eqref{eq:ell} gives
$|\labset|=O(k^8)$. A link occurring in several lists is counted
only once in $\labset$.

For vertex connectivity the widths are $\lambda|T|$ and
$\lambda m|T|$. The same two graphs work for all choices of
$P,t$ and all exclusions. Thus the bound already applies to
the entire set $\labset$, and $|\labset|\leq\lambda^2m|T|^2$.
As $|T|\leq 4(k+1)$ and $m\leq k$, this gives the second bound.
\end{proof}

\section{Correctness and running time}\label{sec:finish}

We now complete the proofs of Theorems~\ref{thm:arc} and~\ref{thm:vertex}. Recall
that $m$ is the number of links still available in the budget
at a node of Algorithm~\ref{alg:solve}. A call of
Algorithm~\ref{alg:mark} only changes the set of excluded ports
in its recursive calls. A link is added to the base digraph only
when we branch in Algorithm~\ref{alg:solve}.

\begin{lemma}\label{lem:correct}
The call $\solve(B,\avail,m)$ returns a completion of size at
most $m$ if one exists, and returns $\fail$ otherwise.
\end{lemma}
\begin{proof}
We prove the lemma by induction on $m$. If $B$ is
$\lambda$-feasible, the empty set is a completion. If $B$ is
not $\lambda$-feasible and $m=0$, no completion within the
budget exists. The remaining stopping condition is safe by
the cut bound in Section~\ref{sec:node}.

Suppose $m\geq 1$ and no stopping condition applies.
If the call for a link $x\in\labset$ returns $S'\ne\fail$,
then by the induction hypothesis $S'\subseteq\avail\setminus\{x\}$,
$|S'|\leq m-1$ and $(B+\{x\})+S'$ is $\lambda$-feasible.
Thus $S'\cup\{x\}$ is a completion at the current node and
has size at most $m$.

Conversely, suppose there is a completion of size at most $m$.
By Lemmas~\ref{lem:increase} and~\ref{lem:separate},
the corresponding test satisfies~\eqref{eq:gain}. Thus by
Lemma~\ref{lem:found} there is a minimum completion $S$
and a link $y\in S\cap\labset$. The set $S\setminus\{y\}$ is
a completion of size at most $m-1$ at the child that adds $y$.
By the induction hypothesis this child returns a completion.
The algorithm either succeeds in a previous call or succeeds
when it considers $y$. This proves both directions.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:arc} and~\ref{thm:vertex}]
By Lemma~\ref{lem:correct}, the call $\solve(B_j,L_j,k)$ solves
the $j$-th compression step correctly. By Section~\ref{sec:compress},
failure at any step implies that the input is a \NO-instance.
If all steps succeed, the last step returns at most $k$ links
whose addition makes $B(D)$ $\lambda$-feasible. Every such link
corresponds to one original link. Lemma~\ref{lem:split} therefore
gives the required solution.

It remains to bound the running time. We first count the work at
one node, excluding the recursive calls of $\solve$. We then
bound the number of nodes. The stopping tests take polynomial
time. For each initial call of $\marklink$, Lemma~\ref{lem:local}
bounds the total work including its recursive calls by
$(1+\widthR)^m n^{O(1)}$.

\stephead{Arc connectivity.}
There are at most $2|T|(|T|-1)|\avail|$ initial calls of
$\marklink$ at one node. For each choice, Lemma~\ref{lem:baseline}
gives $\widthR=\ell=O(k^5)$. Since $m\leq k$, $|T|\leq 2(k+1)$
and $|\avail|\leq n(n-1)$, the work at one node is at most
\[
 n^{O(1)}+2|T|(|T|-1)|\avail|\,(1+\ell)^m n^{O(1)}
      =2^{O(k\log k)}n^{O(1)} .
\]
Each call of $\solve$ has at most $c k^8$ children for a suitable
constant $c$, by Lemma~\ref{lem:list}. Each child decreases $m$
by one. Thus the number of nodes is at most
$\sum_{i=0}^k(ck^8)^i\leq(1+ck^8)^k=2^{O(k\log k)}$.

\stephead{Vertex connectivity.}
There are at most $2^{|T|}|T||\avail|$ initial calls of
$\marklink$ at one node. By Lemma~\ref{lem:flowrank},
$\widthR=\lambda m|T|$. As $|T|\leq 4(k+1)$, the work at a node
is at most
\[
\begin{aligned}
 n^{O(1)}+2^{|T|}|T||\avail|(1+\lambda m|T|)^m n^{O(1)}
   &\leq 2^{O(k)}(1+4\lambda k(k+1))^k n^{O(1)}\\
   &=2^{O(k\log(k+\lambda))}n^{O(1)} .
\end{aligned}
\]
By Lemma~\ref{lem:list}, each node has at most
$\lambda^2m|T|^2\leq 16\lambda^2k(k+1)^2$ children. Thus the
number of nodes is at most
\[
 \sum_{i=0}^k\bigl(16\lambda^2k(k+1)^2\bigr)^i
 \ \leq\ (1+16\lambda^2k(k+1)^2)^k
 \ =\ 2^{O(k\log(k+\lambda))}.
\]
In particular, the enumeration of the subsets of $T$ is included
in the work at a node. Only the distinct marked links give rise
to children.

\stephead{Total running time.}
For each algorithm we multiply the bound on the number of nodes
by the bound on the work at a node. There are at most
$|L|\leq n(n-1)$ compression steps. We obtain
$2^{O(k\log k)}n^{O(1)}$ time for arc connectivity and
$2^{O(k\log(k+\lambda))}n^{O(1)}$ time for vertex connectivity
after reading the input. The algorithms never enumerate the
minimum completions, the states in Section~\ref{sec:states},
the partitions in~\eqref{eq:pack} or the perfect matchings
in Section~\ref{sec:count}. All orders, flow computations and
searches in Lemma~\ref{lem:pack} can be chosen deterministically.
This completes the proofs.
\end{proof}

\Needspace{10\baselineskip}
\section*{AI Statement}
We used \mbox{OpenAI Codex Astra 6.3} extensively to develop the
proofs of our main results. It also contributed substantially to
drafting this paper and incorporated our feedback and suggestions
over several rounds of revision. 
A thorough human review of the mathematical arguments and proofs
is currently underway. Our goal is to ensure that we fully understand
each step of the proofs. Once the review is complete, we intend to
further simplify and clarify the presentation.

\Needspace{7\baselineskip}
\section*{History}
Our first deterministic algorithm for \DACA\ ran in time
$2^{O(k^2\log k)}n^{O(1)}$. We used a layered network to search
for a sequence of links in a minimum solution. The main difficulty
was to restrict the choices for the tail of the first link and
the head of the last link.

We next improved the running time to $2^{O(k^2)}n^{O(1)}$.
We used a deterministic family of two-colorings of the arcs of a
residual network to restrict the possible tails of the first link.
For the head of the last link, we used a submodular rank function
to choose a median at which to branch. By using geometrically
spaced thresholds and analyzing the branching steps together
along a root-to-leaf path, we removed the factor of $\log k$
from the exponent.

Our first algorithm with running time $2^{O(k\log k)}n^{O(1)}$
was randomized. This bound matches that of Korhonen and
Thorup~\cite{kt} for the undirected problem. We assigned random
costs to the links to isolate a minimum solution and used a layered
symbolic matrix to bound the number of links on which to branch.
The main difficulties were to prove that a piecewise-linear
function had a unique minimizer and to establish the required
rank bounds using matroid union and intersection.

Could we obtain the same running time without randomization or
symbolic matrices? This question led to the proof of
Theorem~\ref{thm:arc}. We use minimum cuts and uncrossing to
locate the tail of a link. To test its head, we pack spanning
trees subject to quotas using an augmenting path algorithm.
A parity argument on pairs of perfect matchings bounds the
number of distinct marked links at each node by $O(k^8)$.
The resulting algorithm is deterministic and makes no assumption
on the initial arc connectivity of $D$.

Two points required particular care when we checked the proof.
The packing argument requires nested partitions, so we proved
that some minimizing tuple has this property
(Lemma~\ref{lem:nested}). In the parity argument, we had to
account for alternating paths whose two ends are dummy columns
(Lemma~\ref{lem:switch}).

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\raggedright
\bibitem{bj}
J{\o}rgen Bang-Jensen, Manu Basavaraju, Kristine Vitting Klinkby,
Pranabendu Misra, M.~S. Ramanujan, Saket Saurabh, and Meirav Zehavi.
Parameterized algorithms for survivable network design with uniform demands.
In \emph{ACM--SIAM Symposium on Discrete Algorithms (SODA 2018)}, pages 2838--2850. SIAM, 2018.
\href{https://doi.org/10.1137/1.9781611975031.180}{doi:10.1137/1.9781611975031.180}.

\bibitem{basavaraju}
Manu Basavaraju, Fedor V. Fomin, Petr Golovach, Pranabendu Misra,
M.~S. Ramanujan, and Saket Saurabh.
Parameterized algorithms to preserve connectivity.
In \emph{Automata, Languages, and Programming (ICALP 2014)},
volume 8572 of \emph{Lecture Notes in Computer Science},
pages 800--811. Springer, 2014.
\href{https://doi.org/10.1007/978-3-662-43948-7_66}{doi:10.1007/978-3-662-43948-7\_66}.

\bibitem{cr}
Johannes Carmesin and M.~S. Ramanujan.
Augmenting to 4-vertex connectivity is fixed-parameter tractable.
In \emph{ACM--SIAM Symposium on Discrete Algorithms (SODA 2026)}, pages 2015--2042. SIAM, 2026.
\href{https://doi.org/10.1137/1.9781611978971.73}{doi:10.1137/1.9781611978971.73}.

\bibitem{et}
Kapali P. Eswaran and R. Endre Tarjan.
Augmentation problems.
\emph{SIAM Journal on Computing}, 5(4):653--665, 1976.
\href{https://doi.org/10.1137/0205044}{doi:10.1137/0205044}.

\bibitem{ff}
Lester R. Ford, Jr. and Delbert R. Fulkerson.
\emph{Flows in Networks}.
Princeton University Press, 1962.
\href{https://doi.org/10.1515/9781400875184}{doi:10.1515/9781400875184}.

\bibitem{frank}
Andr\'as Frank.
Augmenting graphs to meet edge-connectivity requirements.
\emph{SIAM Journal on Discrete Mathematics}, 5(1):25--53, 1992.
\href{https://doi.org/10.1137/0405003}{doi:10.1137/0405003}.

\bibitem{fj}
Andr\'as Frank and Tibor Jord\'an.
Minimal edge-coverings of pairs of sets.
\emph{Journal of Combinatorial Theory, Series B}, 65(1):73--110, 1995.
\href{https://doi.org/10.1006/jctb.1995.1044}{doi:10.1006/jctb.1995.1044}.

\bibitem{fjtwo}
Andr\'as Frank and Tibor Jord\'an.
How to make a strongly connected digraph two-connected.
In \emph{Integer Programming and Combinatorial Optimization (IPCO 1995)},
volume 920 of \emph{Lecture Notes in Computer Science},
pages 414--425. Springer, 1995.
\href{https://doi.org/10.1007/3-540-59408-6_69}{doi:10.1007/3-540-59408-6\_69}.

\bibitem{fv}
Andr\'as Frank and L\'aszl\'o A. V\'egh.
An algorithm to increase the node-connectivity of a digraph by one.
\emph{Discrete Optimization}, 5(4):677--684, 2008.
\href{https://doi.org/10.1016/j.disopt.2008.03.002}{doi:10.1016/j.disopt.2008.03.002}.

\bibitem{frederickson}
Greg N. Frederickson and Joseph Ja'Ja'.
Approximation algorithms for several graph augmentation problems.
\emph{SIAM Journal on Computing}, 10(2):270--283, 1981.
\href{https://doi.org/10.1137/0210019}{doi:10.1137/0210019}.

\bibitem{gu}
Jiong Guo and Johannes Uhlmann.
Kernelization and complexity results for connectivity augmentation problems.
\emph{Networks}, 56(2):131--142, 2010.
\href{https://doi.org/10.1002/net.20354}{doi:10.1002/net.20354}.

\bibitem{karp}
Richard M. Karp.
Reducibility among combinatorial problems.
In Raymond E. Miller and James W. Thatcher, editors,
\emph{Complexity of Computer Computations}, pages 85--103.
Plenum Press, 1972.
\href{https://doi.org/10.1007/978-1-4684-2001-2_9}{doi:10.1007/978-1-4684-2001-2\_9}.

\bibitem{kms}
Kristine Vitting Klinkby, Pranabendu Misra, and Saket Saurabh.
Strong connectivity augmentation is FPT.
In \emph{ACM--SIAM Symposium on Discrete Algorithms (SODA 2021)}, pages 219--234. SIAM, 2021.
\href{https://doi.org/10.1137/1.9781611976465.15}{doi:10.1137/1.9781611976465.15}.

\bibitem{kk}
Tomohiro Koana and Soh Kumabe.
Single-exponential algorithms and a polynomial kernel for strong
connectivity augmentation. Preprint, 2026.
\href{https://arxiv.org/abs/2609.11160}{arXiv:2609.11160}.

\bibitem{kt}
Tuukka Korhonen and Mikkel Thorup.
Connectivity augmentation is fixed-parameter tractable.
In \emph{67th IEEE Symposium on Foundations of Computer Science
(FOCS 2026)}, 2026.
\href{https://arxiv.org/abs/2605.11757}{arXiv:2605.11757}.

\bibitem{ln}
Yuval Lando and Zeev Nutov.
Inapproximability of survivable networks.
\emph{Theoretical Computer Science}, 410(21--23):2122--2125, 2009.
\href{https://doi.org/10.1016/j.tcs.2009.01.036}{doi:10.1016/j.tcs.2009.01.036}.

\bibitem{mv}
D\'aniel Marx and L\'aszl\'o A. V\'egh.
Fixed-parameter algorithms for minimum-cost edge-connectivity augmentation.
\emph{ACM Transactions on Algorithms}, 11(4):27:1--27:24, 2015.
\href{https://doi.org/10.1145/2700210}{doi:10.1145/2700210}.

\bibitem{nag}
Hiroshi Nagamochi.
An approximation for finding a smallest 2-edge-connected subgraph
containing a specified spanning tree.
\emph{Discrete Applied Mathematics}, 126(1):83--113, 2003.
\href{https://doi.org/10.1016/S0166-218X(02)00218-4}{doi:10.1016/S0166-218X(02)00218-4}.

\bibitem{nutov}
Zeev Nutov.
Parameterized algorithms for node connectivity augmentation problems.
In \emph{32nd Annual European Symposium on Algorithms (ESA 2024)},
volume 308 of \emph{LIPIcs}, pages 92:1--92:12. Schloss Dagstuhl, 2024.
\href{https://doi.org/10.4230/LIPIcs.ESA.2024.92}{doi:10.4230/LIPIcs.ESA.2024.92}.

\bibitem{rsv}
Bruce Reed, Kaleigh Smith, and Adrian Vetta.
Finding odd cycle transversals.
\emph{Operations Research Letters}, 32(4):299--301, 2004.
\href{https://doi.org/10.1016/j.orl.2003.10.009}{doi:10.1016/j.orl.2003.10.009}.

\bibitem{vb}
L\'aszl\'o A. V\'egh and Andr\'as A. Bencz\'ur.
Primal-dual approach for directed vertex connectivity augmentation and
generalizations.
\emph{ACM Transactions on Algorithms}, 4(2):20:1--20:21, 2008.
\href{https://doi.org/10.1145/1361192.1361197}{doi:10.1145/1361192.1361197}.

\end{thebibliography}
\end{document}